\documentclass[11pt,letterpaper,abstract=true]{scrartcl}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[UKenglish]{babel}
\usepackage{csquotes}
\usepackage{mathtools}
\usepackage{amssymb,amsthm}
\usepackage{booktabs,enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}

\hypersetup{
    colorlinks=true,
    linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black,
    pdftitle={Upper and Lower Bounds for Approximating Multiple Knapsack},
    pdfauthor={Klaus Jansen},
    pdfsubject={Running time and comparison complexity of approximation schemes},
    pdfkeywords={multiple knapsack, approximation schemes, satisfiability, comparison complexity}
}
\KOMAoptions{numbers=noenddot}
\numberwithin{equation}{section}

\setlist{itemsep=3pt,topsep=5pt,parsep=1pt}
\allowdisplaybreaks[1]
\definecolor{ink}{HTML}{183C59}
\definecolor{sea}{HTML}{096659}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcommand{\E}{\mathbb E}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\SH}{\mathrm{SH}}
\newcommand{\Hyp}{\mathrm{H}}
\newcommand{\doi}[1]{\textsc{doi}\enspace\href{https://doi.org/#1}{\nolinkurl{#1}}}
\DeclarePairedDelimiter\abs{\lvert}{\rvert}

\title{\LARGE Approximating Multiple Knapsack\\
Upper and Lower Bounds on the Running Time}
\author{%
    Klaus Jansen\thanks{Kiel University, \href{mailto:kj@informatik.uni-kiel.de}{kj@informatik.uni-kiel.de},
    \url{https://orcid.org/0000-0001-8358-6796}}
}
\date{}
\AfterEndEnvironment{abstract}{%
    \par\smallskip
    {\small\noindent\textbf{Keywords.} Multiple knapsack, approximation schemes, three-dimensional matching, comparison complexity.\par
    \smallskip\noindent\textbf{Classification.} Theory of computation, approximation algorithms and computational complexity.\par}%
}

\begin{document}
\maketitle
\begin{abstract}
We give a deterministic $(1-\eps)$-approximation for multiple knapsack
with arbitrary capacities. Put $d=\lceil1/\eps\rceil$. For polynomially
bounded integers, the running time is linear in the input record count
plus an exponential term whose exponent is linear in $d$ up to iterated
logarithmic factors. For two bins the term is
$2^{d/2+O(\log^2(d+2))}$. It is polynomial in $d$ for at least $c d\log^2(d+2)$ equal bins, for a
sufficiently large constant $c$. We give a corresponding condition for
unequal capacities. Under the Satisfiability Hypothesis, an exponent
$O(d^{1-\delta})$ is impossible for any fixed $0<\delta<1$, even with
at most three items per bin for identical capacities or two for pairwise
distinct capacities. We also give tight comparison bounds for returning
a packing with unit profits and at most one item per bin.
\end{abstract}

\section{Introduction}\label{sec:intro}

Given $n$ items of sizes $s_i>0$ and profits $p_i>0$ and $m$ bins of
capacities $C_j>0$, \emph{multiple knapsack} asks for a subset of
maximum profit $\OPT$ that can be packed without exceeding any capacity.
Write $\abs{I}$ for the binary input length and $n_{\mathrm{in}}$ for
the number of records, $n+m$ for listed capacities and $n+1$ for a
common capacity given with its multiplicity. For $0<\eps<1$, put
\[
  d=\lceil1/\eps\rceil,\quad \psi(d)=1+\log\log\log(d+16),\quad
  \theta=\min\{\psi(d),1+\log\log(m+2)\}.
\]
Write $G(d,m)=d\theta(1+\log\theta)$. Logarithms are binary unless
written $\ln$. We may take $d$ as input since $1/d\le\eps$.

\begin{theorem}[General upper bound]\label{th:main}
For arbitrary capacities a deterministic algorithm returns a feasible
packing of profit at least $(1-\eps)\OPT$. On a word RAM with sequential
work tapes, positive integers bounded by $(n_{\mathrm{in}}+2)^{O(1)}$
give running time
\[
   O(n_{\mathrm{in}})+2^{O(G(d,m))}.
\]
For positive rational data the algorithm uses $2^{O(G(d,m))}\abs{I}^{O(1)}$
bit operations. Polynomially bounded input numerators and denominators
suffice to keep all intermediate numbers polynomially bounded.
\end{theorem}

\begin{theorem}[Equal and unequal capacities]\label{th:frontmany}
For the integer inputs of \cref{th:main}, keep the largest $\min(m,n)$
bins and discard infeasible items. For a nonempty instance let $m$ count
the retained bins and $b$ those of capacity at least
$\max\{\tfrac12\max_j C_j,\max_i s_i\}$. Put $a=d\lceil m/b\rceil$.
The following deterministic $(1-\eps)$-approximation bounds hold
for a sufficiently large absolute constant $c$.

\smallskip
{\normalfont\small\renewcommand{\arraystretch}{1.12}\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Capacities & Sufficient condition & Running time \\
\midrule
Equal     & $m\ge c d\log^2(d+2)$ & $O(n_{\mathrm{in}})+d^{O(1)}$ \\
Arbitrary & $m\ge c a\log^2(a+2)$ & $O(n_{\mathrm{in}})+a^{O(1)}$ \\
Arbitrary & $\max_i s_i\le \sum_j C_j/(dm)$ & $O(n_{\mathrm{in}})$ \\
\bottomrule
\end{tabular*}\par}
\end{theorem}

\begin{theorem}[Further upper bounds]\label{th:small}
For fixed $m\ge2$ put $A_m=\prod_{j=1}^{m-1}(m/j^{j/m})$.
The exponential term in \cref{th:main} can be replaced by
$A_m^{d/2}\,2^{O_m(\log^2(d+2))}$, giving $2^{d/2+O(\log^2(d+2))}$
for two bins. For one bin $d^{O(1)}$ suffices.

Let $r>0$ be the maximum cardinality of a feasible subset with all profits
in some $[P,2P)$. One may replace $G(d,m)$ by $G(d,\min\{m,\lceil r/d\rceil\})$.
For size multiplicities $n_1,\ldots,n_k$, replacing $G(d,m)$ by
$\sum_i\log(1+n_i)$ gives an exact algorithm.

Given integers $\rho\ge1$ and $\gamma\ge0$, suppose some optimal
packing satisfies the following condition. For every $P>0$, at most
$\gamma$ bins contain more than $\rho$ items with profits in $[P,2P)$.
These bins may depend on $P$.
Put $d'=(1+\gamma)d$ and
$\varphi=\min\{\psi(d'),1+\log\log(\rho+2)\}$.
Then $d'\varphi(1+\log\varphi)$ also suffices in place of $G(d,m)$,
giving $2^{O(d)}$ for fixed $\rho,\gamma$.
\end{theorem}

\subsection{Conditional lower bounds}

Let $F$ be a 3-CNF formula with $v$ variables and $c$ clauses.
Put $S=v+c$ and let $\abs{F}$ be the binary length of $F$.
Both hypotheses concern deterministic algorithms. The power-saving form of the Satisfiability
Hypothesis of Stearns and Hunt~\cite{sh}, denoted by $\SH$, excludes
a 3-SAT algorithm running in $2^{O(S^{1-\delta})}\abs{F}^{O(1)}$
time for any fixed $0<\delta<1$. For $a>0$ we write $\Hyp_a$ for the
hypothesis that 3-SAT has no algorithm running in
$2^{o(S/\log^a S)}\abs{F}^{O(1)}$ time.

\begin{theorem}[Running-time lower bounds]\label{th:bounds}
Under the Satisfiability Hypothesis, no deterministic $(1-\eps)$-approximation
scheme for multiple knapsack runs in time
\[
  2^{O(d^{1-\delta})}\abs{I}^{O(1)}
  \qquad\text{for any fixed }0<\delta<1.
\]
Under $\Hyp_a$ for a fixed $a>0$, no such scheme runs in time
$2^{o(d/\log^a d)}\abs{I}^{O(1)}$.

Both exclusions hold separately in each of the following cases.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=1pt]
\item Identical capacities, at most three items per bin and polynomially bounded integers.
\item Pairwise distinct capacities, at most two items per bin and polynomially bounded integers.
\item Two identical bins, integer capacities and rational sizes with polynomially bounded numerators and denominators.
\end{enumerate}
In each case the exclusions persist when the largest size is less than
$1+1/n^2$ times the smallest. Profits may all be one or may equal
the item sizes.
\end{theorem}

A bin holds at most $b$ items if every set of $b+1$ items exceeds
its capacity.
Thus \cref{th:small} applies to all three classes,
by the occupancy bound in the first two and by the number of bins
in the third. Under $\Hyp_1$ the exponent $O(d)$ is within a factor
of $\log d$ of the excluded scale. Reducing the occupancy limit
by one in either of the first two classes gives a polynomial-time
exact algorithm, even for arbitrary profits (\cref{sec:easy}).

\Needspace{14\baselineskip}
\subsection{What changes with few bins?}\label{sub:frontfew}

The following bounds hold for both equal and unequal capacities.
The parameter terms in the second column are added to
$O(n_{\mathrm{in}})$ for polynomial integer inputs and multiplied
by $\abs I^{O_m(1)}$ for rational inputs.

\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Number of bins & Parameter term for approximation & Exact bit time, up to polynomial factors\\
\midrule
One & $d^{O(1)}$ & $2^{n/2}$\\
Two & $2^{d/2+O(\log^2(d+2))}$ & $3^{n/2}$\\
Three & $(3/\sqrt[3]{2})^d\,2^{O(\log^2(d+2))}$ & $2^n$\\
Fixed $m\ge4$ & $A_m^{d/2}\,2^{O_m(\log^2(d+2))}$ & $2^n$\\
\bottomrule
\end{tabular*}
\end{center}

For one or two bins, the exact algorithm matches partial packings
of two disjoint lists by their loads. With unit profits, the two-bin
factor drops further to $2^{n/2}$. For more bins we use
\cref{prop:exactcounts}. For approximation we need only specify
which bins may receive items above certain profit thresholds.
We do this independently on two sides of a cut. For two bins, for
example, at most $d+O(1)$ items need a prescribed bin. A suitable
cut leaves at most $d/2+O(1)$ on each side.
\Cref{prop:halfexact,th:colourhalves} give the details.

\begin{corollary}[Two bins]\label{cor:fronttwo}
Let $C$ be the smaller capacity. On polynomially bounded integer
inputs a $(1-\eps)$-approximation takes
\[
  O\bigl(n+d^2\min\{n,d^2\}(C+1)\bigr)
\]
time. For unit profits an exact algorithm takes $O(n+t(C+1))$ time,
where $t\le\min\{n,C\}$ counts distinct sizes fitting the smaller bin.
Even on rational inputs there is a fully polynomial scheme if the
smaller bin holds at most a fixed number of items.
\end{corollary}

The first two bounds follow from \cref{th:omit} by storing the load
of the smaller bin and tracking the remaining space in the other. For the last bound,
\cref{th:fewoutside} enumerates the choices for the smaller bin
from a reduced list, then completes the larger bin. In the two-bin
reduction for \cref{th:bounds} the occupancy grows with the instance.

\Needspace{12\baselineskip}
\subsection{The cost of returning an assignment}

Even the case of one item per bin raises a different question.
Suppose the sizes are a permutation of the capacities. The optimal
value for unit profits is known before any comparison, yet an exact
packing has to recover the permutation when the capacities are distinct.
We determine how much of this information an approximation still needs.

\begin{theorem}[Comparison complexity]\label{th:comparisons}
Suppose $n,m\ge1$, profits are one, each bin holds at most one item
and the two input lists are unsorted. Let $r=\min\{n,m\}$ and $0<\eps\le1/8$.
In the model of pairwise comparisons of input keys with a fixed
assignment of indices at each leaf, the optimal worst-case number
of comparisons for a $(1-\eps)$-approximation is
\begin{equation}\label{eq:comparison}
  \Theta\!\left(n+m+r\log\bigl(1+\min\{r,1/\eps\}\bigr)\right).
\end{equation}
The upper bound is deterministic. The lower bound holds for worst-case
expected cost even with success probability at least $2/3$ on each input.
The logarithmic term is necessary even for presorted capacities.
\end{theorem}

The algorithm uses selection to estimate the optimum within a factor
of two and then groups the two lists. The lower bound counts the
permutations that can share a partial assignment. Neither argument
requires a complexity hypothesis.

\subsection{Model of computation and scope of the bounds}\label{sec:model}
We output the index of the assigned bin for each selected item.
Empty bins need no output record. A polynomial-time approximation
scheme is efficient (an EPTAS) if it takes $f(d)\abs{I}^{O(1)}$ time
with the polynomial degree independent of $d$.

For integer inputs one may first check the small-item condition
of \cref{sub:tiny}. Then \cref{app:many} applies when there are
enough large bins. The general algorithm and the methods of
\cref{app:bounded,app:few} give further alternatives.
Their parameters can be compared using rounded binary logarithms.
For the exact alternative compare the sum of the binary lengths
of the multiplicities with the other exponents, without forming
their product.

In the integer model the input words have $O(\log(n_{\mathrm{in}}+2))$
bits. We count comparisons, Boolean operations, shifts, addition,
subtraction, multiplication and integer division on a constant number
of such words. The algorithm uses only polynomially bounded
numerical values, including the numerators and denominators of its
fractions. For the general scheme read $d$ capped at $n+1$ and
use \cref{prop:exactcounts} when $d>n$. In \cref{app:few} the integer
algorithms may instead read $d$ up to $2n+1$ or $1+\sum_i p_i$,
as specified in their proofs.
One can also cap $\rho,\gamma$ at $n$. An input integer such as
the multiplicity of a common capacity need only be read up to
saturation at $n$.

Each step on a sequential work tape is charged. The exponential tables need no exponentially large numerical indices.
Use sequential files of records with keys given as lists of fields.
Enumerate labels by a depth-first traversal of their bit strings.
A lookup can scan the reduced table, comparing fields in order.
A stored choice can identify a child by its fields. A polynomial
increase in work on the reduced tables only changes the constants
in the exponents. The original arrays are scanned separately.
For arbitrary rational data the bit bound allows the precision of
the input and of exact sums of input fractions. There is no uniform
polynomial magnitude bound on such input numbers themselves.
Section~\ref{sub:smallsums} treats rational inputs for which the
numerators and denominators are individually small.

\paragraph{One capacity with a multiplicity.}

At most \(n\) bins can be nonempty. Run the explicit-list algorithm on a list of \(m'=\min(m,n)\) copies of \(C\), indexed by the first \(m'\) original bins. Relabelling the nonempty bins of an optimum shows that the optimum is unchanged. The expanded instance has at most \(2n\) records, with polynomially bounded integers in the integer model. Building the list takes \(O(n)\) word operations, and \(n+m'\le 2n\) gives the claimed running time. For rational data its binary length is \(O((n+1)|I|)\), so expansion preserves the asserted bit bound. In the proofs of the upper bounds we therefore work with an explicit capacity list, allowing equal entries.

\paragraph{What the hypotheses exclude.}
Under $\Hyp_1$, \cref{th:bounds} rules out
$2^{o(d/\log d)}\abs{I}^{O(1)}$ time but leaves open
$2^{O(d/\log d)}\abs{I}^{O(1)}$ time. If $\Hyp_a$ holds for some
unspecified constant $a>0$, no single scheme runs in time
$2^{d/(\log d)^{\omega(1)}}\abs{I}^{O(1)}$. The choice of $a$ matters.
For example, the exponent $d/\log^2 d$ is excluded under $\Hyp_1$,
whereas a transfer from $\Hyp_3$ alone gives no such exclusion.

\subsection{Related work}
Kellerer~\cite{kel} gave a polynomial-time approximation scheme
for identical capacities. Chekuri and Khanna~\cite{ck} obtained one for
arbitrary capacities. Jansen~\cite{jan,fast} gave an EPTAS and then
improved its running time to
$2^{O(d\log^4 d)}+\operatorname{poly}(n)+O(m)$, counting the
inspection of an explicit capacity list. A faster conditional bound
in~\cite{fast} assumed a constant additive gap for the configuration
linear program. We bound the number of additional bins
by replacing a fractional allocation with a short average of
configurations and charge their removal to the profit loss.

Two ideas from bin packing help explain the construction. Linear grouping~\cite{fl} sorts items by size and rounds a group to its largest member. By moving a group into the places of the preceding, larger group, we can prove feasibility without increasing any bin capacity. Configuration linear programs~\cite{gg,kk} describe how to use many bins without listing their contents separately. In multiple knapsack a discarded group can be very profitable. We therefore control the profit of discarded groups and retain the choice of which items to take.

Jansen, Land and Land~\cite{jll} studied the exponent of $1/\eps$
under the Exponential Time Hypothesis. Their two-bin reduction
already treats equal profits and profits proportional to sizes.
We retain the number of clauses in the source parameter and state
the transfer for each exponent separately. This makes it possible to
use hypotheses allowing subexponential algorithms for 3-SAT.
For two bins we keep the sizes nearly equal and bound even the
numerators and denominators by polynomials in the item count.

The numerical reductions build on the use of real and dummy copies
in the reduction from three-dimensional matching to partition
problems by Garey and Johnson~\cite[Section~4.2]{gj}.
For the bottleneck objective, which maximises the minimum profit in
any bin, Chen et al.~\cite[Section~6]{chen} use pairs with prescribed
sums in a reduction from restricted numerical three-dimensional
matching. Here the objective is total profit. We construct three
distinct pair sums for each matching triple. A cyclic permutation of
three items forces the three pairs to make the same choice. The
number of prescribed sums is linear in $S$, which is essential for
preserving the logarithmic powers in \cref{th:bounds}.

The comparison problem is related to approximate sorting.
Giesen, Schuberth and Stojakovi\'c~\cite{gss} measure the error of a
ranking by the sum of absolute rank differences. On our permutation
instances, complete a packing missing $z$ items to a bijection by
assigning them the unused ranks arbitrarily. Only those $z$ items
can move to a smaller rank. The total downward displacement is at
most $rz$ and equals the total upward displacement. Hence the rank
error is at most $2rz$ on a successful run. Our counting argument
works directly with partial assignments and permits a constant
failure probability. The upper bound uses multiple selection, the
problem of finding several specified ranks in an unordered
list~\cite{kmms}.

\subsection{How the approximation scheme works}
\paragraph{Separating places from items.}
Consider places of sizes seven and five and requests of sizes six and four. The larger place must remain available for the first request. The two counts of places at least six and at least four capture exactly this requirement. In general we keep cumulative counts, called \emph{prefixes}, in order of decreasing size. Lemma~\ref{lem:match} proves that the largest shortage over the prefixes is the number of deletions needed on a list. A sum of shortages could charge the same item many times.

We group items according to profit into intervals called \emph{bands}. Within a bin we can combine several places of the same size into a \emph{packet}. A packet reserves a fixed volume. Items from different bands may share it under the rule of Section~\ref{sec:packets}. This lets us reserve space while postponing the choice of individual items. At the final step one family of constraints limits each candidate to one assignment. A second family controls the ordinary slots and the prefixes of requests in each pool. Both families are laminar, so their combined constraint matrix is totally unimodular~\cite[Theorem~41.11]{schrijver}.

\paragraph{Keeping the descriptions short.}
Two different decisions need two trees. A tree on consecutive profit bands specifies where reservations can be used. A tree on bins describes how two partial packings are combined. At a fixed depth of the second tree only some transfers of reservations between bands remain to be decided. If we listed every possible item for each transfer, the table would be too large. Instead we move quantities between ordered size thresholds. Moves over disjoint intervals of thresholds can share a single allowance for shortages. Lemma~\ref{lem:shifts} bounds the total of these allowances even when a quantity later splits among several children.

Write \(q=320d\) and let \(H\) be the depth at which we start computing conditional means for whole subtrees of bins. Put \(\kappa=\lceil\log(H+2)\rceil\) and \(\chi=\lceil\log\kappa\rceil\). We mark every \(\chi\)-th level of the tree on bands. At any depth, the number of transfer records between blocks is bounded by
\[
  \underbrace{O(\kappa)\,O(q)}_{\text{between two halves of an interval}}
  +\underbrace{O(\kappa/\chi)\,O(q\chi)}_{\text{between marked levels}}
  =O(q\kappa).
\]
The records require \(O(\chi)\) bits each on average. Section~\ref{sec:labels} proves these estimates and Section~\ref{sub:add} derives \(G(d,m)\).

\paragraph{Why a better partial packing can replace another.}
A partial packing receives a specified fraction of every relevant item supply. The fractions of the separate occurrences sum to one. Thus two children using the same table entry need not compete for a whole item. Above depth \(H\) the algorithm compares short descriptions and keeps the larger certified profit. Below that depth a recursive calculation estimates the mean counts conditional on earlier choices. We bound the change in each mean when fixing one choice. This gives a deterministic rule for obtaining integer bin contents with a small shortage at every threshold. We then match requests to places, select whole items and return the computed bins to the original capacities.

\paragraph{Guide to the proofs.}
The algorithm and the reductions can be read independently. For
the algorithms for few bins, only the initial profit estimate,
input scans and comparisons of rational sums are needed from the
general scheme.

\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}llr@{}}
\toprule
Argument & Location & Page \\
\midrule
Overview and basic definitions & Sections~\ref{sec:overview}--\ref{sec:profilesintro} & \pageref{sec:overview}\\
Item selection, packets and allocation & Sections~\ref{sec:selection}--\ref{sec:allocation} & \pageref{sec:selection}\\
Balancing and dynamic programming & Sections~\ref{sec:profiles}--\ref{sec:dp} & \pageref{sec:profiles}\\
Local tests and rounding & Sections~\ref{sec:history}--\ref{sec:round} & \pageref{sec:history}\\
Packing and proof of \cref{th:main} & Sections~\ref{sec:return}--\ref{sec:time} & \pageref{sec:return}\\
Reductions and proof of \cref{th:bounds} & Sections~\ref{sec:hardness}--\ref{sec:transfer} & \pageref{sec:hardness}\\
Exact algorithms and proof of \cref{th:comparisons} & Sections~\ref{sec:easy}--\ref{sec:compare} & \pageref{sec:easy}\\
Value estimation and open questions & Sections~\ref{sec:values}--\ref{sec:outlook} & \pageref{sec:values}\\
Integral assignment and encoding & Appendices~\ref{app:dyadic}--\ref{app:length} & \pageref{app:dyadic}\\
Small items and count algorithms & Appendix~\ref{app:bounded} & \pageref{app:bounded}\\
Few bins and the proof of \cref{cor:fronttwo} & Appendix~\ref{app:few} & \pageref{app:few}\\
Many large bins in \cref{th:frontmany} & Appendix~\ref{app:many} & \pageref{app:many}\\
Profit intervals in \cref{th:small} & Appendices~\ref{app:adaptive}--\ref{app:except} & \pageref{app:adaptive}\\
\bottomrule
\end{tabular}
\end{center}

\section{The algorithm in execution order}\label{sec:overview}
We call a space of size \(s\) reserved in a bin a \emph{slot}. It can receive an item of size at most \(s\). For the moment think of a slot as having a single use. In Section~\ref{sec:packets} we also allow several smaller items to share one slot by dividing a packet into equal parts.

\Needspace{5\baselineskip}
\begin{example}[The three bins]\label{ex:three}
  Consider capacities \(900,600,375\). The seven items have sizes \(500,400,300,300,200,175,100\) and each profit equals its size. The following packing achieves the upper bound given by the total capacity, so its profit \(1875\) is optimal.
  \begin{center}
    \begin{tikzpicture}[x=0.0105cm,y=0.62cm,font=\small]
      \foreach \row/\cap/\first/\second in {2/900/500/400,1/600/300/300,0/375/200/175}{
          \node[anchor=east] at (-12,\row+0.38) {Capacity \(\cap\)};
          \fill[ink!13] (0,\row) rectangle (\first,\row+0.76);
          \fill[sea!13] (\first,\row) rectangle (\cap,\row+0.76);
          \draw[ink,semithick] (0,\row) rectangle (\cap,\row+0.76);
          \draw[ink] (\first,\row) -- (\first,\row+0.76);
          \node at ({\first/2},\row+0.38) {\(\first\)};
          \node at ({\first+\second/2},\row+0.38) {\(\second\)};
        }
    \end{tikzpicture}
  \end{center}
  Suppose only the two smaller bins have been processed. The parent needs to know that they offer two slots of size at least 300, three of size at least 200 and four of size at least 175. For these tests it does not matter which of the two items of size 300 uses which slot. We shall follow this packing through the numerical choices, the table and the return to the original bins.

  With the same items and three bins of common capacity \(700\), we pack \(500+200\), \(400+300\) and \(300+175+100\). The profit \(1975\) now equals the sum of all item profits. The first packing was optimal by a bound on space, the second by a bound on available items.
\end{example}

\paragraph{Capacity tokens.}
Two computed bins may each need the largest original bin. To control this conflict we count how many bins require one of the first \(i\) positions for every \(i\). We call the corresponding records \emph{tokens}. We keep the same records even when some or all of the capacities coincide.

\subsection{What the algorithm computes}
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2em]
  \item \emph{Reduce the input.} Remove infeasible items and surplus bins. Use a factor-four upper bound to generate a short list of profit guesses \(B\). Sort the bins by decreasing capacity and handle the largest \(M\) bins by a dynamic program (DP). A linear program (LP) assigns items to the other bins. If all bins are in the first part, the second LP is absent.
  \item \emph{Prepare a trial.} Round profits in intervals whose endpoints double. In each high-profit band guess how many items to take at each rounded profit level and take the smallest available items at that level. For the other items retain lists of candidates. Try counts of items and packets, amounts transferred between lists, allowances for shortages, and a reservation of space for low-profit items. Guesses of totals fix the scales of the lists. They leave the individual assignments open.
  \item \emph{Form the table.} For a subtree store its depth, the number of bins and a vector called its label. In each size prefix the vector describes available slots after subtracting local requests. Other coordinates account for capacities and transfers. Each entry stores the largest certified profit and pointers recording how it was attained.
  \item \emph{Test entries from the bottom up.} At the chosen boundary depth test the linear inequalities for each possible entry. They describe conditional expectations of bin contents. Above the boundary combine two children and at most four bins at their parent. An averaging procedure chooses fractions of items using only the supplies allocated to this occurrence of the entry. Discard failed tests. An empty child contributes zero.
  \item \emph{Return to whole items.} Choose the largest certified root value over all trials. Expand its pointers and determine all boundary choices by conditional expectations. Match the fractional requests to slots, select whole items by a flow computation and fill the reservations. Finally discard a least-profitable bin from each complete group of consecutive bins in rank order and assign the survivors to the original capacities.
\end{enumerate}

\subsection{What is used only in the proof}
For the forward direction, start with an optimum and modify it to obtain a \emph{comparison packing}, also called a witness. This proves that one trial has the right totals and that its table contains a sufficiently profitable root. The algorithm never computes this optimum, its ordering of bins or the movements of individual fractions used to prove the length bound.

For the reverse direction, start with \emph{any} successful root. The local LPs may have selected different items from the comparison packing. We use only the inequalities checked by the algorithm. Their errors add because internal labels cancel. The proof of feasibility therefore applies to the most profitable accepted root even when it came from another trial. Section~\ref{sec:time} collects the tests and the loss estimates in this order.

\section{Ordered matching and profiles}\label{sec:profilesintro}

The following table collects the main notation for reference. It distinguishes the two trees and the units used in their descriptions. Section~\ref{sec:selection} specifies the parameters. A label in the dynamic program is a short description of the quantities needed by its parent.
\begin{center}\small
  \renewcommand{\arraystretch}{1.1}
  \begin{tabular}{@{}p{.225\linewidth}p{.74\linewidth}@{}}
    \toprule
    Symbols                 & Meaning                                                                                                                                   \\\midrule
    \(n,m,M\)               & Items, bins and bins treated recursively. After preprocessing \(m\) counts only retained bins.                                            \\
    \(B,q,P_i\)             & Upper bound on optimal profit, accuracy parameter, lower endpoint of profit band \(i\).                                                   \\
    \(L,H,T\)               & Bit length parameter, depth where subtree pricing starts, and \(2^H\).                                                                             \\
    \(J,\kappa,\chi\)       & \(H+2\) and two successive rounded-up logarithms.                                                                                         \\
    \(2^{-i},\,2^is_j\)     & Mass and key of an item \(j\) in band \(i\). Their product is its size.                                                                   \\
    \(D_0,p_0\)             & Heights of the binary and the marked trees on blocks of bands. Transfers in these trees are measured in mass.                             \\
    \(\ell,t,a,b\)          & Depth of a node in the tree on bins, \(2^\ell\), number of bins below and at the node, number stored at the node itself.                  \\
    \(g,h,\alpha_{\ell v}\) & First and last scales of a physical list, and tolerance of a label coordinate. A physical profile is a count divided by its list divisor. \\
    \bottomrule
  \end{tabular}
\end{center}
\subsection{How many requests can be met?}
The following rule explains why we keep cumulative counts. To find the loss on one list we need only its largest prefix deficit. We will apply the same rule to whole slots and to divisible amounts.

Order sizes \(s_1\ge\cdots\ge s_a\) and keep ties in a fixed order. A slot of index \(j\) can serve a demand of index \(i\ge j\). For ties one may combine all equal sizes. If the proof keeps separate positions, we may impose this more restrictive order. Let \(D_i\) and \(A_i\) be the cumulative demands and available counts through position \(i\). The next lemma is the nested-neighborhood case of Ore's deficiency theorem~\cite{ore} and, for divisible demands, Gale's supply--demand theorem~\cite{gale}. Extending a nonempty demand subset to the prefix ending at its last position leaves its neighborhood unchanged. We give the constructive rule used below.
\Needspace{5\baselineskip}
\begin{lemma}[Ordered matching]\label{lem:match}
  The smallest number of deletions for the ordered rule is \(\max(0,\max_i(D_i-A_i))\). The same statement holds for divisible quantities.
\end{lemma}
\begin{proof}
  All \(D_i\) demands through position \(i\) can use only the \(A_i\) slots through that position. Hence at least \(D_i-A_i\) deletions are necessary whenever this difference is positive. Put \(h=\max(0,\max_i(D_i-A_i))\). Delete \(h\) demands starting at the largest size. For every \(i\) this leaves exactly \(\max(0,D_i-h)\le A_i\) demands in the prefix. Process demands in order. At position \(i\) all earlier assignments used slots in the first \(i\) positions. Subtracting these assignments from both cumulative counts leaves enough slots for the current demand. The argument works with fractions as well.
\end{proof}
\Needspace{5\baselineskip}
\begin{example}[Ordered matching]
  Demands \((3,2,4)\) and supplies \((2,4,2)\) at sizes \((7,5,2)\) have prefix differences \((1,-1,1)\). Removing one demand of size seven cures both shortages. Adding the two positive deficits would pay twice. We will use this rule both at individual junctions and between junctions.
\end{example}

For a list with positive \emph{divisor} \(k\), its profile consists of its cumulative counts divided by \(k\). A deficit of three in these units costs at most \(\lfloor3k\rfloor\) integral items when both sides are integral. The mass of a collection of lists is the sum of their last profile entries. Counts and masses add over bins. If the integral cumulative counts of one list are \(a_i\), then its size is
\begin{equation}\label{eq:size}
  \sum_{i=1}^a s_i(a_i-a_{i-1})=\sum_{i=1}^a(s_i-s_{i+1})a_i,\qquad a_0=s_{a+1}=0 .
\end{equation}
To obtain the right side, expand the left side and shift the index in the terms with \(a_{i-1}\). The two end terms vanish by the conventions on \(a_0\) and \(s_{a+1}\). All coefficients on the right are nonnegative. Thus decreasing cumulative counts while keeping them nondecreasing in the index never increases the size.

\section{Reducing the input and selecting items}\label{sec:selection}
We keep the original item count \(n\) throughout. Write \(m_{\mathrm{orig}}\) for the original number of bins, so \(n_{\mathrm{in}}=n+m_{\mathrm{orig}}\).
Return the empty packing if there are no bins or no items. Discard items larger than the largest capacity and return the empty packing if none remain. No packing uses more than \(n\) bins, so keep only the \(n\) largest if necessary, using linear-time selection. Below, \(m\) counts the remaining bins. Assume \(\OPT>0\).

\subsection{An initial bound}
We need \(\OPT\le B\le 4\OPT\). We use the greedy fractional relaxation of Chekuri and Khanna~\cite[p.~726]{ck}. For the bound on split items see also Sch\"afer and Zweers~\cite[Sec.~5.1]{sz}. Permit divisible items, with each part allowed only in bins that fit the whole item. The density of item \(i\) is \(p_i/s_i\). For integer inputs round each density down to a power of two and process bins in increasing order of capacity, filling each from the highest rounded densities currently eligible. Break ties by increasing size and then original index and take all available volume of the chosen item until it is exhausted or the bin is full. This maximizes rounded fractional profit. Indeed, any eligible volume postponed to a later bin can exchange places with an equal amount of lower-density material in the current bin, since that material remains eligible later. Unused eligible volume can also replace lower-density material or fill free space. These exchanges fix the bins in order.

Write \(U\) for the rounded fractional profit and set \(B=2U\). The factor two covers the density rounding. Each item not packed as a whole in a single bin but used positively can be charged to the first bin in which it was started and left incomplete. At most one item starts and is left incomplete in any bin, since the algorithm continues an item until completion or exhaustion of the current space. These charged items therefore fit in distinct bins. The uncharged whole items form another feasible solution. Thus \(U\) is at most the sum of the actual profits in these two packings. We obtain \(\OPT\le 2U\le 4\OPT\). With polynomially bounded integers there are \(O(\log(n_{\mathrm{in}}+2))\) density exponents. A stable radix sort orders items by increasing size, preserving input order for ties. Append newly eligible items in this order to a first-in, first-out queue per exponent. A partially used item stays at the head of its queue. A bit vector in a constant number of words identifies the highest occupied exponent. Each item enters and leaves at most once, and each fill finishes an item or a bin. The scan is linear and \(U\) has a common power-of-two denominator of polynomial magnitude. For rational inputs use a priority queue with exact densities and round the fractional profit up to the nearest power of two for \(B\).
The same two-packing argument bounds the exact fractional
profit by $2\OPT$, so $\OPT\le B\le4\OPT$ also in this case.
\paragraph{Reducing the accuracy parameter used in the tables.}
Call this initial bound $B_0$. Independently run the construction for
\[
  B=hB_0/256,\quad h=64,\ldots,256 .
\]
Since $B_0/4\le\OPT\le B_0$, the first guess at least $\OPT$
satisfies
\begin{equation}\label{eq:tightguess}
     \OPT\le B\le\OPT+B_0/256\le(65/64)\OPT .
\end{equation}
All subsequent comparisons with the optimum concern this guess.
In every run reject a guess $B$ below the largest feasible profit or a violation of the stated count or enumeration
bounds, including too many set-aside items, before building the
corresponding tables. Skip a failed reconstruction. Check the
returned assignments against the original data and take the most
profitable feasible result, including the empty packing as an option.
Thus guesses below the optimum need no performance guarantee.
There are only 193 runs, so even the linear scans retain their order
of growth. The benefit is a smaller $q$ in the exponent.
\subsection{Depth and profit parameters}
Put
\[
  q=320d,\qquad W=\lceil\log(n+2)\rceil,\qquad X=qW .
\]
For $r\ge1$ put $L(r)=\max\{14,\lceil\log(qr)\rceil\}$ and
$H_*(r)=24+16\lceil\log L(r)\rceil$. To avoid processing more
bins than the rounding argument requires, start at
$M=\min\{m,qX^{41}\}$ and repeat
\[
  M\gets\min\{m,\max\{M,q^2 2^{64H_*(M)}\}\}
\]
until $M$ stops changing. Cap the products at $m$ as they are
formed. Whenever $M<m$ the two stopping conditions give
$M/q\ge X^{41}$ for rounding the second part and
$M/q\ge q2^{64H_*(M)}$ for the items set aside.

To bound this computation write $z=\log X\ge10$. At $r=X^{4096}$
we have $L(r)\le4098z$ and
$64H_*(r)\le2560+1024\log L(r)\le15872+1024z$.
Thus $2\log q+64H_*(r)\le4096z$. By monotonicity no iterate
exceeds $X^{4096}$. In fact $M=O(qX^{41})$, since already at
$r=qX^{41}$ the quantity $64H_*(r)$ is $O(1+\log\log X)$,
so $q^2 2^{64H_*(r)}\le r$ for all sufficiently large $X$.
Every strict increase except possibly the first and the final
truncation requires a new value of $H_*$. There are only
$O(1+\log\log X)$ updates. Now set
\[
  L=L(M),\qquad \tau=B/(qM).
\]
Sort bins in nonincreasing capacity, so their ranks are \(1,\ldots,m\) with \(C_1\ge\cdots\ge C_m\). Following the separation of large capacities in~\cite{fast}, we treat the first \(M\) bins as the first part. All computations involving \(M\) below are polynomial in \(q,W\) except where an exponential bound is stated. Throughout the proof we choose the numerical constants to make the individual estimates easy to check. In particular the final loss will be at most \(316/q\) as a fraction of optimum. Set
\[
  H_*=24+16\lceil\log L\rceil,\quad F=\lfloor\log(4M)\rfloor,\quad
  H=\min\{H_*,\max\{88,F+1\}\},
\]
\[
  T=2^H,\quad J=H+2,\quad \kappa=\lceil\log J\rceil,\quad
  A=64H,\quad \chi=\lceil\log\kappa\rceil.
\]
Thus \(L\ge14\), \(J\ge90\) and \(T\) is polynomial in \(L\). The cutoff at \(F+1\) avoids paying for levels beyond the last
possible bin. Whenever \(H<H_*\), we have \(H>F\), hence no
boundary trees and no late bands since \(\lfloor\log M\rfloor<A\).
Also \(M=m\) in this case. Indeed $M<m$ would imply
$M\ge q^2 2^{64H_*}$, giving $F>H_*$.
Thus every use of \(T\ge 2^{24}L^{16}\) for deep subtrees or late
bands is in the unshortened case. The integer \(H\) will be the depth of the boundary tests. The larger value \(A\) separates bands whose residual item counts can be treated by concentration alone.

Items of profit below \(\tau\) are low. For the other items put \(R_0=\lfloor\log M\rfloor\) and \(P_i=2^{R_0-i}\tau\). Band \(i\) consists of profits in \([P_i,2P_i)\), for \(i\le R_0\) with \(P_i\le B\). There are at most \(1+L\) such bands. Notice the direction of indexing. We have \(B/(2q)<P_0\le B/q\). Bands \(i<0\) are high, \(0\le i<A\) are middle and \(i\ge A\) are late. Ignore nonexistent bands.

\Needspace{5\baselineskip}
\begin{lemma}[Items set aside for separate bins]\label{lem:extra}
  If \(M<m\), set aside all individually feasible high and middle items of size at most \(C_M\). There are at most \(M/q\) such items. Give each a separate additional bin of rank \(M\). All other high and middle items can be used only in the first part.
\end{lemma}
\begin{proof}
  Every such item has profit greater than \(B/(q2^A)\). The stopping rule for $M$ gives $q2^A\le M/q$. If more than \(q2^A\) items qualified, packing \(q2^A\) separately into the first \(M\) bins would exceed \(B\). The remaining items have size greater than \(C_M\). In the witness remove the set-aside items from their old bins and credit the entire set separately. The profit cannot decrease. Later we pay for these additional bins when returning to the original ranks.
\end{proof}
When \(M=m\) set aside nothing. Always use the original \(B\).

\subsection{Reducing the number of sizes}\label{sub:reduce}
We use the smallest representatives of each profit class as in Chekuri and Khanna~\cite[Sec.~2.2]{ck}. From now on exclude all set-aside items from the candidate lists. For an item \(j\) in band \(i\) put \(\bar p_j=(P_i/q)\lfloor qp_j/P_i\rfloor\). Thus the rounded profit takes one of the \(q\) levels from \(P_i\) to \((2-1/q)P_i\). This costs at most a \(1/q\) fraction of the original profit. The items of any one resulting profit form a class. In each class of band \(i\) retain the smallest \(\lfloor B/P_i\rfloor\) items, or all if fewer. The optimum uses at most this many since each original profit is at least \(P_i\). Replacing its items by the smallest items of the class preserves feasibility and rounded profit. There are at most \(q(1+L)Mq\) retained nonlow items. Call these items candidates.

When \(M<m\) we need a second reduction because every size represented in the second part can require an LP row. Apply the following operation to the late bands. We also apply it to low profits after deleting profits below \(B/(qn)\) and forming bands starting at that value, doubling the lower endpoint until \(\tau\), with the last band truncated. Round these low profits and retain the smallest items per class by the same rule. There are at most \(W+1\) low bands and at most \(W+1\) late bands since \(P_A/\tau\le M\).

We adapt linear grouping~\cite{fl,ck,eberle} to the row bound needed here. In a class of lower band endpoint \(P\) form consecutive groups in increasing size order, each of length \(b_P=\max(1,\lfloor B/(Wq^2P)\rfloor)\) except possibly the last. Increase sizes to the group maximum. Suppose the witness uses the first \(z\) items. For \(b_P>1\) keep only the first \(\max(0,z-b_P)\). Each kept item at index \(i\) has new size no greater than the old size at index \(i+b_P\le z\). Hence it fits that old place even if its group meets an unselected item. The loss is at most \(2Pb_P\le 2B/(Wq^2)\). For \(b_P=1\) the loss is zero. Each class has at most \(2Wq^2+1\) groups, using \(\lfloor x\rfloor\ge x/2\) for \(x\ge1\).

There are at most \((W+1)q\) classes in each application. Thus the loss from increasing sizes in either application is at most \(2(W+1)B/(Wq)\le3B/q\), using \(W\ge2\). The low items below \(B/(qn)\) cost at most \(B/q\) in total. Rounding down the other low profits costs at most \(B/q\). For the final calculation we allow \(6B/q\) for late size changes and \(6B/q\) for all low preprocessing. A low group gives a type with size, profit and multiplicity. For late items we continue to distinguish candidates, aggregating identical sizes and profits only in the second-part coverage rows. All subsequent item sizes include these increases. When \(M=m\) omit both reductions of sizes and keep low items at their original profits.

\subsection{High items and batches of first-part items}\label{sub:initial}
Guess \(N_i\), the number of first-part items in each nonlow band after these operations. Require \(\sum_iN_iP_i\le B\), \(\sum_i N_i\le qM\) and sufficient candidates. The original items underlying the witness counts prove both inequalities. The choices use \(O(L^2)\) bits. A late band with \(N_i=0\) may still supply the second part.

In each high band guess the \(q\) nonnegative counts at the rounded profit levels, with sum \(N_i\). Reject a count exceeding the available supply. At each level take the prescribed number of smallest candidates, breaking ties by index. For the witness counts the selected items fit the corresponding old places in sorted order and have exactly the same rounded profit. Use them as fixed slot demands. There are at most \(q\) in all since \(P_{-1}=2P_0>B/q\).

Enumerate these counts as weak compositions, using the counting argument of~\cite[Claim~2.4]{ck}. Since \(N_{-h}\le 2q\,2^{-h}\) for \(h\ge1\), the cost for that band is
\[
  \log\binom{N_{-h}+q-1}{N_{-h}}=O(q\,2^{-h}(1+h)).
\]
Indeed, for \(z=N_{-h}>0\) the left side is at most \(z\log(e(1+q/z))\), increasing in \(z\), with \(e\) the base of natural logarithms. A zero count needs no choices. Summing gives \(O(q)\) bits, and successive choices of the parts take polynomial work per composition.

Later, when selecting atoms, we need a forward scan with larger batches. For each batch specify a threshold and take the next objects meeting it, skipping all intervening objects below the threshold.
\Needspace{5\baselineskip}
\begin{lemma}[Selection with a fixed batch length]\label{lem:scan}
  Consider an ordered set of available objects of values in \([P,2P)\) and a selected reference subset. For batches of \(B_{\mathrm{scan}}\ge1\) objects, the last possibly shorter, some nondecreasing thresholds give a forward scan of the same cardinality, with no later object at any sorted rank and loss at most \(B_{\mathrm{scan}} P\). For \(B_{\mathrm{scan}}=1\) the loss is zero.
\end{lemma}
\begin{proof}
  Keep a list of the remaining reference objects beyond the scan point. Use their minimum value \(\theta\) as threshold. Take the next batch among eligible objects. All remaining reference objects are eligible, so the batch exists. Remove from the reference list every object taken. If the batch took \(v\) objects outside that list, delete the \(v\) cheapest remaining reference objects as well. There are enough since the batch size did not exceed the old list length. All survivors lie beyond the stopping point. In the union of the objects already taken and the surviving reference list, no prefix count decreases. Indeed, the new objects precede all deletions, and every encountered reference object was taken. This proves sorted domination by induction.

  The next minimum \(\theta'\) is at least \(\theta\), using \(2P\) at termination. Each deletion has value at most \(\theta'\), so the loss is at most \(v(\theta'-\theta)\). Sum with \(v\le B_{\mathrm{scan}}\). For a singleton replacement the cheapest object itself is deleted, so the new object pays for it.
\end{proof}

In each middle or late band order the \(N_i\) witness items of the first part by decreasing size. Put \(b_i=\max(1,\lfloor N_i/q\rfloor)\). If \(b_i>1\), discard the first \(b_i\) items, then round each subsequent batch of \(b_i\) up to its largest size, allowing a shorter last batch. The retained item of original rank \(j\) now fits the old position of rank \(j-b_i\). This is an injection into the old bins. For \(b_i=1\) keep singleton batches unchanged. There are at most \(2q+1\) batches per band, counting ties separately. The total loss is at most \(2\sum_i N_iP_i/q\le2B/q\). Only the witness performs this operation. The algorithm has no list of these batches. In particular an old batch represents places of one size in the comparison packing. The items finally using them can change.

\Needspace{5\baselineskip}
\begin{example}[Reducing the three-bin instance]\label{ex:trial}
  For simple numerical values take the last guess and increase \(q\) to \(10000\) for \(d=2\) in Example~\ref{ex:three}. All densities equal one, so the fractional scan fills the three bins with value \(U=1875\). We get \(B=3750,\ q=10000,\ M=3,\ \tau=1/8\) and \(P_0=1/4\). The bands starting at \(256,128,64\) have indices \(-10,-9,-8\). Try the respective counts \(4,2,0\). In the first band take counts \(1,1,2\) at the levels of \(500,400,300\), respectively. In the next take one each at the levels of \(200,175\). All other counts are zero, leaving out the item of size \(100\). Rounding profits down in steps of \(256/q\) and \(128/q\) gives
  \[
    499.9936+400+2\cdot299.9808+200+174.9888=1874.944 .
  \]
  All selected items are high. We need six slots, no second part and no reservation. This branch illustrates the count and capacity computations. The following sections explain what changes when there are also many items of lower profit.
\end{example}

\section{Packets and profit bands}\label{sec:packets}
For a middle or late item of band \(i\) define its \emph{mass} \(2^{-i}\) and its \emph{key} \(2^is_j\). The product is its size. Its rounded profit lies between \(P_0\) and \(2P_0\) per unit of mass, with the upper endpoint excluded. The total mass of occupied middle and late items is at most \(B/P_0<2q\). We shall also use the word profile for counts divided by a list divisor as in \eqref{eq:size}. We keep these normalized counts distinct from the present mass, which measures profit in units of \(P_0\).

\Needspace{5\baselineskip}
\begin{example}[Sharing a packet]
  Let the mass of a packet be \(1/4\) and its key be 24. It uses six units of capacity. Suppose the permitted bands include bands 3 and 4. An item of band 3 and size 3 has key \(2^3\cdot3=24\). Two items of band 4 and size \(5/4\) each have key 20. The masses sum to \(1/8+2/16=1/4\), and their combined size is \(11/2\le6\). The mass test alone would also admit an item of band 3 and size 4 in place of the first item. The key test excludes it because its key is 32.
\end{example}

\subsection{Creating places}
Divide the consecutive middle indices, starting at zero, into blocks of \(\kappa\) indices, allowing a shorter last block. They will be the leaves of a tree. For a block beginning at \(a\), a \emph{source packet} has mass \(2^{-a}\). It can serve any band in a strictly later block. A packet of key \(v\) reserves volume \(2^{-a}v\). Several whole items can use it if each key is at most \(v\) and their masses sum to at most \(2^{-a}\). The comparison solution will first work with fractions of items.

For every old middle batch in band \(i\) and every bin separately, visit all strictly earlier block starts \(a\) in increasing order. Take as many packets of \(2^{i-a}\) remaining places as possible, giving each the old key \(2^i s'\) for the batch size \(s'\). For \(a>0\) this takes fewer than \(2^\kappa\) packets because the preceding start was \(a-\kappa\). Within its own block a band may still have many places, so we apply the following shorter recursion.

Split each block \(D\) into two intervals at the integer midpoint, and repeat until singletons. Make a \emph{local pool} for the root and every right child of this binary partition. For each old batch and bin process the pools \(I=[l,r)\) containing its band \(i\) in increasing order of \(l\), taking as many packets of \(2^{i-l}\) remaining places as possible. Each such packet retains the old key, has mass \(2^{-l}\) and may be used by any band in \(I\). Each middle index starts exactly one local pool because each interior division starts one right child, leaving the first index for the root. Thus the last pool for \(i\) has \(l=i\) and takes all remaining places.

For a right child let \(p(I)\) be its parent's first index. This is the preceding start on the path to \(i\), since left children keep the parent's first index. For a root set \(p(I)=l-\kappa\), the previous block start. Unless this is the very first root, there are fewer than \(2^{i-p(I)}\) residual places per batch and bin upon arrival. Thus fewer than \(2^{l-p(I)}\) packets arise there.

For a late band \(i\ge A\), take as many packets of \(2^{i-A}\) places as possible per batch and bin. These packets, of mass \(2^{-A}\), form one late pool usable by all late bands. The remaining places of each band are called regular. They have the old batch size. No late item takes part in the transfers between middle blocks.

\Needspace{5\baselineskip}
\begin{example}[Two kinds of packets]
  For illustration take block length four and band 11. One bin has 2323 places of one size in one old batch. Sources zero and four take one packet of 2048 and two of 128, leaving 19 places. The local pools \([8,12),[10,12),[11,12)\) take two packets of eight, one of two and one of one. The packet created at source zero can supply band five. The packets of the three local pools can supply only bands of the last block.
\end{example}

Guess the initial number \(U_a\) of packets at every middle source, \(U_I\) in every local pool and \(U_*\) on the late packet list. Require that each count be at most \(qM\) and that
\[
  \sum_a U_a2^{-a}+\sum_{I=[l,r)} U_I2^{-l}+U_*2^{-A}\le B/P_0.
\]
In addition, for each middle block \(D\) require
\begin{equation}\label{eq:local-mass}
  \sum_{I=[l,r)\ \mathrm{local\ in}\ D} U_I2^{-l}
  \le \sum_{i\in D}N_i2^{-i}.
\end{equation}
The comparison trial passes all these tests. Each packet accounts for at least one of the at most \(qM\) places. Charging each place its lower profit endpoint gives the global mass bound. A local packet in \(D\) uses only places from \(D\), and each place contributes to at most one packet. Omit empty physical lists and set omitted requests to zero. In particular there is no need to identify the original items within a packet. A leaf without source packets can still receive transfers. A band with no original places may still contribute candidates to an eligible pool.

\subsection{Divisors for physical lists}\label{sec:scales}
At a middle source set \(g_a=\max\{1,\lceil U_a/q\rceil,\lceil2^a/J^3\rceil\}\). Then \(g_a\le2^{a+1}\) and \(\sum_a g_a2^{-a}\le2+2+A/J^3\le5\). Set \(g_*=2^A\) on the late packet list if present. Its total divided by \(g_*\) is less than \(2q\). For each late band with \(N_i>0\) use divisor \(K_i=\max\{N_i/q,2^i/L\}\) on the regular list. The sum of \(K_i2^{-i}\) over these bands is at most three, and each old batch has at most \(K_i\) places.

For a block \(D\) put
\[
  z_D=\max\{2^{-3\kappa},q^{-1}\sum_{i\in D}N_i2^{-i}\},
  \qquad f_D=\lceil\log z_D\rceil .
\]
Thus \(-3\kappa\le f_D\le 1\). For a local pool \(I=[l,r)\) in \(D\) take
\[
  g_I=\max\{1,\lceil U_I/q\rceil,\lceil 2^{l+f_D}/\kappa^3\rceil\}.
\]
\Needspace{5\baselineskip}
\begin{lemma}[A bound on the sum over bands]\label{lem:scales}
  For every trial passing the count and mass tests, \(g_I\le 2^{\max(0,l+f_D)}\) and \(\sum_I g_I2^{-l}\le6\).
\end{lemma}
\begin{proof}
  By \eqref{eq:local-mass} and the definition of \(z_D\), \(U_I2^{-l}\le qz_D\). Since \(z_D\le 2^{f_D}\), both ceilings in \(g_I\) are at most \(2^{\max(0,l+f_D)}\). There are at most \(A\le J^3\) blocks and \(\sum_D2^{f_D}\le2\sum_D z_D\le6\). Each block has at most \(\kappa\) local pools. Using the distinct starts and the total mass bound, the sum is at most \(2+2+6/\kappa^2\le6\).
\end{proof}
The shift \(f_D\) will also be used in the tree on bins. In particular, even a block containing very little profit will require only a few simultaneously recorded lists.

\section{A tree of transfers}\label{sec:network}
\subsection{The routes}
The tree in this section is on profit bands. Later we use a different binary tree on bins. Number the middle blocks in order and pad them on the right to a power of two with empty leaves. Use the complete binary interval tree on these leaves. Its height \(D_0\) is at most \(\kappa+7\), since there are at most \(64H\) leaves before padding and \(\kappa=\lceil\log(H+2)\rceil\). Starting at the root mark levels \(0,\chi,2\chi,\ldots\) and the leaf level, without duplication. In the tree of marked nodes the children of an internal node are its marked descendants at the next marked level, in their original order. There are at most \(R_{\mathrm{br}}=2^\chi\) such children. Put \(p_0=\max(1,\lceil D_0/\chi\rceil)=O(1+\kappa/\chi)\). If there is one block, there are no transfers and the construction involving them can be omitted.

Each marked node \(D\) has two distinct junctions, at the beginning and the end of its leaf interval. A junction is a site where incoming mass can be passed to outgoing lists at the same or a smaller key. The following \emph{transfer lists} connect senders to receivers. All senders on one list may supply all its receivers.
\begin{enumerate}
  \item For every internal marked node \(D\), its export list has the ends of its children as senders and the end of \(D\) as sole receiver. Its import list has the beginning of \(D\) as sole sender and the beginnings of the children as receivers. The unused lists at the root can be omitted.
  \item In the binary tree between \(D\) and its marked children, take each internal binary split. Its \emph{bridge} sends from the ends of all marked children in the left half to the beginnings of all marked children in the right half of this split. Each binary split gives exactly one bridge.
  \item At a leaf the source packets enter at its end. At its beginning a terminal list sends to the band junctions of this block. Only actual bands can receive. These terminal lists have a single sender. Empty padding has neither supply nor demand.
\end{enumerate}
In particular the end of a leaf is not connected directly to its beginning.
\Needspace{5\baselineskip}
\begin{lemma}[Paths between blocks]\label{lem:route}
  Every path from a source to a band uses one bridge and ends in a strictly later leaf. Conversely, in the full graph before pruning zero lists, each earlier source can send to every band of a later leaf. A path uses at most \(2p_0+1\) lists other than its bridge.
\end{lemma}
\begin{proof}
  In the full graph, before using a bridge, an end can only go to another end by going up the marked tree. A bridge reaches a beginning in the right half of its split. From there one can only descend to beginnings, finally using a terminal list. For the converse use the lowest binary split separating the two leaves. Ascend to the end of the marked child on the source side below that split, cross, and descend on the target side. There are at most \(p_0\) edges in either vertical direction.
\end{proof}
\Needspace{14\baselineskip}
\begin{example}[A transfer across eight blocks]
  Number the leaves from 0 to 7. To illustrate the route, mark levels \(0,2,3\). Follow one portion from the end of leaf 1 to a band in leaf 6. The gray lines indicate membership of a leaf in a marked interval. The arrows give the route.
  \begin{center}
    \begin{tikzpicture}[x=1.42cm,y=1cm,>=stealth,font=\small]
      \foreach \x in {0,...,7}{
          \node[draw=ink!60,inner sep=3pt,minimum width=7mm] (l\x) at (\x,0) {\x};
        }
      \foreach \n/\i/\j/\k in {0/0/1/2,1/2/3/4,2/4/5/6,3/6/7/8}{
      \node[draw=ink!60,fill=ink!5,inner sep=3.5pt] (a\n) at (\i+0.5,1.18) {\([\i,\k)\)};
      \draw[black!30] (l\i.north) -- (a\n.south);
      \draw[black!30] (l\j.north) -- (a\n.south);
      }
      \draw[sea,very thick,->] (l1.north) -- (a0.south) node[midway,right=3pt] {export};
      \draw[sea,very thick,->] (a0.north) -- (0.5,1.99) -- node[midway,above] {bridge at the root split} (6.5,1.99) -- (a3.north);
      \draw[sea,very thick,->] (a3.south) -- (l6.north) node[midway,left=3pt] {import};
      \draw[sea,very thick,->] (l6.south) -- ++(0,-.55) node[below] {band in leaf 6} node[midway,right] {terminal};
      \node[below=1.6pt] at (l1.south) {source};
    \end{tikzpicture}
  \end{center}
  The export list of \([0,2)\) reaches the end of that interval. The bridge takes the portion to the beginning of \([6,8)\). Its import list reaches the beginning of leaf 6. Only the terminal list is needed from there. No intermediate leaf handles the portion.
\end{example}

\subsection{Representatives chosen in the witness}\label{sub:represent}
Divide every middle or late candidate \(j\) in band \(i\) into \(w_i=2^{R_0-i}\) equal pieces called atoms. Each has mass \(\nu=2^{-R_0}\) and value \(\bar p_j/w_i\in[\tau,2\tau)\) on the same \(q\) levels across bands. It keeps the key \(2^is_j\). Sort atoms by increasing key, resolving ties by candidate and atom numbers. The occupied mass in the witness never exceeds \(2q\). For a scan on an interval of bands freeze every occupied atom outside the particular set of assignments being replaced, including second-part assignments. Scan the free atoms and those being replaced, always within the designated bands.

\Needspace{5\baselineskip}
\begin{lemma}[Selection and coding]\label{lem:selectkeys}
  Suppose the old positions in a scan have total mass \(W_{\mathrm{scan}}\) and are occupied by eligible atoms. Let \(u\) be a positive multiple of \(\nu\). For a loss of at most \(7uP_0\) one may retain \(\max(0,\lfloor W_{\mathrm{scan}}/u\rfloor-2)\) equal groups of mass \(u\). Each group has a representative candidate key lying between all assigned keys and all old receiving keys. In order of increasing group key, these representatives can be specified by a nondecreasing sequence of threshold levels and a sequence of integer ranks. The ranks may increase or decrease. If the total occupied mass within the designated bands just before the scan is at most \(Z\), then the absolute rank changes from zero sum to at most \(4Z/u\), including on any subsequence.
\end{lemma}
\begin{proof}
  Repeat each old slot key once per atom of capacity. The old atoms fit in the sorted positions. Apply Lemma~\ref{lem:scan} to available atoms with batch length \(u/\nu\), denoted by \(b\). The selected atoms still fit in sorted order and the loss is at most \(b\tau=uP_0\).

  For full batch \(j\) count all eligible atoms meeting its threshold through the stop of that batch, including frozen ones, and denote this number by \(E_j\). Use the key at eligible rank \(b l_j\) in the full order, where \(l_j=\lfloor E_j/b\rfloor\). This atom lies in the segment traversed in the batch because at least \(b\) eligible atoms were newly encountered and \(b l_j>E_j-b\). The atom may be frozen. Only its key is used. Place scanned batch \(j\) at the representative of batch \(j+1\) in the positions of old block \(j+2\). The new keys fit the representative by the segment order. Sorted domination at rank \((j+1)b\) bounds the representative by the old key at that rank. Thus every receiving position suffices. We discard at most two full batches and one incomplete batch, hence fewer than \(3b\) atoms. This holds also if there were fewer than three full batches. Including the first scan, the loss is at most \(b\tau+3b\cdot2\tau=7uP_0\).

  As thresholds increase, the eligible count on the old prefix cannot grow. Each positive increment in \(E_j\) is at most the newly encountered eligible count. Every such atom is frozen or taken, and the segments are disjoint. The frozen atoms in these bands plus the entire scan have mass at most \(Z\). With \(l_0=0\) we get \(\sum_j(l_j-l_{j-1})_+\le Z/u+\lfloor W_{\mathrm{scan}}/u\rfloor\le2Z/u\). Downward movement is at most upward movement. The triangle inequality proves the claim for subsequences. Raising the threshold can exclude many early atoms, so the eligible rank can drop even when the next representative is farther along the list. The decoder only needs the complete order, \(b\), the thresholds and the ranks \(l_j\).
\end{proof}

First apply the scan to each local pool \(I=[l,r)\) within a block \(D\) with \(u=g_I2^{-l}\), allowing the candidates of the bands in \(I\). Sort the old packets by key and then by old batch and bin. A receiving block consists of whole packets because \(u\) is a multiple of their mass. All \(g_I\) packets of a retained group take the representative key. Scans stay within their block and never increase its occupied mass. Thus \(Z\le qz_D\) and the rank variation is at most \(4q\kappa^3\). Apply the scan also to the late packet list with \(u=1\), keeping the regular and second-part uses frozen. A group has \(2^A\) whole packets, and rank variation is at most \(8q\). These two applications cost at most \(7(6+1)P_0\). Regular slots keep their sizes and assignments.

In the original source packets each occupied position belonged to a band of a later leaf. Assign its atoms to the unique bridge of the lowest binary split separating those two leaves. Guess for each bridge \(E\) the initial mass \(W_E\), a multiple of \(\nu\). Check \(\sum_E W_E\le2q\). The set of eligible bands for this bridge is the entire right half \(I_E\) of its split. Define
\[
  Z_E=\sum_{i\in I_E} N_i2^{-i},\qquad
  u_E=\nu\left\lceil\frac{\max\{W_E/q,Z_E/(q(D_0+1))\}}{\nu}\right\rceil .
\]
Omit bridges of zero initial mass. For all others \(\sum_E u_E\le8\). Indeed the first terms sum to at most two, and the second terms sum to at most two since an index is in at most \(D_0\) right halves. The number of bridges is less than twice the number of unpadded leaves, at most \(2(R_0+1)\), and \((R_0+1)\nu\le1\).

Process these bridges from the bottom of the binary tree upwards. In a scan on \(E\) the old positions are all atoms assigned to that bridge, with their original packet keys. Use the right half \(I_E\) and group mass \(u_E\). Every previous scan on an intersecting right half has used a subset of \(I_E\), since right halves are nested or disjoint. Local scans stayed inside leaves, and \(I_E\) is a union of whole leaves. Hence the occupied mass in \(I_E\) is at most \(Z_E\). The scan gives at most \(q\) groups and rank variation at most \(4q(D_0+1)\) on that bridge. The profit cost is at most \(56P_0\) over all bridges.

For now an atom travels at its group representative key throughout its route. Its source is the old packet position to which the scan sent it. Its destination is the band of the newly selected atom. These may differ from the original pair. The source remains in the left half and the destination in the right half. The same bridge therefore works by Lemma~\ref{lem:route}. All middle candidates are still used to total fraction at most one, because every scan froze the other uses. The ideal routes just constructed use no transfer slack.

\subsection{Recording physical source packets}\label{sub:source}
At a source \(a\), sort its \(U_a\) packets by increasing original key, resolving ties by old batch and then bin. In each full block of \(g_a\) consecutive packets give all its packets the greatest bridge representative key no larger than the first key in that block. Use the representatives of all bridges as the set of possible keys. If there is no such key, omit the block. Discard a shorter last block. No physical volume increases. At every threshold equal to a required representative, all eligible old packets still suffice except possibly in the block straddling this threshold and the last block. Thus the ideal outgoing mass has prefix shortage at most \(2g_a2^{-a}\) at this source. We allow this shortage in a junction inequality below. No further scan is needed.

\Needspace{5\baselineskip}
\begin{lemma}[Contribution of one bin]\label{lem:span}
  For a source \(a>0\), summing over its retained groups the largest number of packets per group contributed by one bin gives at most
  \[
    2^\kappa\big((2q+1)A+q\big).
  \]
  On a local pool \(I=[l,r)\) outside the very first root this bound is replaced by \(2^{l-p(I)}((2q+1)\kappa+q)\).
\end{lemma}
\begin{proof}
  In either sorted list, units of an old batch are consecutive by the tie rule. Count the number of old batches touched by each receiving block. The first costs one per block, and every further batch costs a distinct change in the sorted order. There are at most \(q\) full blocks because the divisor is at least the initial count divided by \(q\). There are at most \((2q+1)A\) old batches over the middle bands and \((2q+1)\kappa\) in a single leaf. Multiply by the per-batch per-bin remainders proved in Section~\ref{sec:packets}.
\end{proof}

\subsection{Junction inequalities and exact transfer records}\label{sub:junction}
The algorithm uses all distinct middle candidate keys, ordered from largest to smallest. At each end of a transfer list \(E\) and for each incident junction create nonnegative variables for amounts at these keys. We call such an incidence a port. A sender records an amount put onto a list, a receiver an amount taken from it. These are separate variables in the respective junctions. Write \(F(v)\) for the cumulative amount at keys at least \(v\) of any port \(F\). For each transfer list require
\begin{equation}\label{eq:list}
  \sum_{\text{senders}} F(v)-\sum_{\text{receivers}}F(v)\ge0\qquad\text{for all }v .
\end{equation}
The dynamic program enforces this inequality by addition. At each junction \(P\) we impose the local inequality
\begin{equation}\label{eq:port}
  \sum_{\text{received at }P}F(v)+\delta_P
  \ \ge\ \sum_{\text{sent at }P}F(v)\qquad\text{for all }v.
\end{equation}
At a source add to the left the mass it claims from the physical source packets. At a band add to the right the mass of its requested items at their own keys. Amounts are measured in mass, so a physical packet contributes \(2^{-a}\) and a fraction \(x\) of a band-\(i\) candidate contributes \(2^{-i}x\). The constants \(\delta_P\) below are a budget for one ordered shortage at each junction, regardless of the number of keys.

For each list \(E\) guess its ideal mass \(m_E\) after the scans, in multiples of \(\nu\). For a bridge this is its number of retained groups times \(u_E\). Impose \(m_E\le2q\) and
\[
  \sum_{E\ \mathrm{not\ a\ bridge}}m_E\le 2q(2p_0+1),\qquad
  \sum_{E\ \mathrm{terminal}}m_E\le2q
\]
by Lemma~\ref{lem:route}. Omit zero lists and their ports. Put
\[
  b_E=\begin{cases}
    u_E             & \text{on bridges},             \\
    m_E/q           & \text{on terminal lists},      \\
    m_E/(q(2p_0+1)) & \text{on imports and exports},
  \end{cases}
  \qquad \lambda_E=b_E/(4R_{\mathrm{br}}^2).
\]
In particular \(\sum_E b_E\le12\). The mesh \(\lambda_E\) limits the magnitude of the integers used for transfer amounts. It is not used to group the keys of imports and exports. The next step is what reduces the number of these keys.

\subsection{Moving mass on ordered lists}\label{sub:reuse}

We now bound the number of keys on each import or export list. Several moves can share one allowance because we measure the maximum error over thresholds. For instance, moving one unit from 2 to 4 and one from 6 to 9 increases the mass at or above any threshold by at most one unit.

Consider a finite rooted tree and finitely many portions of divisible mass. Each portion enters once, at a specified vertex, with an initial key on a common ordered line and a prescribed path to a leaf below that vertex. The path may have length zero. At each vertex combine the inherited mass with the new arrivals. At designated vertices we may move mass to larger keys already present there. Fractions of the same portion may acquire different keys. At a split every fraction follows its prescribed path, keeping its current key. The cost at a vertex is the largest increase, over all thresholds, in the mass at or above a threshold, measured from just after arrival to the end of the operations there.

\Needspace{5\baselineskip}
\begin{lemma}[Compression along a tree]\label{lem:shifts}
  Let \(k\ge7\), \(c=\lceil\log k\rceil\) and \(q\ge1\) be integers. Suppose each path from the root contains at most \(2k\) designated vertices and at most \(2qk\) distinct initial keys enter along that path. If the total entering mass is \(W_0\), after compression each designated vertex has at most
  \[
    K_0=2^{60}qc
  \]
  distinct keys, at total cost at most \(W_0/q\). Every key used at a vertex comes from an arrival there or at an ancestor. The same assertion holds with all comparisons reversed.
\end{lemma}

In the application \(k=\kappa\) and \(c=\chi\). We construct a convex potential whose increase pays for simultaneous moves whenever the list is long. Convexity will also let us compare a parent with all its children at once.

\paragraph{The potential.}
Put \(a=2^{-16c}\), \(\lambda=a/4\) and \(\zeta=10^{-3}\). Define the convex function \(f\) by \(f(0)=0\) and
\[
  f'(x)=\ln\big(\min\{1,\max\{\lambda,x\}\}\big)\qquad(x\ge0).
\]
For amounts of similar magnitude the derivatives are close. To reward moving mass between such keys we allow a pair of terms \(f(x)+f(y)\) to be replaced by an affine function with slopes differing by \(2\zeta\). Use reference values \(r=a(1+\zeta/16)^j\) for integers \(j\ge0\) with \(r\le1/2\). There are at most \(2^{20}c\) values since \(\ln(1+\zeta/16)\ge\zeta/32\). Put
\begin{equation}\label{eq:tangent}
  A_r(x,y)=2f(r)+(\ln r)(x+y-2r)+\zeta(y-x)+\zeta^2 r .
\end{equation}

\Needspace{5\baselineskip}
\begin{lemma}[Error of the affine approximation]\label{lem:tangent}
  Write \(D_r(x,y)=A_r(x,y)-f(x)-f(y)\).
  \begin{enumerate}
    \item If \(x,y\in[r,r(1+\zeta/16)]\), then \(D_r(x,y)\ge\zeta^2r/2\).
    \item For all \(x,y\ge0\), \(D_r(x,y)\le3\zeta^2r\). If \(D_r(x,y)>0\), then \(x,y\in(0.99r,1.01r)\).
  \end{enumerate}
\end{lemma}
\begin{proof}
  Put \(E_r(x)=f(x)-f(r)-(x-r)\ln r\). On the interior of \([r/2,2r]\) we have \(f''(x)=1/x\). Integration gives
  \[
    (x-r)^2/(4r)\le E_r(x)\le(x-r)^2/r.
  \]
  Now \(D_r=\zeta^2r+\zeta(y-x)-E_r(x)-E_r(y)\). In the first case \(E_r(x)+E_r(y)\le2\zeta^2r/16^2\) and \(\zeta(y-x)\ge-\zeta^2r/16\). For either sign, the concave function \(\pm\zeta(x-r)-E_r(x)\) attains its maximum at \(re^{\pm\zeta}\) by the derivative formula. Completing the square in the lower bound on \(E_r\) bounds this maximum by \(\zeta^2r\). At \(0.99r\) and \(1.01r\) the function is at most \((10^{-5}-10^{-4}/4)r=-15\zeta^2r\), and it decreases farther out. This proves both assertions.
\end{proof}

Fix the finite ordered set of all initial keys in the tree. Extend every vector of amounts by zeros on absent keys. A collection \(\mathcal P\) of triples \((i,j,r)\) pairs keys \(i<j\) at reference value \(r\). Each key may occur in at most one pair. For each fixed \(r\) the closed intervals \([i,j]\) must be disjoint. Intervals for different reference values may overlap. Define
\[
  \Phi_{\mathcal P}(x)=\sum_i f(x_i)
    +\sum_{(i,j,r)\in\mathcal P}D_r(x_i,x_j),
  \qquad
  \Phi(x)=\max_{\mathcal P}\Phi_{\mathcal P}(x).
\]
Each \(\Phi_{\mathcal P}\) is a sum of convex terms on unpaired keys and affine terms on pairs. All slopes lie in \([-16c,0]\), including \(\ln r\pm\zeta\). Thus the finite maximum \(\Phi\) is convex and \(16c\)-Lipschitz in the \(\ell_1\) norm.

Choose a maximizing collection with the fewest pairs. Each correction is positive, since otherwise removing its pair would improve the value or reduce the number of pairs. By Lemma~\ref{lem:tangent} both endpoints have positive mass and their sum exceeds \(r\). For \(\sum_i x_i\le q\) the corrections therefore sum to at most \(3\zeta^2q\). Using the empty collection for the lower bound gives
\begin{equation}\label{eq:potcap}
  -16cq\le \Phi(x)\le q,\qquad \Phi(0)=0.
\end{equation}
The maximizing collection serves only in the proof. The knapsack algorithm never computes it.

\begin{proof}[Proof of Lemma~\ref{lem:shifts}]
  \emph{Normalization and rounding.}
  Let \(w_v\) be the total mass destined for leaves in the subtree of \(v\), including mass yet to enter. Ignore vertices of weight zero. At \(v\) multiply masses by \(q/w_v\) to obtain the vector \(x\), so \(\sum_i x_i\le q\). A cost \(b\) in these units costs \(w_v b/q\) in the original units.

  At a designated vertex round the cumulative amounts along the positive keys in increasing order down to multiples of \(a\), leaving the final total unchanged. Take successive differences. To see the effect on individual portions, lay them out in key order along a line and keep their destination labels fixed. Each boundary moves left by less than \(a\), so mass moves only to the right, with cost at most \(a\). Each coordinate changes by at most \(a\), and no new key appears. There are at most \(2qk\) positive keys by the path hypothesis, so the potential drops by at most \(16c(2qk)a\). All amounts except possibly the rightmost are now multiples of \(a\). Subsequent moves at this vertex preserve this property.

  \emph{Counting pairs.}
  Suppose the number \(N\) of positive keys exceeds \(K_0\). Choose a maximizing collection as above. Classify each unpaired key of amount in \([a,1/2]\) by the largest reference value \(r\) at most its amount. If there are \(s_r\) pairs at \(r\), each of the \(s_r+1\) gaps between and outside their intervals contains at most one unpaired key of this class. Two would give a new pair with positive correction. Each interval contains at most fifteen such keys. Otherwise we could replace its pair by eight pairs on sixteen of these keys in order, gaining at least \((8/2-3)\zeta^2r>0\) by Lemma~\ref{lem:tangent}. Both changes respect all interval restrictions.

  At most \(2q\) amounts exceed \(1/2\) and at most one positive amount is smaller than \(a\). Thus for \(s=\sum_r s_r\),
  \[
    N\le 2q+1+2^{20}c+18s,\qquad s\ge N/20 .
  \]

  \emph{Simultaneous moves.}
  On the positive keys in increasing order let \(d_i\) be the partial derivatives of the chosen \(\Phi_{\mathcal P}\). For every feasible change \(h\) supported on these keys,
  \[
    \Phi(x+h)-\Phi(x)
    \ge\Phi_{\mathcal P}(x+h)-\Phi_{\mathcal P}(x)
    \ge\sum_i d_i h_i .
  \]
  Write \(V\) for the sum of absolute differences between consecutive derivatives.

  If \(V\ge2^{-26}N\), the positive differences sum to at least \((V-16c)/2\ge V/4\), since \(N>K_0\). Choose the odd or even edges of this ordered path with the greater sum of positive differences. Move \(a\) to the right on each chosen edge of positive difference. The edges have disjoint endpoints and each donor precedes the last key, so has at least \(a\) available. The cost is at most \(a\) and the gain is at least \(aV/8\).

  If \(V<2^{-26}N\), call a pair at \(r\) good when every derivative from its left through its right endpoint belongs to \([\ln r-1,\ln r+1]\). Interpolate the derivatives linearly between consecutive keys. For a failed pair the graph travels vertically at least \(1-\zeta\) from the starting height \(\ln r-\zeta\) before first leaving this interval. At fixed \(r\) the charged pieces are disjoint. At any height at most \(2^{17}\) different reference intervals overlap, by the spacing \(\ln(1+\zeta/16)\ge\zeta/32\). Thus at most \(2^{17}V/(1-\zeta)\le2^{18}V<N/256\) pairs fail. At least \(N/32\) pairs are good.

  Move \(a\) from the left to the right endpoint of each good pair. Each threshold crossed has a last positive key strictly below it. The derivative at that key lies in the reference interval of every crossing pair, and at most one pair per reference value crosses. The cost is at most \(2^{17}a\). Each pair contributes \(2\zeta a\) to the gain bound by \eqref{eq:tangent}.

  In either case, writing \(b\) for the cost bound \(a\) or \(2^{17}a\), the gain is at least \(2^{-32}Nb\). Indeed the respective bounds are \(2^{-29}Na\) and \(N\zeta a/16\ge2^{-32}N2^{17}a\). Choose a maximizing collection afresh while \(N>K_0\). No new keys occur, and the fixed positive lower bound on each gain implies termination by \eqref{eq:potcap}. The increase at each threshold is at most the sum of the costs of these rounds and the initial rounding.

  \emph{Summing over the tree.}
  Let \(x^v\) be the final vector at an internal vertex and \(y^{v'}\) the vector inherited by child \(v'\) before arrivals. Each fraction keeps its destination. Thus \(\sum_{v'}w_{v'}=w_v\) and \(w_v x^v=\sum_{v'}w_{v'}y^{v'}\). By convexity,
  \[
    w_v\Phi(x^v)\le\sum_{v'}w_{v'}\Phi(y^{v'}).
  \]
  Arrivals of original mass \(m_v\) decrease the weighted potential at \(v\) by at most \(16cq m_v\) by the Lipschitz bound. Each unit of mass contributes to the weights of at most \(2k\) designated vertices. Summing from the zero initial potential to the leaves, whose weighted potentials sum to at most \(qW_0\), bounds the total weighted gain from simultaneous moves by
  \[
    qW_0+16cq W_0+(2kW_0)16c(2qk)a\le20cq W_0 ,
  \]
  since \(a\le k^{-16}\). Returning to the original units, the total cost of rounding and all simultaneous moves is at most
  \[
    \frac{2kaW_0}{q}+\frac{2^{32}}{qK_0}\,20cq W_0
    =\frac{W_0}{q}\left(2ka+20\cdot2^{-28}\right)\le\frac{W_0}{q}.
  \]
  The zero-mass case is immediate. Every move uses keys already present at the vertex. Reversing the key order gives the other direction.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Applying the compression to both directions}

\Needspace{5\baselineskip}
\begin{lemma}[Transfer amounts and junction allowances]\label{lem:quantize}
  One can specify nonnegative \(\delta_P\) by guesses, with \(\sum_P\delta_P\le30\), so that the witness obeys \eqref{eq:port} and satisfies \eqref{eq:list} with equality at every key. Its port amounts on \(E\) are multiples of \(\lambda_E\), with total sent mass at most \(m_E\). A bridge or terminal uses at most \(q\) keys, and an import or export at most \(2^{60}q\chi\) keys. Every key on an import or export of \(D\) is a representative of a bridge whose binary split node is a strict ancestor of \(D\).
\end{lemma}
\begin{proof}
  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 1. Traverse the marked tree twice from the root.}
  Keep the two ends of each bridge at the key chosen in Section~\ref{sec:network}. The two traversals use the portions on the ideal routes immediately after the bridge scans. For imports follow each portion from its bridge to its destination leaf. For exports trace it \emph{backwards} from the bridge to its source leaf. The two traversals are independent. If they split the same portion differently, take the common refinement. No new choice of items or of endpoints is involved.

  In either traversal a portion enters at the marked child where its bridge meets a beginning or end. Apply Lemma~\ref{lem:shifts} with \(k=\kappa\) and \(c=\chi\), operating at the proper internal marked nodes. The marked height is at most \(D_0\le \kappa+7\le2\kappa\). For a path ending at a leaf, every bridge contributing an arrival has a binary split node strictly above the child receiving the arrival, hence strictly above the leaf. The path encounters at most \(q D_0\le2q\kappa\) distinct initial keys. The same argument for the path to any internal node \(D\) proves the assertion on the location of its keys. Use the resulting key of every portion on both ends of the vertical list at \(D\), including its incidence at the appropriate child. The leaf itself needs no compression.

  On imports move to larger keys. At the beginning of \(D\) the outgoing list can exceed the incoming prefix by at most the cost of the operation there. On exports move to smaller keys in the backward traversal. Now the list being compressed is \emph{incoming} in the actual network at the end of \(D\). Its prefix can fall short of the outgoing one by at most the mass crossing that threshold. For equal total masses this is the increase on the complementary prefix in reverse order. Thus in either case the cost is an allowance in \eqref{eq:port}. Each traversal has entering mass at most \(2q\), so the sum of these allowances is at most four.

  Guess the allowances rounded \emph{up} to multiples of \(1/(1024J^2)\) and require their sum to be at most five. There are fewer than \(8A\) vertical lists, since padding less than doubles the number of leaves and there are at most two lists per internal binary node. As \(A=64H\) the total increase is below one. This guess avoids computing any potential, derivative or normalized amount in the algorithm.

  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 2. Check leaf endpoints.}
  On each terminal list round the original bridge keys up in consecutive groups of mass \(m_E/q\), splitting amounts if necessary. This costs at most \(m_E/q\) at its one sender because incoming keys are at least the original ones. The band junctions can only benefit, as each candidate key is at most its bridge key. At a source the ideal outgoing amounts use original or decreased keys. Use the exact new physical packet counts for its claims. Add \(2g_a2^{-a}\) at that junction by Section~\ref{sub:source}, even when no packet survives. The two budget sums are at most two and ten.

  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 3. Use a common grid.}
  For each ordered sender--receiver pair on \(E\), take its cumulative amounts after the preceding changes and round them down to multiples of \(\lambda_E\). Use the resulting differences on \emph{both} sides of the pair. They are nonnegative, introduce no new key and do not increase the total. The receiving junction loses less than \(\lambda_E\) per pair in any prefix. The sender's task only becomes easier. Add \(\lambda_E\) to the receiver's budget for each possible pair, including unused pairs. There are at most \(R_{\mathrm{br}}^2\) pairs on each list, including a terminal list since \(\kappa\le R_{\mathrm{br}}\). Equality in \eqref{eq:list} is preserved exactly. The total new budget is at most \(\sum_E b_E/4\le3\).

  All allowances together are at most \(5+2+10+3=20<30\). They are defined by the guesses before solving the linear programs. These programs require nonnegativity and the displayed inequalities for the ports. They do not require integrality on a grid, pairs of keys or paths of individual portions.
\end{proof}

\Needspace{5\baselineskip}
\begin{example}[An export read in the two directions]
  Suppose the outgoing amounts at the end of \(D\) are one unit each at keys \(2,4,6,9\). In the backward traversal lower \(4\) to \(2\) and \(9\) to \(6\). The actual incoming export list now supplies two units at \(2\) and two at \(6\). At threshold \(8\) the shortage is one, at \(6\) it is zero, and at \(4\) it is one. One allowance suffices. If the two units at \(6\) originate in different child subtrees, each child keeps its own unit when the backward traversal continues.
\end{example}
\Needspace{5\baselineskip}
\begin{example}[A list with two senders]
  Suppose the cumulative amounts of the two sender--receiver pairs at three keys are \((0.26,0.31,0.49)\) and \((0.08,0.27,0.41)\), with one common receiver. For an illustrative mesh of \(0.1\) the sent vectors become \((0.2,0.3,0.4)\) and \((0,0.2,0.4)\). Give the receiver exactly \((0.2,0.5,0.8)\). Rounding its aggregate separately would give \((0.3,0.5,0.9)\) and destroy equality. The error paid at the receiver is below \(0.2\) at each threshold.
\end{example}
All counts, list masses and band totals guessed so far have \(O(L)\) bits per number. There are \(O(L)\) bands, leaves, binary splits and marked nodes. The guessed ideal list totals \(m_E\) after the scans and before compression and gridding are multiples of the atom mass \(\nu\). Individual moves and terminal groups of mass \(m_E/q\) may split atoms. The port grid is a separate discretization. Ratios defining the grids and the individual terms of the budgets have \(O(L)\) bits. The tests round budget summands separately to the working grid of \cref{sec:pricing}. The guesses cost \(O(L^2)\) bits besides the high items.

\section{Capacities, reservations and fractional allocation}\label{sec:allocation}
\subsection{Recording capacities}
We associate a \emph{rank label} with each rounded capacity, namely the first rank of its block. This number records a capacity guarantee. A DP label describes the information a subtree passes to its parent.
Partition ranks into intervals \([R,2R-1]\) for powers of two \(R\), truncating at \(M\). Within such an interval use consecutive blocks of length \(\max(1,\lfloor R/q\rfloor)\) except for the last, and give every bin the capacity of the first rank of its block. Round upward even in the first part. In the following test the available capacities are indicated by tokens. A token of a block means that the bin is allowed the rounded capacity of that block. Every bin, even one containing no items, must use exactly one token. The desired number of tokens of each block equals its length. We will permit a bounded excess in prefixes of these counts.
Use one list per rank interval with positions in order of increasing rank. For \(R<q\) the divisor is \(1/8\) and every block has length one. Otherwise use \(R/q\). In the latter case a position has normalized multiplicity at most one, and its contribution from one bin is at most \(q/R\). Each interval has at most \(2q+1\) positions. We shall bound \emph{excesses} on token prefixes, since using too many large capacities makes reconstruction difficult.

Round the capacities in the second part upward in consecutive blocks. Starting at rank \(r=M+1\), take \(\lfloor r/q\rfloor\) bins or the remainder if shorter, assign capacity \(C_r\) throughout, and continue at the next unused rank. The number of blocks is \(O(qW)\) since the starting rank grows by at least a factor \(1+1/(2q)\) except at the end. Denote the block multiplicities by \(b_g\).
The final assignment is proved in Section~\ref{sec:return}.

\subsection{Reserving space}\label{sub:reserve}
We guess space for low-profit items, an approach also used in~\cite{eberle}. A reservation of volume \(S>0\) creates one first-part list with \(Mq-M\) slots of size \(S/(Mq)\) and divisor \(M\). If \(M\) bins have total free volume at least \(S\), the sum of the numbers of whole units fitting in them is at least \(Mq-M\), since flooring loses less than one per bin. Conversely a normalized deficit at most three leaves at least \((1-4/q)S\) space. Consolidate the units within each bin. For \(S=0\) omit the list.

If \(M=m\), try every attainable fractional low profit \(V\) that is a multiple of \(B/q\) up to \(B\). Take the minimum fractional volume \(S\) earning \(V\), using nonincreasing density. An exchange of equal volumes proves optimality of this order. The guess just below the witness low profit loses at most \(B/q\) and needs no more than its volume.

If \(M<m\), try zero and volumes \(s_{\min}2^j(1+t/q)\) for integers \(j\ge0\), \(0\le t<q\) up to the total first-part capacity, where \(s_{\min}\) is the smallest positive input size. Consecutive guesses have ratio at most \(1+1/q\), also across a power of two. For a positive witness low volume in the first part choose the largest guess no greater than this volume. Dividing the first-part low fractions by \(1+1/q\) now suffices, losing at most \(B/q\). There are polynomially many guesses in \(q\) and the bit length of the endpoints. These low fractions are part of the LP below.

\subsection{Fractional requests and the local systems}\label{sub:implicit}
Use one high list with the selected demands and divisor \(1/8\). The reservation and capacity tokens were defined above. A regular list uses all candidate sizes of its band, with divisor \(K_i\) and per-bin count bound \(N_i\). A local pool \(I=[l,r)\) uses every candidate key \(v\) of its bands, divisor \(g_I\), count bound \(U_I\) and slot size \(2^{-l}v\). A source \(a\) uses all middle candidate keys \(v\), divisor \(g_a\), count bound \(U_a\) and size \(2^{-a}v\) for one slot. The late packet list uses all late candidate keys \(v\), divisor \(g_*\), count bound \(U_*\) and size \(2^{-A}v\). When a count bound is zero omit the list. Missing variables always mean zero.

Use a separate system for each junction, including one for each middle band. A source junction may claim nonnegative numbers of slots by key, bounded in total by \(U_a\). Put their mass in \eqref{eq:port}. The corresponding physical profile request is the cumulative number divided by \(g_a\). Other ports enter \eqref{eq:port} in mass units. Apart from the candidate requests below, this completes the junction constraints. The tests of \eqref{eq:list} and comparisons with physical profiles are kept separate from these systems.

A middle candidate \(j\) of band \(i\) may request a fraction \(x_{jIv}\) at key \(v\ge 2^i s_j\) in any local pool \(I=[l,r)\) containing \(i\). The normalized request of that list at key threshold \(v\) is
\[
  \frac1{g_I}\sum_{i\in I}\sum_{j\text{ in }i}\sum_{v'\ge v}2^{l-i}x_{jIv'} .
\]
It may also request a fraction \(z_j\) through the network at its own key \(2^is_j\), entering the right side of \eqref{eq:port} with mass \(2^{-i}z_j\). A late candidate may request fractions \(x^0_{ju}\) at regular sizes \(u\ge s_j\) in its own band, giving cumulative item counts divided by \(K_i\). It may also use fractions \(z_{jv}\) on the late packet list at keys \(v\ge2^is_j\). The normalized prefix formula is the same as for a local pool, with all late bands, \(l=A\), \(g_*\) and \(z_{jv'}\) in place of \(x_{jIv'}\). Only a late candidate may also request \(y_j\) in the second part when present.

Require nonnegativity and \(a_j=\sum_{I,v}x_{jIv}+z_j+\sum_u x^0_{ju}+\sum_v z_{jv}+y_j\le1\). The score is \(\bar p_j a_j\). All variables of a middle candidate are in its band system. Late candidates belong to the joint system with low types described below. In the witness use the allocated atoms as fractions of their items and request the actual representative or regular size on every physical list. In particular every physical request in the witness agrees with the corresponding global physical counts. The network has been balanced separately in Lemma~\ref{lem:quantize}.

\subsection{The second part and its row bound}\label{sub:second}
We couple the two parts by shared item supplies as in~\cite{fast}, using configuration variables in the sense of Gilmore and Gomory~\cite{gg}. For \(M<m\) write \(\sigma_v,\pi_v,n_v\) for size, profit and multiplicity of a low type \(v\). Let \(z_v,y'_v\) be the first- and second-part quantities. Impose \(z_v+y'_v\le n_v\), \(\sum_v\sigma_vz_v\le S\) and \(\sum_v\pi_v(z_v+y'_v)\le B\). Include the last sum in the score. For each block \(g\) of the second part a configuration \(C\) is an integer vector \(\mathbf a_{gC}\) of low and late type counts fitting its rounded capacity. Limit each count by the type supply. A late type fixes both size and rounded profit. Let \(\lambda_{gC}\ge0\) be the fractional number of bins of block \(g\) assigned configuration \(C\). Impose
\[
  \sum_C\lambda_{gC}\le b_g,\qquad
  \sum_{g,C}\lambda_{gC}\mathbf a_{gC}\ge
  \left((y'_v)_v,\left(\sum_{j\text{ of type }w} y_j\right)_w\right).
\]
The first inequality limits the number of bins used in each block. The second covers every requested low and late type. The witness uses its old second-part bins since capacities were increased. With \(x=qW\), the number of coverage and block rows is at most
\[
  2(W+1)q(2Wq^2+1)+1+4qW\le 20x^3\le M/q.
\]
Here the number of blocks follows from \(\ln(1+1/(2q))\ge1/(4q)\) and \(m\le n\). For \(M=m\) omit all these variables and rows, and score \(V\) separately.

Cap each middle system's score at \(2B\) and the joint score at \(3B\). The occupied middle and late mass across both parts is at most \(B/P_0\). The scans never increase this mass, and each unit earns less than \(2P_0\). Thus the middle and late fractions together earn at most \(2B\) in the witness. The low contribution is at most \(B\). Each score cap is imposed separately. A copy of scale \(\xi\) multiplies every right-hand side of its own system by \(\xi\), including supplies, caps, volume and block lengths. Scaling a unit solution by \(\xi\) proves local feasibility. Copies of the same system whose scales sum to one can be added. These exact rows define the comparison problem. In \cref{sec:pricing} we implement the test by averaging, allowing a small additive error and a controlled increase of the block lengths.

\section{Balancing the physical profiles}\label{sec:profiles}
\subsection{Two scales for physical lists}
Write \(u=64\lceil\log\kappa\rceil\). For the proof let a position mean one group in a local or packet list, one old batch on a regular list, one capacity block or one selected high item. Retain separate positions under ties. Within a list the \emph{profile total} is the last cumulative count divided by the divisor. A position has its own increment in this total. We give each list a starting scale \(g\) and an ending scale \(h\) as follows.
\begin{center}\small
  \begin{tabular}{@{}lll@{}}
    \toprule
    List                            & \(g\)                        & \(h\)             \\\midrule
    Local pool \(I=[l,r)\) in \(D\) & \(\max(0,p(I)+f_D-8\chi)\)   & \(\max(0,l+f_D)\) \\
    Source \(a\)                    & \(\max(0,a-12\kappa)\)       & \(a+1\)           \\
    Late packet                     & \(0\)                        & \(A\)             \\
    Regular, band \(i\)             & \(A-4\lceil\log L\rceil\)    & \(i\)             \\
    Token interval \(R'\ge q\)      & \(\lfloor\log(R'/q)\rfloor\) & \(g\)             \\
    Smaller tokens and high items   & \(0\)                        & \(0\)             \\
    \bottomrule
  \end{tabular}
\end{center}
For tokens \(R'\) denotes the first rank of a dyadic interval. As in Section~\ref{sec:allocation}, every first-part bin takes one token. Per bin cap the high, token and reservation counts by their prescribed totals. The reservation is handled separately and needs no scale. Other lists have divisor at most \(2^{h+1}\) and at least \(2^g\), except for the divisor \(1/8\) at scale zero.

Call a list ordinary if it is neither regular nor a token interval of scale above \(H+u\). For now exclude the reservation. At a position on a list starting at \(g\), call \(2^g\) times its normalized count the \emph{weighted count}. A bin contributes its own count at the position. Put \(D_c=10^7qJ\), \(D_{\mathrm{all}}=10^{10}qL\) and \(Q_1=10^5q\kappa\).
\Needspace{5\baselineskip}
\begin{lemma}[Number and weights of physical coordinates]\label{lem:families}
  Excluding the reservation, the witness has profile totals at most \(D_c\) over the ordinary lists and \(D_{\mathrm{all}}\) over all lists. The full physical dimension, now including the reservation, is \(P_{\mathrm{dim}}\le100(qM)^6\). Put \(Q_g^*=LQ_1\) at the common regular scale if any regular list exists and \(Q_g^*=Q_1\) elsewhere. At each starting scale \(g\) the total weighted count is at most \(Q_g^* 2^g\) and the sum over its positions of the largest weighted contribution of any bin is at most \(Q_g^*\).
\end{lemma}
\begin{proof}
  Each list has at most \(2q+1\) positive positions and profile total at most \(2q\) except for high items or smaller tokens, whose combined profile total is at most \(24q\). For regular lists use the original batch and \(K_i\ge N_i/q\). The number of ordinary lists apart from the smaller tokens is at most \(2A+H+u+6\), and the total number apart from them is at most \(5(L+2)\). These give the first bounds. Each of the at most \((qM)^3\) candidates contributes at most one key per list, which also proves the dimension bound.

  For a local pool in a block starting at \(a\), the starting scale lies between \(\max(0,a-4\kappa-8\chi)\) and \(a+\kappa+1\). As the block starts are spaced by \(\kappa\), at most 16 blocks occur at any one starting scale. There are at most \(\kappa\) pools per block. For a pool of positive starting scale, the very first root is excluded. Multiplying the second estimate of Lemma~\ref{lem:span} by \(2^g/g_I\le\kappa^3 2^{p(I)-l-8\chi}\) gives at most \(q\) per pool. At zero starting scale use the total instead, at most \(q\) per pool.

  For sources there are at most \(12\kappa+1\) starts giving scale zero, where again the total suffices. For positive \(g\) only one \(a\) is possible. Multiply Lemma~\ref{lem:span} by \(2^g/g_a\le J^3 2^{-12\kappa}\) and use \(2^\kappa<2J\) and \(A\le64J\). This gives at most \(q\). The late packet list costs at most \(2q\) at scale zero. Each nonsmall token scale has one interval, with at most \(2q+1\) positions of maximum weighted contribution one. For a regular list, a single bin has fewer than \(2^{i-A}\) slots in each old batch. Multiplication by \(2^g/K_i\le 2^{A-i}/L^3\) makes the maximum at most \(1/L^3\). Their normalized total is at most \(qL\). This explains the extra factor \(L\) in \(Q_g^*\) at their common starting scale, which is greater than \(60H\).
\end{proof}

\subsection{Splitting the bins at a node}
The tree on bins is independent of the tree of transfers. We want two small children and still need to control, for many positions at once, how far the number in a child is from its proportional share. The following elementary split will be used at each node separately.

\Needspace{5\baselineskip}
\begin{lemma}[Preserving four totals]\label{lem:cuts}
  Let \(a\ge1\) bins carry four nonnegative weights each. There is a distribution on partitions into two children and at most four bins kept at the current node. Every child has at most half of each total weight. For every vector \(x=(x_1,\ldots,x_a)\), under this same distribution,
  \[
    \E\max_{C\ {\mathrm{child}}}\left|
    \sum_{j\in C}x_j-\frac{|C|}a\sum_{j=1}^a x_j\right|
    \le4\left(\sum_{j=1}^a x_j^2\right)^{1/2}.
  \]
\end{lemma}
\begin{proof}
  Use the flight phase of the cube method~\cite{cube,fastcube}. Let \(A_0\) have the four weight rows and start at \(z=\mathbf1/2\). While at least five fractional entries remain, choose five and a nonzero null vector of \(A_0\) supported on them, independently of \(x\). Move along this direction to one of the two endpoints in the unit box, choosing probabilities to preserve the conditional mean of \(z\). Each step fixes at least one entry. At termination give the ones and zeros of \(z^*\) to the two children and keep the at most four fractional bins here. Since \(A_0z^*=A_0(\mathbf1-z^*)=A_0\mathbf1/2\), nonnegativity gives the half bounds.

  Put \(y_j=x_j-a^{-1}\sum_i x_i\). Distinct increments are orthogonal in expectation, since each later increment has conditional mean zero given the earlier steps. Each increment \(\Delta\) satisfies \((y\cdot\Delta)^2\le5\sum_j y_j^2\Delta_j^2\) by its support size. Summing, with zero increments after termination, gives
  \[
    \E(y\cdot z^*)^2\le5\sum_j y_j^2\,\E(z_j^*-1/2)^2\le\tfrac54\|y\|_2^2.
  \]
  The fractional centered sums are opposites. Omitting the at most four fractional entries changes either by at most \(2\|y\|_2\) by Cauchy--Schwarz. The expected maximum is at most \((\sqrt5/2+2)\|y\|_2\le4\|x\|_2\).
\end{proof}
\Needspace{5\baselineskip}
\begin{example}[One split with five bins]
  Give the bins weights equal to the columns of the matrix
  \[
    A_0=\begin{pmatrix}
      1 & 1 & 1 & 1 & 1 \\
      1 & 0 & 0 & 1 & 2 \\
      0 & 1 & 0 & 1 & 0 \\
      0 & 0 & 1 & 0 & 1
    \end{pmatrix}.
  \]
  The direction \(v=(0,2,-1,-2,1)\) has \(A_0v=0\). Starting at the all-half vector, both allowable step lengths are \(1/4\). The positive step gives \((1/2,1,1/4,0,3/4)\). Bin two goes to the first child, bin four to the second, and the other three stay at this node. The negative step exchanges the two children.
\end{example}

\Needspace{5\baselineskip}
\begin{lemma}[Simultaneous bounds at all scales]\label{lem:order}
  Write \(t=2^\ell\) at depth \(\ell\). There is a binary tree of the first \(M\) bins down to depth \(H\), storing at most four bins at each node above depth \(H\). A subtree has at most \(M/t\) bins and profile totals at most \(D_c/t\) on ordinary lists and \(D_{\mathrm{all}}/t\) overall, excluding the reservation. For each starting scale \(g\) let \(V_g\) be its weighted count in the subtree and \(E_g\) the sum of absolute differences at individual positions between their weighted counts and \(a/M\) times their global weighted counts, where \(a\) is the subtree bin count. With \(C_0=2^{36}\),
  \[
    E_g\le C_0 Q_g^*2^{3(g-\ell)/4}\quad(g\ge\ell),\qquad
    \sum_{g\le\ell}2^{7(\ell-g)/8}V_g\le32C_0Q_1 .
  \]
  Each child's bin count is at most half the parent's.
\end{lemma}
\begin{proof}
  The root satisfies the bounds by Lemma~\ref{lem:families}. Its deviations are zero and only \(g=0\) occurs in the second sum. Assume the inequalities at a nonempty node above depth \(H\). Apply Lemma~\ref{lem:cuts} with weight one, ordinary profile total, full profile total and the contribution of the bin to the weighted sum on the left of the second inequality. The first three weights give the required count and profile bounds. We show that at least one of the possible splits controls all future scales as well.

  Fix \(g>\ell\) and set \(j=g-\ell\). The weighted total at this scale is at most \(Q_g^*2^j+C_0Q_g^*2^{3j/4}\). At a position of weighted total \(v\) and largest bin contribution \(c\) the sum of squares is at most \(cv\). Let \(Z_g\) be the sum over positions at this scale of the larger of the two absolute deviations from the corresponding shares within the node. Lemma~\ref{lem:cuts} and Cauchy--Schwarz give
  \[
    \E Z_g\le4\sum_{\mathrm{positions}}\sqrt{cv}
    \le4\sqrt{1+C_0}\,Q_g^*2^{j/2}.
  \]
  Here the sum of the \(c\) is at most \(Q_g^*\) by Lemma~\ref{lem:families}, and the sum of the \(v\) is at most \((1+C_0)Q_g^*2^j\). There is a split with \(Z_g\le(C_0/16)Q_g^*2^{3j/4}\) for every \(g>\ell\). Indeed Markov's inequality and a union bound give failure probability at most
  \[
    64\,\frac{\sqrt{1+C_0}}{C_0}\sum_{j\ge1}2^{-j/4}<1 .
  \]
  Use that split and store the remaining at most four bins at this node. For a child of count \(a'\) the triangle inequality compares its actual counts first with \(a'/a\) times the parent counts and then with \(a'/M\) times the global counts. This gives
  \[
    E'_g\le Z_g+(a'/a)E_g\le(1/16+1/2) C_0Q_g^*2^{3j/4}
    \le C_0Q_g^*2^{3(j-1)/4},
  \]
  using \(9/16<2^{-3/4}\). The fourth weight is at most halved before multiplying by \(2^{7/8}\) to increase depth. The newly included \(g=\ell+1\) contributes at most \((1+C_0)Q_1\) by the new deviation bound. We used \(\ell+1\le H\) to exclude the exceptional regular scale. Thus the updated sum is bounded by
  \[
    2^{-1/8}\cdot32C_0Q_1+(1+C_0)Q_1\le32C_0Q_1.
  \]
  Indeed \(1+C_0\le2C_0\) and \(32(1-2^{-1/8})>2\). Continue separately in each child. The probabilistic argument applies at one node at a time. It only constructs a comparison tree. The deterministic algorithm enumerates the corresponding bin counts and labels and never needs to know the weights of this tree.
\end{proof}

\subsection{Extending the tree below the boundary}
Put \(F=\lfloor\log(4M)\rfloor\). Below each nonempty boundary root start a new binary tree, including that root. Give each bin weight \(1/(2M)\) plus its profile total excluding the reservation divided by \(2D_{\mathrm{all}}\). The weights within this root sum to at most \(1/T\). At every node select the bin where half the weight is first reached and use the bins before and after it as the two children. Every child has at most half the parent weight. At depth \(\ell\ge H\) this gives at most \(2M/2^\ell\) bins and mass at most \(2D_{\mathrm{all}}/2^\ell\) apart from the reservation. No such node can occur beyond depth \(F\). When no bin reaches depth \(H\) the construction ends with the upper tree.
\section{Allocation shares and short descriptions}\label{sec:labels}
\subsection{Depths of the junctions}\label{sub:scale}
For a leaf starting at \(a\) put \(d(a)=\min(H,\max(0,a-12\kappa))\). Give its beginning and end junctions this last depth. The beginning and end of any other marked node use the depths of its first and last leaves, respectively. Padding takes the last real leaf's depth. Give the middle band \(i\) in a block \(D\) the last depth \(d_i=\min(H,\max(0,i+f_D))\) and the joint late and low system last depth \(H\). A band junction is at least as late as the beginning of its leaf, by \(f_D\ge-3\kappa\). All list senders are therefore at depths no greater than any receiver on that list.

A nonempty node above the boundary with \(a\) bins stores \(b\in\{0,1,2,3,4\}\) single bins. The child counts add to \(a-b\) and are at most \(a/2\) each. At the boundary the entire subtree is tested at once. For a system with last depth \(d'\) use one copy with scale
\[
  \xi_{d'}=\begin{cases}
    b/M & \ell<d', \\
    a/M & \ell=d', \\
    0   & \ell>d'.
  \end{cases}
\]
Omit zero copies. Scale all right-hand sides, including junction budgets, source bounds, profit caps, supplies, volumes and block budgets. The local target for all copies together is a separate lower bound. Omit a system with no variables.
\Needspace{5\baselineskip}
\begin{lemma}[Sum of the shares in a subtree]\label{lem:scale}
  For a subtree at depth \(\ell\le H\) the copies of a system with last depth \(d'\) have total scale \(a/M\) if \(\ell\le d'\) and zero otherwise. At the root all scales sum to one for each system separately.
\end{lemma}
\begin{proof}
  At the last depth use the whole share. Deeper nodes contribute zero. Above it the two child counts sum to \(a-b\), so their shares and \(b/M\) give \(a/M\). The calculation includes empty children and early termination.
\end{proof}

\begin{example}[One supply used in three places]
  Suppose \(M=8\) and a system has last depth one. Store two bins at the root and assign three to each child. The three copies of a constraint \(x_1+x_2\le1\) for the two possible uses of one item have right-hand sides \(2/8,3/8,3/8\). The children can both choose the first use at their full shares. Even if the root chooses the second use, the total is at most \(2/8+3/8+3/8=1\). If the two children refer to the same table entry, its contribution is counted twice, once against each of the two shares.
\end{example}
\subsection{The label of a subtree}\label{sub:label}
The physical part of the adjusted vector consists of the normalized physical prefixes minus the requests of the allocation copies inside the subtree. For tokens subtract \(a/M\) times the prescribed counts in profile units. High items and the reservation have no subtraction. For each transfer list append the cumulative amounts sent minus the cumulative amounts received by its copies in the subtree. These last coordinates have no physical column. They are expressed in mass units. The root goal is zero except for the fixed high demands and reservation, where it is the prescribed profile.

In the witness multiply the global solution of every local system by its copy scale. By Lemma~\ref{lem:scale}, at depth \(\ell\) a list with all its physical claims still present subtracts exactly \(a/M\) times its complete global profile. A transfer list has adjusted vector
\begin{equation}\label{eq:cross}
  \frac aM\left(
  \sum_{\text{senders of last depth }\ge\ell} F(v)
  -\sum_{\text{receivers of last depth }\ge\ell}F(v)\right).
\end{equation}
This is zero when all or none of its junctions are included. Otherwise it is a nonpositive prefix vector, by the depth order and equality in \eqref{eq:list}. More precisely, once all senders have left, its negative is the sum of the remaining receivers. Until then its negative is the sum of the senders that have left. In either case it has nonnegative increments after negation, with final magnitude at most \((a/M)m_E\).

\Needspace{5\baselineskip}
\begin{example}[A transfer label at a cut]
  Take \(M=8\) and two key thresholds. Two senders with last depths zero and two have cumulative amounts \((2,3)\) and \((0,1)\). The receiver has last depth three and amounts \((2,4)\). Their total signed vector is zero. At a node of depth two with two bins the first sender is already absent, so \eqref{eq:cross} gives
  \[
    \tfrac28\big((0,1)-(2,4)\big)=(-1/2,-3/4).
  \]
  Suppose the node stores no bin and each child has one bin. Its second sender contributes \((0,1)/4\) locally, since this is the sender's last depth. The two children contribute \(-(2,4)/8\) each. These three contributions add to the displayed label. The example uses small depths to illustrate the identity.
\end{example}

\subsection{Encoding the physical coordinates}
At depth \(\ell\le H\) call a physical list \emph{early} if \(\ell<g-u\), \emph{finished} if \(\ell\ge h+u+(h-g)\) and, for a local pool, also \(\ell\ge r+f_D+u\). Call it \emph{active} otherwise. The reservation is always active and stored exactly. The regular lists are always early. On an early item list the witness subtracts the full proportional share. For tokens this subtraction is made at every depth. On a finished item list no allocation system is still subtracted. For a local pool the early test puts the depth below every \(d_i\) of its constituent bands (or at most \(H\) after clipping). The extra condition for finishing puts the depth strictly above every such \(d_i\). For a source these statements follow directly from \(d(a)\). There is a separate convention for tokens. On a finished token list we encode the integer physical counts and subtract the known \(a/M\) share of the prescribed normalized prefixes when decoding the subtree label. On an individual bin we use the physical counts themselves. Let the tolerance \(\alpha_{\ell v}\) be zero on finished lists, the reservation and all transfer lists. Elsewhere set
\[
  \alpha_{\ell v}=\begin{cases}
    2^{-\lceil(g-\ell)/8\rceil}/(1000\kappa^2t) & \text{early},  \\
    1/(100Jt)                                   & \text{active}.
  \end{cases}
\]
For an ordered vector its variation is the sum of absolute jumps beginning at zero on each list. The following encoding charges changes in the vector rather than its dimension.
For a sequence of variation \(V\) and positive tolerance \(\alpha\), start its stored value at zero. Whenever the current value differs from the stored one by more than \(\alpha/2\), store the current value rounded to the nearest multiple of \(\alpha/4\). The new error is at most \(\alpha/8\). Between two changes the sequence must therefore move by at least \(\alpha/4\). There are at most \(4V/\alpha\) changes across all lists, and the sum of the absolute changes in grid units is \(O(V/\alpha)\) by the triangle inequality. These encodings can be enumerated by choosing the change locations, signs and positive magnitudes within the stated bounds.

\Needspace{5\baselineskip}
\begin{lemma}[Describing physical counts]\label{lem:physcode}
  At a fixed count and depth the adjusted physical witness vector admits a description within its tolerances in \(O(q\kappa\chi+L^2)\) bits. A single stored bin on active and finished lists admits the same bound, using its physical counts without subtraction.
\end{lemma}
\begin{proof}
  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 1. Active lists.}
  Store the reservation as its exact raw count, at most \(M(Mq-M)\), using \(O(L)\) bits. In this step the active lists exclude this reservation. First count active local pools. A block starting at \(a\) can contribute only if
  \[
    a-4\kappa-8\chi-u\le\ell\le a+6\kappa+8\chi+u+4.
  \]
  Indeed \(g\ge a-4\kappa-8\chi\), \(h\le a+\kappa+1\) and activity requires \(\ell<\max(2h-g,r+f_D)+u\). Only a constant number of blocks meet this test since \(u=64\chi\) and their spacing is \(\kappa\). Within a block count the root once. For a right child let \(w=r-p(I)\) denote the length of its parent. We have
  \[
    p(I)+f_D-8\chi-u\le\ell,\qquad
    \ell<\max(0,p(I)+f_D+2w+8\chi)+u.
  \]
  If \(l+f_D>0\) these follow by substituting the bounds on \(g,h\). If \(l+f_D\le0\), then \(h=g=0\). In the latter case the maximum with zero can hide arbitrarily many early parents, so we apply the following count by actual positions.

  Pools with \(l+f_D\le0\) have at most \(U_I\le q2^{l+f_D}\) positions. Summing over their distinct starts gives at most \(2q\) per block. For \(l+f_D>0\) the upper bound uses \(p(I)+f_D+2w+8\chi\) without clipping. Thus each parent start is in an interval of length \(2w+16\chi+2u\) around \(\ell-f_D\). At one binary level all parents have lengths differing by at most one. If the shortest has length \(v\ge1\), there are \(O(1+\chi/v)\) such disjoint parents at that level. More precisely, the possible start range has length at most \(2(v+1)+16\chi+2u\) and starts differ by at least \(v\). There are \(O(\chi)\) levels and the sum of the reciprocals of their minimum lengths is bounded by a constant, since at level \(j\) the lengths are at least \(\lfloor |D|/2^j\rfloor\). Thus \(O(\chi)\) right children with positive \(l+f_D\) are active per block. Each contributes at most \(q\) positions.

  A source \(a\) must be within \(24\kappa+2u+4\) of \(\ell\). Starts are spaced by \(\kappa\), so there are \(O(1)\) such sources. Each has at most \(q\) groups.

  There is one late packet list, and at most \(2u+2\) active nonsmall token intervals. The remaining small tokens and high items together have at most \(3q\) positions. All active lists of positive tolerance are ordinary. Every change is at a witness position, also for the subtracted profiles. Their combined variation is at most \(2D_c/t\), by Lemmas~\ref{lem:order} and~\ref{lem:scale}. Thus the active part has \(O(q\chi)\) changes of total grid magnitude \(O(qJ^2)\). These bounds include the physical part of any one stored bin.

  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 2. Early and finished lists.}
  On early lists at scale \(g\) the adjusted variation is at most \(E_g/2^g\). Dividing by the tolerance and summing bounds the number and total grid magnitude of changes by
  \[
    O\left(C_0\kappa^2 Q_1
    \left(\sum_{j>u}2^{-j/8}+\mathbf1_{\{R_0\ge A\}}L2^{-59H/8}\right)\right)=O(q).
  \]
  Here the extra term pays for the exceptional regular scale. It vanishes when \(H<H_*\), since then \(R_0<A\). On those lists the cost is still \(O(q)\) even with \(O(L)\) bits per change. Finished lists have raw total at most
  \[
    2\sum_{g\le\ell-u}2^{(\ell-u-g)/2}V_g\le64C_0Q_1 2^{-7u/8}=O(q).
  \]

  Indeed \(\ell\ge h+u+(h-g)\) gives \(h-g\le(\ell-u-g)/2\). The divisor bound converts each weighted count to at most \(2^{h-g+1}\) raw units per unit of weight. Lemma~\ref{lem:order} gives the last inequality. Store these raw counts exactly. The same estimate applies to a single bin.

  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 3. Locations.}
  Known positions on token and high lists use differences of position indices. Their total is \(O(qJ)\) on ordinary lists. On higher token intervals one may use \(O(L)\) bits per change only when the distance is sufficiently large. Instead use the known positions separately at each scale. At \(j=g-\ell>u\) the number of token changes is at most \(O(q\kappa^3 2^{-j/8})\) by the early estimate with the ordinary value of \(Q_g^*\) for token positions. At the exceptional scale one can use the regular-list estimate, including the factor \(L\). The signed index increments have sum at most \(2q+1\) per interval. Thus even summing over all the token scales costs \(O(q\kappa)\) by the geometric series and the coding estimate below.

  On local and late packet lists encode in increasing order the threshold differences and signed rank differences of Lemma~\ref{lem:selectkeys}. Use one representative for each needed key and reverse order for decoding. For a source with any records, partition its distinct keys by a bridge furnishing that representative. For each such bridge use the same subsequence code, and sort the union after decoding. The decoder does not need the actual bridge allocation. There are \(O(J^2)\) source and bridge pairs and \(O(J)\) local lists. Their combined absolute rank and threshold differences are bounded by \(qJ^{O(1)}\). Equal-size ties are combined before choosing representatives.

  Encode an integer \(x\) by a sign bit and the Elias gamma code~\cite{elias} of \(1+|x|\). Prepend to its binary expansion one zero for each bit after the leading one. The total length including the sign is \(2+2\lfloor\log(1+|x|)\rfloor\). By concavity of the logarithm, \(s>0\) integers of absolute sum at most \(V\) cost at most \(s(2+2\log(1+V/s))\) bits. An empty sequence has zero cost. For the token estimate above this gives a sum bounded by a constant times \(\sum_{j>u}q\kappa^3(1+j)2^{-j/8}\) apart from the exceptional scale. For the remaining \(O(q\chi)\) records the total grid magnitudes and locations cost \(O(q\chi\kappa)\) bits. Numbers of records per list and sublist use \(O(L^2)\) further bits, since \(J^2 L=O(L^2)\), and the reservation uses \(O(L)\). This proves the claim.
\end{proof}

\subsection{The cost of exact transfer records}
\Needspace{5\baselineskip}
\begin{lemma}[Describing transfers]\label{lem:virtcode}
  The complete transfer part of the witness label can be represented exactly in \(O(q\kappa\chi+L^2)\) bits at every fixed depth and count, where \(\chi=\lceil\log\kappa\rceil\).
\end{lemma}
\begin{proof}
  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 1. Locate a cut.}
  Fix \(\ell\) and cut the ordered leaves immediately after those with \(d(a)<\ell\). This is a prefix by the definition of \(d(a)\). An internal transfer list means a bridge, export or import list. By \eqref{eq:cross} only lists with junctions on both sides of the cut can have nonzero records. At most one marked node per level contains leaves on both sides, so at most \(2p_0\) import and export lists occur. Every crossing bridge comes from a binary split whose node contains leaves on both sides. There are at most \(D_0\) such splits. When the prefix is empty or full there are no crossing internal lists.

  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 2. Identify a common set of keys.}
  For each binary node containing leaves on both sides include its bridge representatives. These nodes form a single chain. The resulting set suffices for \emph{all} crossing internal lists. For a bridge this follows directly. For a crossing import or export of \(D\), Lemma~\ref{lem:quantize} places every key at a bridge strictly above \(D\). That split node contains \(D\), including leaves on both sides of the cut. In particular it makes no difference whether the route at a given key still passes through \(D\) after a change of keys. We need only the location of the representative.

  There are at most \(qD_0\) keys in the common set. Their combined threshold and rank variation, counted by bridge, is \(O(q(D_0+1)^2)\). By Lemma~\ref{lem:selectkeys} and the preceding coding estimate, this takes \(O(q\kappa\chi)\) bits. Sort the union, discarding ties. Each internal list then uses an ordered subsequence. By Lemma~\ref{lem:quantize} the total number of records is at most
  \[
    qD_0+2p_0\,2^{60}q\chi=O(q\kappa),
  \]
  since \(p_0=O(\kappa/\chi)\). The combined index differences in the common set are \(O(q\kappa^2)\), so \(O(q\kappa\chi)\) bits suffice.

  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 3. Encode the amounts.}
  For nonempty count \(a\) factor \(a/M\) out of \eqref{eq:cross}. The negative of the remaining prefix vector has nonnegative increments in units of \(\lambda_E\) of total at most
  \[
    m_E/\lambda_E\le4R_{\mathrm{br}}^2q(2p_0+1).
  \]
  There are \(O(\kappa)\) crossing internal lists and \(R_{\mathrm{br}}=2^\chi\le2\kappa\). Thus their combined integer magnitude is at most \(q\kappa^{O(1)}\). The same signed integer code gives \(O(q\kappa\chi)\) bits in total. Multiplying back by the known rational factor is exact. The empty count gives the zero label.

  \par\smallskip\Needspace{4\baselineskip}\noindent\textbf{Step 4. Terminal lists.}
  A terminal list can cross between its beginning and a band junction even when the whole leaf lies before the cut. Its block start \(a\) satisfies \(a-12\kappa<\ell\le a+\kappa\), using the band depths and \(\ell\le H\). There are at most 14 such starts. Each terminal has at most \(q\) records. Their keys may use the full collection of bridges, splitting by furnishing bridge as for physical sources. There are \(O(q)\) records and total index, rank and threshold variation at most \(qJ^{O(1)}\). Their amounts cost at most \(O(q\kappa)\) bits as well. This proves the asserted bound.
\end{proof}

Appendix~\ref{app:length} gives explicit limits for enumeration. Enumerate binary strings up to the stated lengths and parse the prescribed fields using the self-delimiting integer code. Reject truncated or surplus fields, negative zero, out-of-range keys, inconsistent orders and violations of the stated bounds. Decode each vector on the full key set. A label used by the algorithm need not come from one common assignment of atoms.

\section{The dynamic program}\label{sec:dp}
We now distinguish what the algorithm constructs from what only the proof constructs. The algorithm knows the candidate lists and the possible keys. It has no access to the old batches in the bins, the atom assignments, the routes of individual fractions or the weights used in Lemma~\ref{lem:cuts}. The following steps specify the order of the computations. In particular, a label is a possible vector of numbers. The proof that some useful vectors have short encodings does not require the algorithm to recognize the comparison packing.
\begin{enumerate}
  \item Choose one trial of the count, mass, high-item and reservation guesses. These determine the allowed variables, scales, tolerances and local budgets.
  \item Enumerate labels by Section~\ref{sec:labels}. For every count and label at depth \(H\), try the cells of Section~\ref{sec:history}. At smaller depths combine previously computed entries using \eqref{eq:join}. In both cases use Section~\ref{sec:pricing} to solve the test.
  \item Compare root scores across trials. Expand only the chosen derivation. Fix the choices of its boundary trees by Section~\ref{sec:round}, then perform the assignments and return to the original capacities by Section~\ref{sec:return}.
\end{enumerate}

Index a state by depth, bin count and adjusted label \(X\). An empty child has zero count, vector and score. Store the largest certified allocation score with pointers to a derivation. Try local targets that are multiples of \(\Delta=B/(q(2T+1))\) between zero and \((2L+5)B\), requiring the sum of local system scores to be at least that target. The separate caps ensure that this range suffices. Fixed high profit, set-aside profit and the value \(V\) for \(M=m\) are added only at the end.

\subsection{The local test above the boundary}\label{sub:upperbin}
For \(\ell<H\) enumerate \(b\) and child counts as in Section~\ref{sub:scale}, forbidding nonempty children deeper than \(F\). Try the available child labels \(X_0,X_1\). For each of the \(b\) bins try its capacity token. Discard a trial of stored counts that violates a count bound, monotonicity of raw prefixes or capacity. Guess the physical descriptions of Lemma~\ref{lem:physcode} on the active and finished lists. Tokens, the reservation and high counts are given exactly in a stored bin, using raw counts. Finished counts are also exact. On an active item list of divisor \(K\) with decoded vector \(z\), take the least nonnegative nondecreasing integer prefixes satisfying \(n_v/K\ge z_v-\alpha_{\ell v}\). These are obtained successively by taking the maximum of the previous count and \(\lceil K(z_v-\alpha_{\ell v})\rceil\). For the witness descriptions, each resulting count is at most the true count by induction, and the shortfall is at most \(2\alpha_{\ell v}\) in normalized units.

For early item lists allow real nonnegative nondecreasing raw prefixes. Impose all per-bin limits and the capacity inequality \eqref{eq:size} summed over lists in each bin. Let \(V_{\mathrm{loc}}\) be the sum of the normalized profiles of the stored bins, extended by zeros for transfers. On physical lists let \(U_{\mathrm{loc}}\) be the claims of the local systems plus \(b/M\) times the prescribed tokens. On transfer lists let \(U_{\mathrm{loc}}\) be the amounts \emph{received minus sent} in the local systems. The minus sign in the next equation thus produces the sign in \eqref{eq:list}. With \(\sigma_v=1\) for tokens and \(-1\) otherwise, require
\begin{equation}\label{eq:join}
  \sigma_v(V_{\mathrm{loc}}-U_{\mathrm{loc}}+X_0+X_1-X)_v
  \le9\alpha_{\ell v}+2\alpha_{\ell+1,v}.
\end{equation}
For a slot the inequality bounds the amount by which an asserted parent supply exceeds what the children and the local bins provide after requests. For tokens it bounds the excess of actual use over the asserted value. On transfers it states that the net sent amount from the children and the local systems is at least the parent value, with zero tolerance. Thus the zero goal at the root has exactly the direction needed in \eqref{eq:list}. The test also applies when \(b=0\) or a child is empty. After solving, floor the early raw prefixes. Early tokens have already been fixed by the choice of capacity in each stored bin. This preserves order and capacity by \eqref{eq:size} and loses less than one raw unit per early prefix per bin. Store the best sum of local target and child scores.

At depth \(H\) a test uses a whole subtree instead of separate bins. The test of Section~\ref{sec:pricing} compares its adjusted mean profile to \(X\) within \(\alpha_{Hv}\), using exactly the local systems of last depth \(H\). At the root require count \(M\) and the exact root goal of Section~\ref{sub:label}. Even on early lists the witness root vector is zero, so it has an exact description.

\Needspace{5\baselineskip}
\begin{example}[The three bins at a table transition]\label{ex:transition}
  Store the bin of rank 1 at the root and put ranks 2 and 3 in its two children. Both children store their single bin. This is possible in the trial of Example~\ref{ex:trial}. The high list adds the slot counts from the three bins. The child for rank 2 contributes two slots of size 300, and the child for rank 3 contributes one each of sizes 200 and 175. The root supplies sizes 500 and 400. Thus at thresholds \(500,400,300,200,175\) we obtain precisely the requested prefix counts \(1,2,4,5,6\).

  Now take the token list for ranks 2 and 3. The prescribed raw prefixes are \((1,2)\) and the divisor is \(1/8\). Each child subtracts one third of the prescribed vector. The adjusted vectors are
  \[
    X_0=8\big((1,1)-(1,2)/3\big)=(16/3,8/3),\qquad
    X_1=8\big((0,1)-(1,2)/3\big)=(-8/3,8/3).
  \]
  There is no physical token of this list at the root. Its local term is therefore \(-8(1,2)/3\). Adding the two child vectors gives zero after this subtraction, as required by the token goal. The negative coordinate records a difference from the prescribed share. The physical counts are all nonnegative. Here \(J=90\), so the active grid at depth one has step \(1/72000\) and represents the displayed thirds exactly.
\end{example}

\Needspace{5\baselineskip}
\begin{lemma}[Replacement]\label{lem:replace}
  Retaining just the highest score for a fixed state preserves every parent test and does not decrease any achievable certified score. An expanded derivation respects every candidate supply for exact rows, and after the restoration in \cref{sec:round} for approximate rows.
\end{lemma}
\begin{proof}
  \emph{What the parent checks.} Fix a derivation and one occurrence of the child state. A replacement has the same depth, count and decoded vector. Consequently all terms of \eqref{eq:join} seen by the parent stay fixed. Its linear program contains no variable of the child's allocation. The parent can reuse the same local solution and target.

  \emph{Why item supplies suffice.} We first describe the exact rows. The errors allowed by the implementation are summed and removed in \cref{sec:round}. Expand repeated pointers in the directed acyclic graph of table entries into separate occurrences. Give each occurrence its own variables and later make its own rounding decisions. A candidate may have several uses, but these uses belong to one system. If occurrence \(u\) has scale \(\xi_u\), its total use of this candidate is at most \(\xi_u\). The replacement can change the number of occurrences below the child. By Lemma~\ref{lem:scale} the sum of their scales for this system depends only on the child's depth and count. Over the whole derivation it remains one. Thus summing the individual inequalities bounds the use of this candidate by one.

  \emph{Why other bounds survive.} For a common constraint \(Ax\le h\), summing \(Ax^{(u)}\le \xi_u h\) gives \(A\sum_u x^{(u)}\le h\). This applies to joint constraints for low and late types with the permitted block enlargement and to \eqref{eq:port} with total allowance \(\delta_P\) at junction \(P\). The comparison with actual slots follows by summing \eqref{eq:join} over the tree, as detailed in Lemma~\ref{lem:round}. No particular matching of the previous child is required.

  \emph{Scores.} The local target and the other child score stay fixed. Replacing the chosen score by a larger one can only increase their sum. Repeating this argument on the path to the root proves the claim.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Completeness]\label{lem:complete}
  If the tests of the comparison packing are accepted, some root certifies at least the witness allocation profit minus \(B/q\).
\end{lemma}
\begin{proof}
  \emph{Construct feasible tests.} Take the comparison packing with its guesses and its tree of bins. Use proportional copies of the witness systems. For the unrounded vectors every parent is the sum of its local contribution and its two children. Hence the expression in parentheses in \eqref{eq:join} vanishes.

  Fix coordinate \(v\) at depth \(\ell\). Replacing the parent vector by its description changes the expression by at most \(\alpha_{\ell v}\), and replacing the two child vectors costs at most \(2\alpha_{\ell+1,v}\). On an active list, choosing the least allowed prefixes costs at most \(2\alpha_{\ell v}\) for each of at most four stored bins, by Section~\ref{sub:upperbin}. The total is at most
  \[
    (1+4\cdot2)\alpha_{\ell v}+2\alpha_{\ell+1,v},
  \]
  exactly the allowance in \eqref{eq:join}. Early real prefixes may use their witness values. Finished counts are exact. Transfers add exactly by \eqref{eq:cross}, and their root condition follows from Lemma~\ref{lem:quantize}. The physical root goal holds because each claim agrees with the witness profile.

  \emph{Follow the table upwards.} At the boundary take the cell of the witness subtree as defined in Section~\ref{sec:history}. At a node without children above the boundary use the local test with two empty children. Now suppose that both required child states have been found. By Lemma~\ref{lem:replace} their retained entries pass the same parent test with at least the same child scores. Induction therefore reaches the prescribed root.

  \emph{Count the rounding losses.} Round the combined local allocation profit at each occurrence down to a multiple of \(\Delta\). The loss at that occurrence is less than \(\Delta\), irrespective of the number of systems there. There are at most \(1+2+\cdots+2^{H-1}=T-1\) occurrences above the boundary and \(2^H=T\) there. Their total loss is at most \((2T-1)\Delta=(2T-1)B/((2T+1)q)<B/q\).
\end{proof}

\section{Boundary subtrees with polynomially bounded arithmetic}\label{sec:history}

Only the physical profiles of bins are used inside a boundary subtree.
All allocation requests are handled at its root. We give an algorithm
for optimising a linear price over such subtrees with a small additive
error. The algorithm returns a distribution and an estimate of its
mean. We shall choose actual trees deterministically after all the
boundary occurrences have been specified. The probabilities of complete
trees need never be formed.

\subsection{Cells and choices}
Write \(Q=qM\) and \(P=P_{\mathrm{dim}}\le100Q^6\).
If \(H>F=\lfloor\log(4M)\rfloor\), no nonempty boundary tree is needed.
Otherwise put \(\omega_\ell=2^{-\lfloor3\ell/4\rfloor}\) for
\(H\le\ell\le F\). A cell at depth \(\ell\) assigns to each
normalised physical coordinate an interval
\([j\omega_\ell,(j+1)\omega_\ell]\) with an integer \(j\ge0\).
The indices are nondecreasing within each list. Their last values,
summed over lists apart from the low-profit reservation, are at most
\(4D_{\mathrm{all}}2^{-\ell}/\omega_\ell\). The reservation has
a separate index at most \(\lfloor Mq/\omega_\ell\rfloor\).
The weight bounds for the tree below the boundary give these cells
by flooring each coordinate, both for a subtree and for its one stored
bin. Indeed the subtree profile total apart from the reservation is
at most \(2D_{\mathrm{all}}2^{-\ell}\), and even \(M\) bins at the
reservation count limit have normalised reservation count at most \(Mq\).

An exact tree for a given count \(a>0\) and cell has one feasible bin
at its root and two subtrees of counts summing to \(a-1\).
The bin uses a fixed capacity token and respects all integer count limits.
Its profile must belong to a singleton cell at the current depth.
Each nonempty child receives a cell at the next depth and obeys the
same rule recursively. The sum of the bin profiles in the entire
subtree must belong to its own given cell. An empty child contributes
zero, and depth \(F\) permits only empty children. We call the token,
singleton cell, child counts and child cells a \emph{choice}.
The comparison tree is exact for its own cells.

\begin{lemma}[Pricing a boundary subtree]\label{lem:smallprice}
Fix an integer \(b\ge20\) and let \(\zeta=Q^{-b}\).
Given a root count and cell at depth \(H\) and integer prices \(w\)
of polynomial magnitude, we can either certify that no exact tree exists
or return a distribution on trees of feasible bins of the prescribed
count, with a vector \(z\) of nonnegative multiples of \(\zeta\).
For its random sum \(X\) of physical profiles we have
\[
  \|z-\mathbb E X\|_\infty\le\zeta,\qquad
  \operatorname{dist}_\infty(z,\text{root cell})\le\zeta,\qquad
  w\cdot z\ge w\cdot x-\zeta\|w\|_1
\]
for every profile \(x\) of an exact tree with that root count and cell.
The algorithm takes \(2^{O(q+L^2)}\operatorname{poly}(\log(n_{\mathrm{in}}+2))\)
time on polynomial integer data. All numbers used in the computation
have polynomial magnitude, including the numerators and denominators
of fractions.
\end{lemma}

The returned trees need not themselves satisfy every subtree cell.
The controlled quantities are the means and the change in each mean
upon revealing one decision. All individual bins obey their capacities
exactly.

\begin{proof}
Use the following fixed scales, where the subscript of \(e_\ell\)
denotes depth.
\[
 U=Q^{12},\qquad \delta=Q^{-b-24},\qquad \theta=Q^{-b-48},
 \qquad e_{F+1}=0,\qquad e_\ell=8(e_{\ell+1}+\delta).
\]
Since \(8^{F+1}\le512 M^3\), we have \(e_\ell\le1024M^3\delta<\zeta/8\).
All physical sums and cell endpoints are in \([0,U]\) coordinatewise.
For the sums this follows from at most \(M\) bins, at most \(2Q\)
units per bin in one coordinate and divisors at least \(1/(1000Jq)\).
For the cells use their index bounds and \(D_{\mathrm{all}}=10^{10}qL\).
In particular \(4UP\theta\le\delta\).

\paragraph{Induction claim.}
At depth \(\ell\) use prices \(u\) on the grid \(\theta\) with
\(\|u\|_1\le1\). The recursive algorithm may fail only if no exact
tree exists. Otherwise it returns a distribution and a vector \(z_s\)
on the grid \(\theta\), for the current subtree \(s\) of count \(a\).
It guarantees
\[
 \|z_s-\mathbb E X_s\|_\infty\le2a\theta,\qquad
 \operatorname{dist}_\infty(z_s,\text{cell of }s)\le e_\ell,\qquad
 u\cdot z_s\ge u\cdot x-e_\ell
\]
for every exact competitor \(x\). The vector \(z_s\) is obtained by
rounding down, so \(0\le z_s\le\mathbb E X_s\) coordinatewise.
For an empty child take zero. Each nonempty returned distribution
uses one fixed choice at its root. It draws uniformly from a finite
list of triples, each specifying a feasible root bin and one
distribution for each child. Conditional on the triple, the two
children are sampled independently.

\paragraph{Optimising a singleton.}
Fix a choice and any grid price vector \(u'\) with \(\|u'\|_1\le1\).
For the stored bin, maximise
\(\sum_i\lfloor u'_i v_i/\theta\rfloor\) over feasible profiles \(v\)
in the singleton cell. Process lists successively and coordinates
in prefix order within each list. For each rounded score and last raw
prefix retain the least used size. Start with zero size, prefix and
score. If a list has divisor \(k\), the previous raw prefix is \(h\)
and the next size is \(s_i\), try each admissible integer \(h'\ge h\)
with \(h'/k\) in the prescribed interval. Add
\((h'-h)s_i\) to the size and \(\lfloor u'_i h'/(k\theta)\rfloor\)
to the score. Reset the prefix at a list boundary. The token vector is
fixed and costs zero size. For an exceptional reservation process its
mark and units together, keeping only allowed pairs and adding both
scores. A smaller used size at a given state permits every continuation
of a larger one. Trace back a highest scoring profile within the
capacity, reporting failure if none exists. The loss for \(u'\) is at
most \(P\theta\), also for signed prices. Partial scores have absolute
value at most \(U/\theta+P\). The raw count ranges are polynomial in
\(Q\). Sizes are added in common units for this bin, as justified by
the size grids. The table indexes scores and counts, never sizes.

\paragraph{Testing one price target.}
Enumerate the choices and, for each, all multiples \(t\) of \(\delta\)
in \([-U,U]\). Write \([l,h]\) for the current subtree cell. An exact
competitor for this choice and target must satisfy the \(r=2P+1\)
inequalities with residual vector
\[
   R(y)=(y-h,\ l-y,\ t-u\cdot y)\le0 .
\]
Here \(y\) stands for the sum of the singleton and both child profiles.
We seek an average of triples satisfying these inequalities to
small additive error. Put
\[
   \sigma=2e_{\ell+1}+\delta,\qquad
   N=\left\lceil 16rU^2/\delta^2\right\rceil .
\]
Start with the nonnegative multiplier vector \(\lambda=0\).
At each of \(N\) iterations write \(\lambda=(\lambda^+,\lambda^-,\lambda^0)\)
according to the three groups of rows. For \(\lambda\ne0\) form
\[
   v^*=(\lambda^- -\lambda^+ +\lambda^0u)/\|\lambda\|_1.
\]
Use \(v^*=0\) if \(\lambda=0\).
We have \(\|v^*\|_1\le1\). Round each component towards zero on the
grid \(\theta\), obtaining \(u'\). Run the singleton algorithm and
both child algorithms with prices \(u'\) on their fixed cells.
A failure discards this choice and target. On success save the triple
and form \(y\) from the singleton vector rounded down to \(\theta\)
and the two reported child vectors. Update
\[
       \lambda\ \longleftarrow\
       \big(\lambda+R(y)-\sigma\mathbf 1\big)_+ ,
\]
where the positive part is taken coordinatewise.

Suppose an exact competitor \(x\) of the fixed choice attains the
target. Its singleton and child trees show that none of the calls can
fail. For prices \(u'\) the singleton and the two child bounds give
\[
 u'\cdot y\ge u'\cdot x-(P+1)\theta-2e_{\ell+1}.
\]
Replacing \(u'\) by \(v^*\) costs at most \(2UP\theta\), so
\(v^*\cdot y\ge v^*\cdot x-\sigma\). Since \(R(x)\le0\), this means
\(\lambda\cdot(R(y)-\sigma\mathbf1)\le0\) before the update.
The squared Euclidean norm therefore increases by at most \(9rU^2\)
per step. The final multiplier dominates the sum of the shifted
residuals coordinatewise. For the mean \(\bar y\) of all \(N\)
vectors, linearity now gives
\[
   R(\bar y)\le
   \big(\sigma+3U\sqrt{r/N}\big)\mathbf 1
   \le(\sigma+\delta)\mathbf 1 .
\]
Test the last bound explicitly, rejecting the target if it fails.
This test also controls any accepted target for which there was no
exact competitor.

\paragraph{Choosing a distribution.}
Of all passing choices and targets keep one with largest target,
failing if there is none. Use its \(N\) triples with equal probability
and round \(\bar y\) down to the grid \(\theta\) to get \(z_s\).
The singleton and final rounding each lose at most \(\theta\)
coordinatewise. Adding the two child errors gives at most \(2a\theta\).
The cell error is at most \(\sigma+\delta+\theta\).
For any exact competitor its price rounded down to \(\delta\) is a
passing target for its own choice. The price loss is therefore at
most \(\sigma+2\delta+\theta\le e_\ell\). This proves the induction,
including the case of two empty children.

At the boundary normalise \(w\) by \(\|w\|_1\), using zero when
\(w=0\), and round towards zero on the grid \(\theta\) before the
call. Round \(z_s\) to the nearest multiple of \(\zeta\) in each
coordinate. This last rounding costs at most \(\zeta/2\), and
normalising and rounding the price costs at most \(2UP\theta\)
in the unit-norm comparison. The stated bounds follow.

\paragraph{Arithmetic and work.}
All targets, grid vectors and errors have denominators dividing
\(1/\theta\). The cell endpoints may also require the power of two
\(2^F\le4M\). Thus every multiplier has a common denominator
\(2^F/\theta^2\) and magnitude at most \(3NU\). The temporary
division by its norm is followed immediately by rounding, and no
denominator from this division passes to the next call. The mean
of the \(N\) vectors needs one further factor \(N\) before rounding.
All these bounds are polynomial in \(Q\). The initial prices may
also have a common polynomial denominator, which cancels on
normalisation. The exact mean vectors in the analysis are never
computed.

Encode a cell by the positions of unit increases of its indices,
allowing repetitions. Each position takes \(O(L)\) bits. The
reservation index, count and token also use \(O(L)\) bits.
For a path of recursive calls the logarithm of the product of the
numbers of choices is at most
\[
 O\left(\sum_{\ell=H}^F
      \big(D_{\mathrm{all}}L\,2^{-\ell/4}+L\big)\right)
 =O(qL^2/T^{1/4}+L^2)=O(q+L^2).
\]
This covers the singleton and both child cells at each level.
Each call makes only \(Q^{O(b)}\) additional iterations per choice,
including the target enumeration and both child calls. The product
of these factors along a path is \(2^{O(L^2)}\) for fixed \(b\).
The work between recursive calls is polynomial in \(Q\) and the input
word length. Choices are generated as lists of fields. A distribution
can be written as nested lists on a sequential tape, with no numerical
index for the full set of possible choices. Polynomial overhead in the
reduced computation preserves the displayed time bound.
\end{proof}

\subsection{Selecting actual boundary trees}
\begin{lemma}[Deterministic choice at the boundary]\label{lem:smallround}
Take the nonempty boundary occurrences of one upper derivation.
At each occurrence use a finite mixture of the distributions from
\cref{lem:smallprice} for the same count and root cell. Assume the
mixture weights at each occurrence have a common polynomial denominator.
Let \(Z\) be the sum over occurrences of the corresponding weighted
averages of the reported \(z\)'s. One can choose actual trees with
total physical profile \(Y\) satisfying
\[
           \|Y-Z\|_\infty\le 0.51 .
\]
The algorithm uses polynomially bounded numbers. Its time is polynomial
in the lengths of the distribution lists, \(Q\) and the input word length.
\end{lemma}
\begin{proof}
If the forest is empty, both totals are zero and there is nothing to choose. Otherwise $H=H_*$. Expand repeated occurrences separately and draw their mixtures
independently. The total number of bins is at most \(M\), and each tree
uses exactly its prescribed number. For each mixture round its average
reported vector down to the grid \(\zeta\). Let \(Z'\) be the sum of
these rounded vectors. The two errors satisfy
\[
 \|Z'-Z\|_\infty\le M\zeta,\qquad
 \|\mathbb E Y-Z'\|_\infty\le2M\zeta .
\]
Rounding the occurrences individually avoids any products of their
denominators.

\paragraph{A bound on changes of conditional means.}
Fix one coordinate. First expose the mixture choices at the roots.
At one root all possible means lie within \(2\zeta\) of its cell,
so their range is at most \(\omega_H+4\zeta\le2\omega_H\).
Then expose triples in parent-before-child order. Conditional on what
has been exposed, the pending subtrees are independent. At a node of
depth \(\ell\), only the mean of this subtree changes. Its singleton
lies in one fixed interval of length \(\omega_\ell\). Each child's
possible means are within \(e_{\ell+1}+2M\theta\) of that child's
fixed cell, by the induction in \cref{lem:smallprice}. The range
of the new conditional mean is thus at most
\[
  \omega_\ell+2\omega_{\ell+1}+4(e_{\ell+1}+2M\theta)
  \le4\omega_\ell ,
\]
where the child terms are absent at a leaf. Here
\(\omega_\ell\ge 1/(4M)\). Pad the exposure order by zero changes
at unused nodes. Across the forest there are at most \(2^\ell\)
nodes at depth \(\ell\). The sum of the squared range bounds is at most
\[
  4T\omega_H^2+16\sum_{\ell=H}^F2^\ell\omega_\ell^2
  \le20\sum_{\ell=H}^F2^\ell\omega_\ell^2
  \le 320/\sqrt{T}.
\]

For each centred increment the conditional log moment generating
function vanishes at zero and has derivative zero there. Its second
derivative is the variance under the exponentially tilted law, at most
one quarter of the squared range by comparison with the midpoint.
Integrating twice and iterating the conditional bounds gives
\(\mathbb E\exp(\lambda(Y_i-\mathbb E Y_i))\le\exp(\lambda^2 R/8)\)
with \(R=320/\sqrt T\). This is Hoeffding's argument~\cite{hoeff}.
Taking \(\lambda=\pm4(0.4)/R\) and applying Markov's inequality
bounds the probability of a deviation of at least \(0.4\) by
\(2\exp(-0.32/R)\). Call a coordinate bad when
\(|Y_i-Z'_i|>1/2\). Since \(2M\zeta<0.1\), the expected number of
bad coordinates is at most
\[
   200Q^6\exp(-\sqrt T/1000)<1/4 .
\]
The last inequality uses \(Q\le2^L\), \(L\ge14\) and
\(\sqrt T\ge4096L^8\). The exponential is only a proof bound.

\paragraph{Computing conditional estimates.}
For each coordinate use the distribution of its raw count, indexed
from zero through \(D_*=2QM\). An empty child has unit mass at zero.
At a node, for each triple convolve the two child arrays, shift by
the singleton raw count and average over the triples. At the roots
take the prescribed mixtures, then convolve over the independent
occurrences. A decision already fixed uses just its chosen option.
Test the bad event using the list divisor and the fixed \(Z'_i\).

Round each completed node array, each root mixture and each
successive convolution over roots down to the grid \(\zeta\),
component by component. Each such rounding costs at most
\((D_*+1)\zeta\) in \(\ell_1\) norm. All arrays are nonnegative
and have total at most one. For arrays with this property, the
error of a convolution is at most the sum of the input errors,
by expanding the difference into two terms. A convex combination
averages the errors. Induction on the prescribed bin count thus
bounds the error in a subtree of \(a\) bins by \(a(D_*+1)\zeta\),
regardless of the number of alternative triples. Including mixtures
and root convolutions, the estimate of the conditional expected number
of bad coordinates has absolute error at most
\[
     3PM(D_*+1)\zeta<1/(16M).
\]
Each convolution uses denominator dividing \(1/\zeta^2\). Before
rounding, averaging introduces only the single local list length
or mixture denominator. All partial sums are bounded by one
before summing over coordinates. This proves the arithmetic claim.

At each exposure try every positive-probability option and take
one minimising the estimated conditional expectation. The true
conditional expectation increases by at most \(2/(16M)\) because
the previous true value is a weighted average over these options.
There are at most \(M\) mixture decisions and \(M\) triple decisions.
At the end the number of bad coordinates is an integer less than one.
It is therefore zero. Since \(M\zeta<0.01\), this proves the stated
bound relative to \(Z\). Recomputing the arrays for every trial
takes polynomial time in the stated quantities.
\end{proof}

\section{Testing a table entry by averaging}\label{sec:pricing}

All tests must accept the comparison packing for its guesses and
target. Every accepted test must also yield a packing with the stated
loss. These requirements allow small errors in the linking rows.
Individual bin capacities will always be enforced exactly.

\begin{lemma}[Averaging]\label{lem:mean}
Consider $r$ affine residuals $R_i$ to be made nonpositive, with
$|R_i|\le U$, $U\ge1$. Let $0<\delta\le1$. Suppose that whenever
there is a comparison solution, for every $\lambda\ge0$ a procedure
returns a point $y$ with
$\lambda\cdot R(y)\le\delta\|\lambda\|_1$.
One can find a uniform mixture of
$N=\lceil16rU^2/\delta^2\rceil$ returned points with mean residuals
at most $3\delta$, or certify the absence of a comparison solution.
Each residual may be estimated from above with additive error $\delta$.
\end{lemma}
\begin{proof}
Start at $\lambda=0$. For each of $N$ steps let $\widehat R$
denote the estimates. Fail if the procedure fails or if
$\lambda\cdot\widehat R>2\delta\|\lambda\|_1$. Otherwise update
\[
  \lambda\gets(\lambda+\widehat R-2\delta\mathbf1)_+ .
\]
The cross term in the squared norm is nonpositive, and taking
positive parts cannot increase that norm. Thus each increase in
its square is at most $9rU^2$. The final multiplier dominates the
sum of the shifted residuals. Dividing by $N$ gives the bound
$2\delta+3U\sqrt{r/N}\le3\delta$. All tests pass in the presence
of a comparison solution. On a common grid dividing $\delta$ each
multiplier has the same denominator and magnitude at most $3NU$.
\end{proof}

\subsection{The variables and the units of the rows}\label{sec:rows}
Use the allocation rows of \cref{sec:allocation}, including the local
score target. Above the boundary use \eqref{eq:join}. Each of the at
most four stored bins is a separate choice. Keep its exact and
reconstructed integral counts fixed, and choose a feasible
\emph{integral} completion on its early lists. The test may average
these completions. Such averages respect capacity and can be floored
as in \cref{sub:upperbin}. The witness supplies an integral choice
because lowering active prefixes only frees volume.

At the boundary guess the cell of the whole subtree. Use both signs
of the comparison of the reported physical profile minus the local
requests with the label $X$, with allowance $\alpha_{Hv}$ on each
coordinate. For tokens subtract the prescribed share, and use the
same signed transfer convention as in \eqref{eq:join}, with no
physical contribution on transfer coordinates. Only systems whose
last depth is $H$ contribute here. In the comparison packing the
exact tree and its prescribed cell meet these tests.

Divide profit rows by $B$ and volume rows by their positive
reservation. A zero reservation forbids its uses. Keep candidate
supplies, junction masses and normalised physical prefixes in
their original units. For a low type $v$, divide the supply and
coverage rows by $n_v$. Parameterise its quantities by
\[
 z_v=\min\{n_v,S/\sigma_v\}\,t'_v,\qquad
 y'_v=n_v t_v,\qquad 0\le t_v,t'_v\le1.
\]
Thus the volume coefficient is at most one. The profit coefficient
is at most two because $n_v\pi_v\le2B$ by the class truncation.
For a late type use its multiplicity in the coverage row and keep
the individual candidate rows. In \cref{app:except} exclude
exceptional uses with $s_j>S_i$, as the guessed largest item
ensures we may. Then divide each exceptional volume row by $S_i$.

Before enforcing the linking rows, all remaining explicit variables
can be taken in independent intervals. Candidate fractions lie in
$[0,1]$, source claims in $[0,2Q]$ and transfer increments in
$[0,2q]$ by \cref{lem:quantize}. The intervals need only contain
the witness. Per-list limits on claimed amounts and all supply
constraints remain as rows. These intervals, the choices of bins
or of a boundary tree, and the block choices below exhaust the
variables. Thus minimising a weighted sum of residuals separates
over the indicated choices.

\paragraph{Bounds independent of the unreduced input.}
The numbers of rows, explicit variables, blocks and physical
coordinates and the absolute sizes of all normalised contributions
are bounded by fixed powers of $Q=qM$. There are at most
$q(1+L)Q$ nonlow candidates, each with a polynomial number of
candidate keys and lists. A list has at most $2Q$ raw units per
bin, with inverse divisor at most $1000Jq$. All copy scales are at
most one. In the second part $qW\le Q$, and the type and block
bounds in \cref{sub:second} apply. If the second part is absent,
the original low items enter only through $S,V$. The decoded fields
of each label have $O(L)$ bits. Reject fields outside their
enumeration bounds before reconstructing a row. The bin capacities
may be much larger than $Q$. They enter only the exact size
comparisons inside a choice.

\paragraph{Common size units.}
For integer data all ordinary packet sizes have denominators dividing
a common power of two at most $2^{R_0}$, since any nonempty packet
starts in a band of index at most $R_0$. An exceptional unit in
\cref{app:except} has denominator dividing
$q^2 2^{\lceil\log M\rceil}$. The one low reservation adds only the
denominator of $S/(Mq)$. The grid of \cref{sub:reserve} or the one
partial item in the fractional prefix makes this denominator
polynomial in the input record count. The product of these three
common multiples therefore suffices for all size additions within
a bin. Arbitrary rational data allow exact sums with polynomial
bit lengths instead.

\subsection{Second-part blocks with bounded coefficients}\label{sub:smallblocks}

This construction is needed only for \(M<m\). Write \(x=qW\),
so that \(M\ge qx^{41}\), and put \(Q=qM\). Let \(\mathcal G\)
denote the second-part blocks and \(\mathcal V\) the low and late
types of positive supply. A type \(v\) has size \(\sigma_v\),
rounded profit \(\pi_v\) and supply \(n_v\). For a late type we
continue to distinguish the individual candidates and use the type
only for the second-part places. The grouping and the partition of
ranks give
\[
  D=|\mathcal V|\le 2(W+1)q(2Wq^2+1)\le20x^3,\qquad
  |\mathcal G|\le1+4qW\le x^2 .
\]
Indeed successive complete block starts grow by a factor at least
\(1+1/(2q)\), and \(\ln(1+1/(2q))\ge1/(4q)\).
We shall also use
\begin{equation}\label{eq:totalsupplyprofit}
       \sum_{v\in\mathcal V} n_v\pi_v\le4(W+1)qB.
\end{equation}
There are at most \(2(W+1)q\) rounded profit classes in these ranges.
At lower endpoint \(P'\) each class retains at most \(B/P'\)
items of profit less than \(2P'\).

\paragraph{Separating types of small supply.}
Put \(K=x^6\). If a type \(v\) fits in some block \(g\) with
\(n_v<b_g/K\), designate one such block for \(v\). Reserve \(n_v\)
additional bins of this block, one per possible second-part item
of the type. This costs at most \(Db_g/K\le b_g/(8q)\)
additional bins at any block \(g\). Keep the supply and score
constraints, but omit designated types from all configurations and
all second-part coverage tests. Removing their old occurrences from
the witness frees space. One reservation per type, made globally,
suffices for all copies together.

\paragraph{Limiting repetitions.}
For each block \(g\) allow configurations \(C\) of the remaining
types with nonnegative integer counts \(a_{gv}(C)\), fitting its
rounded capacity and satisfying
\[
 a_{gv}(C)\le\min\{n_v,\lceil K n_v/b_g\rceil\}.
\]
A type that does not fit has count zero. Use the fractional bin
budget \(b'_g=(1+1/(8q))b_g\). To see that the witness fits,
consider a type with limit \(c\) in one block. Leave at most \(c\)
copies in each old bin. If an old bin had \(j>c\) copies, put
the surplus into \(\lceil j/c\rceil-1\le j/c\) additional bins
in groups of at most \(c\) copies. Each group fits since it came
from one bin. When \(c=n_v\) there is no surplus. Otherwise the
number of additional bins for this type is at most \(n_v/c\le b_g/K\).
Over all types the cost is at most \(Db_g/K\le b_g/(8q)\).
The empty configuration absorbs unused budget.

For each undesignated type define the normalised column
\[
       c_{gv}(C)=\frac{b'_g a_{gv}(C)}{n_v}.
\]
Whenever the type fits we have \(b_g/n_v\le K\), so every entry
is at most \((1+1/(8q))(K+b_g/n_v)\le3K\).
Let \(d_v\) be the second-part demand of this type in one copy,
namely \(y'_v\) for a low type or \(\sum_{j\text{ of type }v} y_j\)
for a late type. In a copy of scale \(\xi\) allow a separate
distribution over configurations in each block and use the rows
\begin{equation}\label{eq:smallcoverage}
             d_v/n_v\le \xi\sum_{g\in\mathcal G}\mathbb E c_{gv}(C_g).
\end{equation}
The demand on the left is already that of the copy. A unit witness
uses configuration frequencies divided by \(b'_g\), including the
empty configuration. Using the same distributions in every copy
and scaling its demands by \(\xi\) proves feasibility. The coefficient
on a low demand is particularly simple if the variable is stored
as \(y'_v/n_v\). The other shared constraints are unchanged.

\paragraph{Pricing a block.}
We give the oracle for the right side of \eqref{eq:smallcoverage}.
Write \(\widehat c_{gv}=Q^{-180}\lfloor Q^{180}c_{gv}\rfloor\)
for the entries used in the arithmetic. For prices \(w\) on the
coverage rows, maximise the sum of the priced columns independently
in each block. The price entries may be taken to be integers by
cancelling their common denominator. Use the empty configuration
for zero prices. Otherwise omit nonpositive prices and split the
count limit of each type into bundles of \(1,2,4,\ldots\) copies
and a final remainder, stopping at the limit. Every count up to
the limit is representable because each bundle contains at most one
more copy than the preceding bundles together. There are at most
\(2DW\) bundles. A bundle of \(j\) copies of type \(v\) has size
\(j\sigma_v\) and integer score
\[
    \left\lfloor
       \frac{Q^{180} w_v b'_g j}{\|w\|_1 n_v}
    \right\rfloor .
\]
For each successive bundle and score keep the minimum size, taking
the better of omitting and including the bundle. Initially only
score zero with size zero is present. Trace back a highest attainable
score within capacity. The sum of the scores of all bundles is
at most \(3K Q^{180}\), even before testing capacity, by the
count limits on types that fit. The table therefore takes time
polynomial in \(Q\) and the input word length. Neither multiplicities
nor capacities are table indices.

The loss against any feasible configuration is at most
\(2DW Q^{-180}\|w\|_1\) from flooring the bundle scores, and
at most \(Q^{-180}\|w\|_1\) from reporting \(\widehat c\).
After summation over blocks and multiplication by \(\xi\le1\)
this is at most \(Q^{-150}\|w\|_1\). This estimate compares the
returned columns with the exact witness columns, even though
the reported entries are on a common grid. A single entry or
bundle score uses only its own \(n_v\) in the denominator.
No product of the supplies is needed.

\subsection{Computing the local mixture}\label{sub:prices}
\begin{lemma}[Local test]\label{lem:oracle}
Each test can be run in
$2^{O(q+L^2)}\operatorname{poly}(\log(n_{\mathrm{in}}+2))$ time
on polynomial integer inputs. It accepts all comparison choices
and returns a mixture with error at most $Q^{-100}$ in every
normalised row of the modified test, including \eqref{eq:smallcoverage} with reported columns in place of the original coverage system. The individual patterns satisfy all capacity and
integer restrictions. On polynomial integer inputs all numerical values have polynomial magnitude.
\end{lemma}
\begin{proof}
Use \cref{lem:mean} with $\delta=Q^{-110}$.
Choose a fixed integer $c\ge20$ large enough that $Q^c$ bounds
the number of scalar terms in the entire system, the absolute
values of individual terms, variables and coefficients, and the
absolute residuals, as justified in \cref{sec:rows}. Set $U=Q^c$,
and use the same dimension bound, padding by zero rows, throughout
all tests of a trial. In particular the mixture length $N$ is common.
We explain how to produce a point for the current multiplier. In
a price calculation normalise the multiplier to have sum one,
leaving zero unchanged. Use the auxiliary mesh
$\beta=Q^{-200-10c}$. All appearances of these constants have
fixed exponents.

For an interval variable compare its two endpoints at the weighted
row prices. Round every individual summand of each endpoint's
cost to the mesh $\beta$ before summing. The total loss is at most
$2Q^c\beta$. For each upper bin, choose its early lists by the
singleton algorithm in \cref{lem:smallprice}, omitting cell limits,
keeping the other lists fixed and subtracting their sizes from
capacity. Use its signed maximisation prices with the sign reversed
for minimisation. At a boundary call \cref{lem:smallprice} with
$\zeta=\beta$ on the specified cell and count. The prices on profiles
are signed sums of row prices, so they have a common denominator.
Each profile coordinate occurs with coefficient of absolute value
one in each of at most two comparison rows. Thus even allowing
$Q^{2c}$ for the price norm, the two profile computations together
cost less than $Q^{-160}$ in weighted error. If a necessary bin or
tree cannot be produced, this trial of the test has no comparison
solution. The second-part choices of \cref{sub:smallblocks} cost
at most $Q^{-150}$ in the same units. Every comparison solution
gives a competitor in each separate choice, possibly a mixture
of configurations. Consequently the weighted residual for the
returned point is at most $\delta$ in normalised prices.

For the update, compute every residual by summing its scalar terms
rounded upwards to $\beta$, including separate summands of any
junction budget. This gives an upper estimate within $Q^c\beta$
of the residual. In particular we never add fractions with an
unbounded list of unrelated denominators. A single term uses only
a fixed number of products and quotients of fields, or one rounded
entry of a profile or configuration. The constraints on the guessed
totals themselves involve integer counts, multiples of the common
atom mass, or the common allowance grid in \cref{lem:quantize}.
Thus all computed fractions have polynomial numerators and
denominators. The bound $3\delta$ of \cref{lem:mean} suffices.
All loops apart from the cell and subtree search have polynomial
length in $Q$. For rational data the corresponding extra bit cost
is polynomial in the input length.
\end{proof}

\section{From accepted tests to actual bins}\label{sec:round}
Fix the best accepted root and expand its pointers, treating repeated
occurrences separately. There are at most $2M$ nonempty occurrences
above and at the boundary together. Indeed each stores at least
one bin or branches into two nonempty children, counting each
boundary occurrence as storing its full set of bins. For each
system, the sum of its scales is one by \cref{lem:scale}.

\paragraph{Restoring the explicit supplies.}
Summing a normalised row over its copies adds at most
$\eta_0=2M Q^{-100}$ to its right-hand side. Multiply all
candidate fractions and both low amounts by $1-Q^{-80}$.
This restores the candidate and type supplies, all reservation
volume bounds and the low score cap since
$(1-Q^{-80})(1+\eta_0)\le1$. This only decreases requests for slots,
transfers and second-part coverage. The scale reduction costs at
most $Q^{-80}(2L+6)B$, since the aggregate score caps sum to at most
$(2L+5)B$ before errors. The local targets together may have overstated
profit by at most $\eta_0 B$. Round the two physical low quantities
per type down to the grid $Q^{-100}$ after applying the reduction,
losing at most $2DQ^{-100} B$ for $D$ types, taken as zero when
there is no second part. All these losses together are below $B/q$.
For each low type form its own scaled total separately before rounding.
Interval endpoints for candidates, sources and transfer increments
are integers and the denominator $N$ of the mixture is common.
These amounts therefore share polynomial denominators, even after
the stated reduction. A sum of item masses may additionally require
the common factor $2^{R_0}$.

\begin{lemma}[Rounding the profiles]\label{lem:round}
We can obtain exactly $M$ bins deterministically. Each normalised
slot prefix falls short by at most three and each normalised token
prefix has excess at most three. On all junction and transfer lists
together, at most one unit of additional artificial mass suffices
for \eqref{eq:port} and \eqref{eq:list}.
\end{lemma}
\begin{proof}
Replace each boundary tree by its average reported vector.
Sum \eqref{eq:join} and the boundary comparisons. At every internal
edge the label cancels with the same sign at parent and child.
The requests and prescribed token shares sum to their global
amounts by \cref{lem:scale}. There is at most $\eta_0$ additional
error in each coordinate. On each transfer list and at each
junction the comparisons apply simultaneously to all key thresholds.
Thus a single additional $\eta_0$ at the largest key suffices for
each such list or junction. There are at most $Q^{10}$ of them
by the binary tree and band counts, also for the separate trees
in \cref{app:adaptive}. The sum is below one. These are allowances
for constructing a matching, with all artificial paths subsequently
deleted.

  In a physical coordinate the total comparison cost is at most
  \[
    11\sum_{\ell=0}^H 2^\ell\alpha_{\ell v}
    \le11\left(\frac{H+1}{100J}
    +\frac{1}{1000\kappa^2}\sum_{j\ge1}2^{-\lceil j/8\rceil}\right)<0.14 .
  \]
  There are at most \(2^\ell\) nodes at depth \(\ell\). Each label occurs in at most one parent comparison and its own comparison. An empty child uses only the tolerance in its parent's inequality. On early item lists the divisor is at least \(2^g\). Flooring costs less than \(\sum_{\ell<g-u}4\cdot2^\ell/2^g\le4\cdot2^{-u}\). Tokens, high items and the reservation incur no flooring. Thus the error before the random experiment is below \(0.15\), sufficient if there are no boundary trees.

  Finally use \cref{lem:smallround} on the boundary mixtures, which
  are uniform over $N$ outputs for each occurrence and use one
  prescribed root cell per occurrence. This changes every physical
  coordinate by at most $0.51$. The sum $0.15+\eta_0+0.51$ is
  less than three, as claimed.
\end{proof}
\section{From slots to a packing}\label{sec:return}
The integer high demands have no shortage because \(3/8<1\). Match them by Lemma~\ref{lem:match}. Each candidate in a middle or late band still has total requested fraction at most one. The next steps give a single integral choice per candidate.
\subsection{Rounding the second-part block counts}\label{sub:ceiling}

Assume \(M<m\). After fixing a derivation, let \(u\) index the
nonzero copies of the joint system, with scales \(\xi_u\).
They sum to one, and their number is at most \(M\), since each
nonzero scale is an integer multiple of \(1/M\). The copies can
use different mixtures of configurations. For each block take
the mixture that first chooses \(u\) with probability \(\xi_u\)
and then uses that copy's distribution. Let
\[
        h_v=\sum_{g\in\mathcal G}
                \sum_u \xi_u\,\mathbb E_u\widehat c_{gv}(C_g).
\]
With outer row error at most \(Q^{-100}\) per copy, the aggregate
second-part demand \(d_v^{\mathrm{tot}}\) for each undesignated type
satisfies
\[
           d_v^{\mathrm{tot}}/n_v\le h_v+ 2M Q^{-100}.
\]
Decreasing demands to respect the item supplies preserves this
inequality. We may round \(h_v\) down to the grid \(Q^{-100}\)
at the cost of one further \(Q^{-100}\) on the right. Compute
these quantities by averaging the reported entries on the common
grid of the outer test. The additional factor from the scales is
only \(M\).

\paragraph{Reducing the number of ceilings.}
Let \(\bar h_v\) be the rounded values. Seek a mean of tuples
\((C_g)_{g\in\mathcal G}\), one configuration from the recovered
support of each block, with
\[
       \mathbb E\sum_g\widehat c_{gv}(C_g)\ge\bar h_v
       \qquad\text{for each undesignated }v .
\]
The block mixtures above prove feasibility, since their independent
product has the required marginals. No product probabilities are
computed. For any row prices, scan the support in each block and
choose a maximising configuration of that block. This optimises
the tuple price exactly. Each entry is a multiple of \(Q^{-180}\),
and each tuple sum is between zero and \(3K|\mathcal G|\le x^9\).
If there are no rows, omit all these configurations. Otherwise
apply \cref{lem:mean} with row bound \(U=x^9\), precision
\(\delta=x^{-8}\) and \(r\le D\) rows. It gives \(N\) equally
weighted tuples with
\[
 N=\lceil 16rU^2/\delta^2\rceil\le x^{39},\qquad
 \frac1N\sum_{j=1}^N\sum_g \widehat c_{gv}(C_{gj})
          \ge\bar h_v-3x^{-8}.
\]
Here \(D\le20x^3\le x^4\) and \(x\ge1280\). The projected
multiplier updates can use the common denominator \(Q^{180}x^8\).
The final average introduces only the factor \(N\).

In block \(g\) take \(\lceil b'_g/N\rceil\) bins of each
\(C_{gj}\), counting repeated configurations separately. Since
\(c_{gv}\ge\widehat c_{gv}\), the resulting number of integral
places summed over blocks is at least
\[
       n_v(\bar h_v-3x^{-8})\ge d_v^{\mathrm{tot}}-4x^{-8} n_v .
\]
The overall number of additional bins due to ceilings is at most
\(N|\mathcal G|\le x^{41}\le M/q\). Including the bins for
designated types, each block uses at most
\((1+1/q)b_g\) bins before these ceilings. In particular the
rank estimate pays for the enlargement just once, independently
of how many copies occurred.

\paragraph{Restoring coverage.}
If the demand of a type exceeds the available integral places,
reduce it by the shortfall. For a late type decrease the actual
second-part candidate fractions in any fixed order until their
sum fits. For a low type decrease the second-part amount directly.
Designated types have sufficient bins since the aggregate demand
respects the supply. By \eqref{eq:totalsupplyprofit}, the entire
profit decrease is at most
\[
      4x^{-8}\sum_v n_v\pi_v\le16x^{-8}(W+1)qB\le B/q .
\]
Retain the ceiling of the surviving demand of each late type and
the floor for each low type. The ceilings fit since the available
numbers of places are integral. The cost of the low floors is
accounted for when filling the reservations. Erase unused places
and represent equal configurations by runs until the actual items
are assigned.
\subsection{From transfer inequalities to actual item fractions}\label{sub:actual}
On a regular list of band \(i\), delete fractional demand of total item count at most \(3K_i\), starting with the largest requested sizes, and match the rest fractionally by Lemmas~\ref{lem:round} and~\ref{lem:match}. A fraction of size one here means one whole item. This costs at most \(18P_0\). On a local pool \(I=[l,r)\) the same matching deletes at most \(3g_I\) packets of fractional demand. Each packet of such demand is worth at most \(2P_l\), regardless of the bands contributing to it. On the late packet list at most \(3g_*\) packet units need deletion, at cost at most \(6P_0\). Lemma~\ref{lem:scales} therefore bounds the total across these three kinds of lists by \(6(3+6+1)P_0\).

\Needspace{5\baselineskip}
\begin{lemma}[Matching across transfers]\label{lem:realize}
  The transfer requests of the middle candidates can be assigned fractionally to physical source packets, losing at most \(92P_0\).
\end{lemma}
\begin{proof}
  At source \(a\), by Lemma~\ref{lem:round}, the claims are short by at most \(3g_a2^{-a}\) in mass at any key threshold. Add this to \(\delta_P\) at that junction and replace the claims by the physical packet masses. Thus the total budget is at most \(30+3\cdot5+1=46\) units of mass. Include here the additional allowances of \cref{lem:round} for junctions and individual transfer lists. At every such list add its allowance at the largest key on the sending side. At every junction with budget \(\delta\) introduce an artificial supply of \(\delta\) at the largest key. Now every output prefix fits the input by \eqref{eq:port}. At a source with no actual packets or at an empty junction the same argument applies, with absent terms set to zero.

  Match the outgoing amounts to incoming amounts at each junction by Lemma~\ref{lem:match}. Within each transfer list do the same from the receiving amounts to the sent amounts by \eqref{eq:list}. The directed graph is acyclic. One first goes up the end junctions, then over a bridge, then down the beginning junctions to a terminal and a band. At every step the key can only decrease. Concatenating the fractional matchings gives paths from real or artificial supply to all requests, possibly with unused mass. To compute them, follow positive flow and subtract the minimum residual amount along a path. Each such step exhausts an arc, so only polynomially many paths are needed. Discard paths starting at artificial supply. Their mass is at most 46 by conservation, costing at most \(92P_0\). Every remaining path starts at a strictly earlier leaf by Lemma~\ref{lem:route}, and its key suffices for the item. This proves fractional feasibility with the required denominations.
\end{proof}

\subsection{One integral selection for all destinations}
A surviving fraction at a source \(a\) uses \(2^{a-i}\) of a packet per unit item fraction. At a local pool replace \(a\) by \(l\), and on the late packet list replace it by \(A\). Each physical packet can now be regarded as a unit slot. Candidates may have alternatives in several different pools of such slots. Ordinary slots are the regular and second-part places. Use only a candidate of the indicated late type for a second-part place. Within a regular band, a candidate may use a slot if its size fits. Lemma~\ref{lem:pool} in Appendix~\ref{app:dyadic} gives a joint integral selection that preserves or increases the aggregate profit before deletions. The cost of the deletions charged to each pool is at most \(4P_a\) for its own starting index \(a\). This costs at most \(4(\sum_a 2^{-a}+\sum_{I=[l,r)}2^{-l}+2^{-A})P_0\le20P_0\). Use the actual candidate key or the larger requested key throughout the rounding. For clarity, in a pool normalized to unit mass the key may be multiplied by \(2^{-a}\) for both slots and items. This keeps the product of key and normalized mass equal to physical size.

As in the flow rounding approach of~\cite{fast}, make a single
choice across all destinations. Aggregate equal ordinary places and
retain only the fractional support. To optimise the circulation
of \cref{lem:pool}, give the choice arcs their rounded profits and
start at zero flow. Augment by one on a positive-profit residual
cycle whenever possible. A best walk of each length through the
number of vertices from each starting vertex, with traceback,
finds a positive closed walk if one exists. Decompose it into simple
cycles and take a positive one. When none remains, decomposing a
feasible improvement into residual cycles proves optimality.
All profits in this computation are multiples of $\tau/q$, and
each candidate is worth at most $B$, so the number of improvements
is at most $qQ$ times the number of candidates. Capacities and
walk scores have polynomial magnitude on the reduced instance.
For the preceding fractional matchings, cumulative counts use the
common mixture grid, the factor from restoring supplies, and powers
of two through $2^{R_0}$. Artificial mass can be taken to be the
actual maximum prefix shortfall on that grid. Subtracting path
minima then preserves the grid.
\subsection{Filling the reservations}\label{sub:fill}
For \(M<m\) floor both aggregate low amounts per type. There are enough distinct items since the two amounts summed to at most the supply. The two floor losses together cost at most \(2(M/q)\tau\le2B/q\). Assign the second-part amounts to the places retained there. The first-part amounts have volume \(S'\le S\). For \(M=m\) use instead the divisible list of volume \(S'=S\) and value \(V\) from the density order. In either case lay out a prefix of volume \((1-4/q)S'\) in nonincreasing density across the reserved spaces. Its average density is at least that of the entire list, hence the value loss is at most \(4B/q\). Erase any item cut between bins or at the last endpoint. There are at most \(M\) cuts including the endpoint, costing at most \(M\tau=B/q\). Zero volume needs no action. The low loss, including preprocessing and the volume or value guess, is at most \((6+1+2+4+1)B/q=14B/q\).

\subsection{Returning to the given capacities}\label{sub:rank}
We use the rank labels introduced in Section~\ref{sec:allocation}.
Each computed bin has a label \(r\), the first rank of its block or rank \(M\) for a set-aside item, and load at most \(C_r\). Let \(N(i)\) be the number of computed bins labeled at most \(i\). We claim
\[
  N(i)\le(1+8/q)i\qquad (1\le i\le m).
\]
Initially exclude the extra bins of Lemma~\ref{lem:extra} from the count for \(i\le M\).
First suppose \(i\le M\) and let \([R,2R-1]\) be the rank interval containing \(i\), possibly truncated. The nominal count through its current block is at most \(i+R/q\). Indeed, a block of length one adds no overhang, and any longer block adds at most its length. For each rank interval starting at \(R'<q\) the divisor \(1/8\) permits no positive integral excess. For \(R'\ge q\), Lemma~\ref{lem:round} bounds its prefix excess by \(3R'/q\). Sum this bound over all interval starts through \(R\). Since \(\sum_{j=0}^{\log R}2^j=2R-1<2R\) when summing powers of two, we get
\[
  N(i)\le i+R/q+6R/q\le(1+7/q)i.
\]
Adding the extra bins affects this calculation only at \(i=M\), giving at most \((1+8/q)M\). For \(i>M\) the second-part block overhang is at most \(i/q\). Apply the enlargement factor once, then add the global ceiling allowance and the extra bins. This yields
\[
  N(i)\le M+(1+1/q)(i-M+i/q)+2M/q\le(1+8/q)i.
\]
Order the computed bins by their labels and split this order into consecutive groups of \(k=q/8\) bins. Discard a least-profitable bin from each complete group and keep the incomplete last group. This costs at most \(1/k=8/q\) of the total profit. Any prefix of length \(N\) contains at least \(\lfloor N/k\rfloor\) deletions. Hence, for \(N=N(i)\), the number of survivors is at most
\[
  N-\lfloor N/k\rfloor
  =\lceil(1-1/k)N\rceil
  \le\lceil(1-1/k)(1+1/k)i\rceil\le i .
\]
Assign the \(j\)th retained bin to original rank \(j\). If its label is \(i\), at least \(j\) survivors have labels at most \(i\). Thus \(j\le i\) and the load is at most \(C_i\le C_j\). After bucketing by label the deletion rule takes one pass.

\Needspace{5\baselineskip}
\begin{example}[Returning the three bins]
  In the derivation of Example~\ref{ex:transition} there is no nonempty boundary subtree. The six selected items match the six slots of their own sizes. The three bin labels are \(1,2,3\). Since \(k=1250\), there is no complete group and all three bins survive. The original profits sum to \(1875\), although the rounded high profit credited in the trial was \(1874.944\). This verifies one derivation. The guarantee for the maximizing choice uses only its score and the inequalities of the algorithm.
\end{example}

\section{Guarantee and running time}\label{sec:time}
\subsection{The complete algorithm}\label{sub:completealg}
We now give the steps together. The input consists of the items, capacities and \(d\) of Theorem~\ref{th:main}. The output gives the index of the assigned bin for each selected item. Keep the empty packing as an initial choice.
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=2em]
  \item Perform the direct tests of Section~\ref{sec:selection}. Compute $B_0$. For each guess $B$ of \eqref{eq:tightguess} perform the following steps and compare feasible outputs by actual profit. Compute the parameters, rank the bins, set aside the items of Lemma~\ref{lem:extra}, then form the candidate lists from the remaining items. Keep their original identities and the identities of the capacity ranks. Compute the capacity blocks of Section~\ref{sec:allocation}.
  \item Enumerate the counts \(N_i\), counts at each high profit level, packet counts, bridge masses, remaining list masses and rounded junction allowances from Sections~\ref{sec:selection}--\ref{sec:network}. Include the reservation guess of Section~\ref{sec:allocation}. Check all stated bounds, in particular \eqref{eq:local-mass} for each middle block. Reject shortages at any high profit level and take the prescribed smallest candidates. Compute the divisors, last depths and local systems. The scan giving bridge representatives in Lemma~\ref{lem:selectkeys} is used only in the proof. The table enumerates the corresponding codes.
  \item At depths from \(\min(H,F)\) down to zero, try all counts at most \(\lfloor M/2^\ell\rfloor\) and the labels of Section~\ref{sec:labels}. Use only the zero entry for an empty subtree, including when a requested child depth exceeds \(F\). At depth \(H\) try the boundary cells of Section~\ref{sec:history}. At all smaller depths try each permitted number of stored bins, their descriptions, and each pair of available child entries with the required counts. Test the targets of Section~\ref{sec:dp} by Lemma~\ref{lem:oracle}. If \(F<H\), no nonempty child is permitted below depth \(F\).
  \item Keep the best successful choice for each state by Lemma~\ref{lem:replace}. A state without a successful choice is unavailable. A trial without the required root is discarded. For a successful root add the fixed rounded high profit, the original profit set aside and, only when \(M=m\), the guessed low profit \(V\). Keep a largest resulting score across all trials.
  \item Expand the chosen derivation and use Lemma~\ref{lem:round}. Convert the second-part multiplicities and match the transfer requests by Lemma~\ref{lem:realize}. Select whole items by Lemma~\ref{lem:pool} and fill the reservations as in Section~\ref{sec:return}. Restore original item sizes. Apply the rank rule and output the retained assignments.
\end{enumerate}
For a positive optimum, the comparison packing gives admissible guesses by Sections~\ref{sec:selection}--\ref{sec:allocation}. Lemmas~\ref{lem:order}, \ref{lem:physcode} and~\ref{lem:virtcode} put its descriptions in the enumeration. Lemmas~\ref{lem:complete} and~\ref{lem:oracle} prove that some required root succeeds. This proves existence without requiring the chosen trial to coincide with the comparison trial.

\subsection{Approximation guarantee}
We compare the best certified score with \(\OPT\), then the packing obtained from that score with the score itself. All additive charges in the table are in units of \(B/q\). The first four rows arise in obtaining a certificate. The next three occur in recovering items. The last row combines the two directions for low profits.

\begin{center}\small
  \renewcommand{\arraystretch}{1.13}
  \begin{tabular}{@{}llr@{}}
    \toprule
    Operation                                    & Justification                                                & Charge       \\\midrule
    Profit and size rounding above the low range & Section~\ref{sub:reduce}                                     & \(1+6\)      \\
    First batches                                & Section~\ref{sub:initial}                                    & \(2\)        \\
    Local, late and bridge scans                 & Section~\ref{sub:represent}                                  & \(7(6+1+8)\) \\
    Rounding the local scores                    & Lemma~\ref{lem:complete}                                     & \(1\)        \\
    Local, regular and late slot shortages       & Section~\ref{sub:actual}                                     & \(6(6+3+1)\) \\
    Transfers and integral selection             & Lemmas~\ref{lem:realize}, \ref{lem:pool}                     & \(92+20\)    \\
    Restoring supplies and coverage & Sections~\ref{sec:round}, \ref{sub:ceiling} & \(1+1\) \\
    Low items, including the guess               & Sections~\ref{sub:reduce}, \ref{sub:reserve}, \ref{sub:fill} & \(14\)       \\\midrule
    Total before rank deletion                   &                                                              & \(303\)      \\
    \bottomrule
  \end{tabular}
\end{center}
We used \(P_0\le B/q\) throughout. The original size of each retained item is at most the size used in the test, and the original profit is at least the credited profit. Consequently the computed bins before rank deletion have profit at least \(\OPT-303B/q\). Section~\ref{sub:rank} retains at least a \(1-8/q\) fraction of this amount. Using \eqref{eq:tightguess}, we obtain
\[
  (1-8/q)(\OPT-303B/q)
  \ge (1-316/q)\OPT\ge(1-\varepsilon)\OPT.
\]
Here \(8+303\cdot65/64<316\) and \(316/q\le1/d\le\varepsilon\).
Rank deletion applies to the profit left after all additive charges.

\subsection{Cost on the reduced instance}
All integer guesses cost \(O(L^2)\) bits besides the \(O(q)\) bits for the counts at high profit levels. A volume or value guess adds a polynomial factor in \(q\) and the reduced number lengths. An upper test tries a constant number of labels at once. The bounds we need are collected below. The first three rows count bits. The last two rows count explicitly listed objects in a single test.
\begin{center}\small
  \renewcommand{\arraystretch}{1.1}
  \begin{tabular}{@{}lll@{}}
    \toprule
    Quantity                     & Upper bound                & Justification                                   \\\midrule
    Discrete trial guesses       & \(O(q+L^2)\)               & Sections~\ref{sec:selection}--\ref{sec:network} \\
    Physical label or stored bin & \(O(q\kappa\chi+L^2)\)     & Lemma~\ref{lem:physcode}                        \\
    Transfer label               & \(O(q\kappa\chi+L^2)\)     & Lemma~\ref{lem:virtcode}                        \\
    Boundary choices and calls   & \(2^{O(q+L^2)}\) & Lemma~\ref{lem:smallprice} \\
    Iterations of one local test & \(Q^{O(1)}\) & Lemma~\ref{lem:oracle} \\
    \bottomrule
  \end{tabular}
\end{center}
The count at a node has \(O(L)\) bits. There are at most \(1+(2L+5)q(2T+1)\) local target values. These factors are polynomial in \(q,W\) because \(M=O(q(qW)^{41})\) and \(T\) is polynomial in \(L\). Thus the number of tests is \(2^{O(q\kappa\chi+L^2)}\) up to these factors. By \cref{lem:oracle,lem:smallround} the work per test
and for rounding is bounded by the same expression. Matching and
reconstruction use polynomial work on the reduced data. Expanding
pointers yields at most $2M$ nonempty occurrences.
\subsection{Linear work on the original integer input}
Here \(n_{\mathrm{in}}=n+m_{\mathrm{orig}}\), counting bins before truncation. The \(m\) used inside the algorithm is at most \(n\). If \(q>n_{\mathrm{in}}\), polynomial work in \(n_{\mathrm{in}}\) is absorbed by the parameter term. Otherwise stably radix-sort polynomially bounded integer sizes and capacities. For density ordering, let \(s_{\max}\) be the largest item size. The key \(\lfloor s_{\max}^2 p_i/s_i\rfloor\) distinguishes distinct densities, since their difference is at least \(1/s_{\max}^2\). These keys use a constant number of words. The initial density buckets use \(O(\log(n_{\mathrm{in}}+2))\) exponents. Use a bit vector of occupied buckets and one queue per bucket. Append eligible items in increasing order of size and then index, keeping a partially used item at the head of its queue. Each fill finishes an item or a bin. Leading-bit queries can use tables on half words of \(\lceil\log(n_{\mathrm{in}}+2)\rceil\) bits by splitting longer operands into constantly many chunks.

To classify items in a dyadic range starting at \(\tau\) or \(B/(qn)\), use the leading bit of the integer quotient of profit by its starting value, followed by integer division for the rounded level. The dyadic bound \(B\) has polynomial numerator and denominator. Standard radix sorting by the resulting keys and size gives the lists in linear time. Retain the nonlow candidates once, and obtain low group endpoints directly by array indices. For the direct density case prefix sums give the minimum-volume query by binary search. Only the reduced data enter any trial. Powers used to guess volumes can be formed with polynomial bit length in \(q,\log(n_{\mathrm{in}}+2)\).

When expanding the winning trial, do not list all empty places in second-part configurations. A run of equal configurations with multiplicity \(a\) and \(l\) places of one type represents \(al\) places. Traverse runs separately for each type up to its required amount. Division with remainder by \(l>0\) identifies a bin and position in a run. Thus each run-type pair has constant overhead besides the actual assignments. Low types use distinct original items from their recorded groups. Traverse the direct density list once if needed, and consolidate reservation units by bin. The number of computed bins is \(O(m)\) by the rank bound. Bucket the bins by rank and discard a least-profitable bin from each complete group in one scan as in Section~\ref{sub:rank}. These operations take \(O(n_{\mathrm{in}})\) plus polynomial work on reduced data.

\paragraph{Avoiding high precision in the final scan.}\label{sub:scan}
When \(M<m\), the grid for a positive guess \(S\) gives \(S/(Mq)\) a denominator dividing \(Mq^2\) for integer data. We need only the total number of reserved units in each of the \(M\) first-part bins. Form the endpoints of the consolidated reserved intervals before expanding any low types. For a run of \(a\) equal low items of size \(\sigma\) starting at offset \(x\), the item at index \(j=0,\ldots,a-1\) occupies \([x+j\sigma,x+(j+1)\sigma)\). Inside the part \([l,r)\) of that run belonging to one bin, keep exactly the indices from \(\lceil(l-x)/\sigma\rceil\) through \(\lfloor(r-x)/\sigma\rfloor-1\), clipped to the run. Empty ranges are skipped. Advancing through runs and bins uses one such computation per intersection, at most the sum of their numbers. Both numbers are polynomial in \(q,W\). The interval for the last bin is shortened at the chosen density cutoff. All resulting item indices fit in ordinary words. If \(M=m\), the direct fractional optimum uses at most one partial item. Its numerator and denominator, and hence those of the bin endpoints after one common scaling, have polynomial magnitude for polynomial integer inputs. Thus this second case also allows constant work per actual item. The final choice of bins can use their original integer profits.

All arithmetic on the reduced instance is charged in bit operations.
In particular the sequential convention of \cref{sec:model} is
applied only after compression. Each original record is read or
written only a constant number of times in the input and output scans.

\subsection{Comparing sums of rational input data}\label{sub:smallsums}

Even when the individual denominators are small, forming a common
denominator for a whole list could produce a very large integer.
The following implementation keeps the numerical bound for such
inputs in the bit model.

\begin{lemma}\label{lem:sign}
For a list of $r$ signed fractions $a_i/b_i$, $b_i>0$, one can
determine the sign of their sum in polynomial time using integers
of magnitude at most $O(r(1+\max_i\{|a_i|,b_i\}))$.
\end{lemma}
\begin{proof}
Divide the absolute numerators by their denominators. Keep the
signed sum $z$ of the integer parts and a remainder per term. At
each step double each remainder, divide by its own denominator
to obtain its next digit and remainder, and replace $z$ by twice
$z$ plus the signed sum of the digits. After $j$ steps the exact
sum multiplied by $2^j$ differs from $z$ by less than $r$ for a
nonempty list. Stop with its sign whenever $|z|\ge r$. Otherwise
after $2+\lceil\log(r+1)\rceil+\sum_i\lceil\log(b_i+1)\rceil$
steps the sum must be zero. Indeed a nonzero sum has magnitude at
least $1/\prod_i b_i$, so at that point its scaled magnitude would
exceed $2r$. Neither the product nor the scaling factor is formed.
The empty list gives zero directly.
\end{proof}

Represent an exact size or profit sum by its terms. A comparison
uses \cref{lem:sign} on the difference. We detail why the term lists
and the magnitudes of their entries stay polynomial for inputs with
polynomial numerators and denominators.

\begin{itemize}[leftmargin=1.5em]
\item In the initial fractional scan record a partial fill by
subtracting the volumes already used. There is only one partly
filled bin at a time, though several items may have remainders.
To see that repeated subtractions give short expressions, keep the
current bin residual and the item remainders as separate lists.
A fill exhausts at least one of its two arguments. The one surviving
remainder is the difference of these lists, which are then retired.
Thus each original term occurs in at most one live list. Copy the
smaller argument for the profit computation and multiply its terms
by the single item density. There are at most $n+m$ fills.
Compare the sum to successive powers of two to obtain $B_0$.
For bounded rational inputs the profit of any feasible item is
an inverse polynomial or larger, and the sum of all profits is
polynomial, so all these powers and their reciprocals are polynomial.
\item With $B=hB_0/256$ all profit scales and rounded objectives
have common polynomial units within a trial. When $M=m$, the
reservation for a target value consists of a full prefix and a
remaining profit times one inverse density. Its volume is a list of
$O(n)$ terms. With a second part the volume grid uses a single
input size times a polynomially bounded ratio. Its positive powers
of two are bounded by total capacity divided by the smallest size.
Every exceptional reservation uses a single guessed item size.
\item Each pattern or count computation adds polynomially many
sizes, each multiplied by bounded counts or packet factors.
Keep a minimising list at each state and compare alternatives
without concatenating competing histories. Rounding a price or a
normalised row contribution concerns a fixed number of factors at a
time. In particular only the second-part case has variables with
coefficients involving division by $S$. Its $S$ is a single fraction.
The grids of \cref{sec:pricing} therefore work without modification.
\item For reconstruction, sums of original sizes and profits and
the endpoints of fractional prefixes are again lists of polynomial
length. A quotient rounded to an integer index can be obtained by
comparing with integer multiples by binary search. The same applies
to the direct algorithm of \cref{app:bounded}. All operations on
these lists take polynomial bit time per use. For general rational
inputs the powers and individual terms may require more bits, but
their bit lengths remain polynomial in $\abs I$.
\end{itemize}
\subsection{The additive form of the bound}\label{sub:add}
Put \(x=\ln(n_{\mathrm{in}}+2)\). The work besides scans on integer data is \(2^{O(q\kappa\chi+L^2)}\operatorname{poly}(q,\log(n_{\mathrm{in}}+2))\). For \(x\le(q+2)^2\) we have \(L=O(\log(q+2))\), \(J=O(1+\log\log(q+2))\), \(\kappa=O(\theta)\) and \(\chi=O(1+\log\theta)\). The second bound on \(\kappa\) follows from \(H\le\max(88,F+1)\) and \(M\le m\). Thus this work is \(2^{O(G(d,m))}\). Otherwise \(q\le\sqrt x\) and \(L=O(\log x)\). The logarithm of the work is \(O(\sqrt x(1+\log x)^2+\log^2 x)=o(x)\) uniformly. This gives the additive bound for the explicit list. For rational inputs the reduced input coefficients have bit length polynomial in \(q\) and \(|I|\). The only exact sums of unrounded input fractions needed in the reduced tests are size or profit sums of polynomially many terms. Their bit lengths are polynomial in these parameters. The recursive choices and rounding estimates use the same fixed grids as for integer data. The same split absorbs \(L^2\) and the remaining input factors are polynomial. Thus the bit bound is \(2^{O(G(d,m))}|I|^{O(1)}\).

\subsection{Completion of the proof}
\begin{proof}[Proof of Theorem~\ref{th:main}]
  Section~\ref{sub:rank} assigns each retained bin to a distinct original rank of sufficient capacity. Since every item was selected at most once, this gives a feasible packing. The preceding loss calculation gives profit at least \((1-316/q)\OPT\), which suffices since \(316/q\le1/d\le\varepsilon\). Here \(n_{\mathrm{in}}=n+m_{\mathrm{orig}}\) even when some bins are discarded in preprocessing. Substitution in Section~\ref{sub:add} gives \(2^{O(G(d,m))}+O(n+m_{\mathrm{orig}})\) word operations. The rational bound uses the binary length of the entire input. For a common capacity the expansion in Section~\ref{sec:model} gives the claimed bounds.
\end{proof}

\section{Why two or three items per bin suffice}\label{sec:hardness}
We turn to the running-time exclusions. In the reductions below,
$F$ denotes a 3-CNF formula with $v$ variables and $c$ clauses,
and $S=v+c$. The auxiliary parameters of the algorithm will no
longer be needed.

Two bins of capacity ten can hold items of sizes $6,6,4,4$. Changing
the capacities to nine and eleven makes this impossible. The total
size still equals the total capacity, so both bins would have to be
full, and every item has even size. We use this observation about
equality of totals to encode choices. With a separate capacity for
each bin we can prescribe the sum of a pair of items. With one
common capacity we can prescribe the same sum by adding a third item.

\begin{theorem}[Reduction with linear inverse accuracy]\label{th:reduction}
After deciding trivial cases, we can reduce $F$ in polynomial time
to an instance with $n$ items in any row of \cref{tab:instances},
with either $p_i=1$ for every item or $p_i=s_i$ for every item. In each case
\begin{equation}\label{eq:common}
  d=n+1\le 190S,\qquad
  \frac{\max_i s_i}{\min_i s_i}<1+\frac{1}{n^2},\qquad
  \sum_i s_i=\sum_j C_j .
\end{equation}
If $F$ is satisfiable, every $(1-1/d)$-approximation packs all items.
If $F$ is unsatisfiable, no packing does.
\end{theorem}

\begin{table}[htbp]
\centering\small
\caption{Numerical bounds for the three reductions. The first two use
integers of order $O(n^4)$. In the last row the two bounds are for
the numerator and denominator of an item size, respectively.}
\label{tab:instances}
\begin{tabular}{@{}llcl@{}}
\toprule
Capacities & Number of bins & Maximum occupancy & Numerical data \\
\midrule
Pairwise distinct & $n/2$ & $2$ & Polynomial integers \\
Identical & $n/3$ & $3$ & Polynomial integers \\
Identical & $2$ & $n/2$ & $O(n^8)$ and $O(n^6)$ \\
\bottomrule
\end{tabular}
\end{table}

The first two bounds on the number of items are sharp. With distinct
capacities and at most one item per bin, an exchange argument gives an
exact greedy algorithm. With identical capacities and at most two
items per bin, a dynamic programme on intervals suffices. Both work
for arbitrary profits. In the last row, integer sizes and polynomially
bounded integer capacities allow a dynamic programme on the two bin
loads. We give these algorithms in \cref{sec:easy}.

The bound $d\le190S$ lets us transfer both exponent bounds from
3-SAT without changing any logarithmic power. We prove
\cref{th:bounds} from \cref{th:reduction} in \cref{sec:transfer}.

\section{From satisfiability to packing every item}\label{sec:matching}

We first separate the approximation argument from the construction
of the sizes. Write $P=\sum_i p_i$ and $p_{\min}=\min_i p_i$.

\begin{lemma}\label{lem:gap}
If $P<d\,p_{\min}$ and a packing of all items exists, every
$(1-1/d)$-approximation packs all items. This holds for $d=n+1$
under the size bound in \eqref{eq:common} and either profit rule.
\end{lemma}
\begin{proof}
A packing omitting an item earns at most $P-p_{\min}<(1-1/d)P$.
When all items fit, $\OPT=P$. For unit profits $P=n$. For profits
equal to sizes,
$P/p_{\min}<n(1+1/n^2)=n+1/n\le n+1$.
\end{proof}

A three-dimensional matching instance has three disjoint parts of
size $u$ and a set of $t$ triples, each containing one element from
each part. A perfect matching covers every element exactly once.
The following construction uses a separate pair of elements for each
literal occurrence in a clause. This keeps both the number of triples
and the maximum degree small.

\begin{lemma}\label{lem:3dm}
A 3-CNF formula with $\ell$ literal occurrences and no empty clause
can be transformed into an equivalent perfect three-dimensional
matching instance with $u=2\ell$, $t\le7\ell$ and all degrees between
one and six, provided $\ell>0$.
\end{lemma}
\begin{proof}
Ignore unused variables. For a variable occurring $b$ times,
number its occurrences cyclically from 1 to $b$. For occurrence $j$
make $x_j$ in the first part, $y_j$ in the second and two elements
$z_j^{\mathrm T},z_j^{\mathrm F}$ in the third. The names are local
to the variable. Include the two triples
\[
  (x_j,y_j,z_j^{\mathrm F}),\qquad
  (x_j,y_{j+1},z_j^{\mathrm T}),\qquad y_{b+1}=y_1 .
\]
If a matching uses the second choice at $j$, the element $y_{j+1}$
is occupied. Covering $x_{j+1}$ then forces the second choice there.
Consequently a perfect matching uses the same choice throughout each
cycle. The first choice leaves all true tokens available and the second
leaves all false tokens available. For $b=1$ the choices still have
different tokens.

For a clause of length $w$, create $w$ new pairs, each with one
element in the first part and one in the second. The first pair may
form a triple with the true token of each positive occurrence or
the false token of each negative occurrence in the clause. Each of
the remaining $w-1$ pairs may use either token of any occurrence in
that clause.

A satisfying assignment leaves exactly $w$ tokens available for this
clause. Give a satisfying token to its first pair and distribute the
others bijectively to the remaining pairs. Conversely the choices on
the variable cycles define an assignment, and the token used by the
first pair of each clause certifies a true literal.

There are $\ell$ variable pairs, $\ell$ clause pairs and $2\ell$
tokens. In addition to $2\ell$ variable triples, each clause contributes
$w+2w(w-1)\le5w$ triples. Each $x_j$ and $y_j$ has degree two,
a clause pair element has degree $w$ or $2w$, and a token occurs in
one variable triple and at most $w$ clause triples. All degrees are
positive.
\end{proof}

An empty clause or an empty conjunction can be decided directly.
Henceforth the instance is nonempty. Every element has positive
degree, so $u\le t$. Since $\ell\le3c$, we have
\begin{equation}\label{eq:t}
  u\le t\le 7\ell\le21S .
\end{equation}
In particular, there are elements of degree two on every variable cycle.

\section{Polynomially bounded sizes and capacities}\label{sec:pairs}

Number the three parts by $r=0,1,2$ and the elements of each part
by $i=1,\ldots,u$. The element $(r,i)$ has the unique number
$a(r,i)=ru+i$. For a triple $e\in\{1,\ldots,t\}$, let $a_{er}$
be the number of its element in part $r$.

\subsection{Three prescribed pairs for each triple}

We introduce three bins for $e$, one for each of its elements. Each
bin should receive a copy of that element and one of three items
called \emph{connectors} belonging to $e$. A dummy copy in bin $r$
will require connector $r$, and a real copy will require connector
$r+1$ modulo three. If a single bin takes the next connector, the
next bin must do the same. We now show how to enforce these rules
using only integer sizes and capacities.

Put
\begin{equation}\label{eq:offsets}
  L=10(6u+1),\qquad Q=(t+1)L,\qquad
  M=\bigl(2(9t)^2+2\bigr)Q .
\end{equation}
The common contribution $M$ to every size controls the number of
items in a bin and the ratio of sizes. The smaller terms determine
which pairs fill a bin exactly. Use the three tags
$\tau_0=\tau_1=1$ and $\tau_2=4$.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Object & Multiplicity & Size or capacity \\
\midrule
Real copy of element $(r,i)$ & $1$ & $M+10a(r,i)+\tau_r$ \\
Dummy copy of $(r,i)$ & $\deg(r,i)-1$ & $M+10a(r,i)+2$ \\
Connector $(e,s)$ & $1$ for each $s=0,1,2$ & $M+eL+s$ \\
Bin $(e,r)$ & $1$ for each $r=0,1,2$ & $2M+q_{er}$, where $q_{er}=eL+10a_{er}+2+r$ \\
\bottomrule
\end{tabular}
\end{center}

Each part contributes $t$ element copies, since the sum of its
degrees is $t$. Thus there are $6t$ items and $3t$ bins. All offsets
from $M$ or $2M$ lie strictly between zero and $Q$. In particular
$10a_{er}+2+r\le30u+4<L$. Taking the quotient by $L$ in $q_{er}$
recovers $e$, and the units digit gives $2+r$. The capacities are
therefore pairwise distinct. No three items fit in any bin.

\begin{lemma}\label{lem:pairs}
The total size equals the total capacity. All $6t$ items fit if and
only if the triples contain a perfect matching.
\end{lemma}
\begin{proof}
First suppose that all copies have tag two. For every $e$ and $r$
put one copy of element $a_{er}$ with connector $(e,r)$ in bin
$(e,r)$. This fills the bin exactly and uses all copies. Restoring one
real copy per element changes the total by
$u((1-2)+(1-2)+(4-2))=0$. Hence a packing of all items has to fill
every bin exactly, with two items per bin.

The offsets of two element copies sum to at most $60u+8<L$, while
every target offset exceeds $L$. Thus every bin needs a connector.
There are exactly as many connectors as bins, so each bin receives
one. Write $a$ and $\tau$ for the number and tag of its element copy
and $(e',s)$ for its connector. Exact filling of bin $(e,r)$ means
\begin{equation}\label{eq:tight}
  e'L+10a+\tau+s=eL+10a_{er}+2+r .
\end{equation}
Both remainders after the multiples of $L$ are below $L$, and
$\tau+s\le6$. Comparing the quotients by $L$, then the tens and
units of the remainders, gives $e'=e$, $a=a_{er}$ and
$\tau+s=2+r$. A dummy copy requires $s=r$. A real copy requires
$s=1,2,0$ for $r=0,1,2$, respectively.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=0.72cm,font=\small,
    indexnode/.style={circle,draw=blue!40!black,fill=blue!5,inner sep=0pt,minimum size=5.1mm},
    link/.style={draw=blue!40!black,line width=.85pt}]
  \foreach \shift/\titletext in {0/All dummy copies,6.6/All real copies}{
    \begin{scope}[xshift=\shift cm]
      \node[font=\small\bfseries] at (1,1.05) {\titletext};
      \node[anchor=east] at (-.42,0) {Bin $r$};
      \node[anchor=east] at (-.42,-1.7) {Connector $s$};
      \foreach \i in {0,1,2}{
        \node[indexnode] (b\i) at (\i,0) {$\i$};
        \node[indexnode] (c\i) at (\i,-1.7) {$\i$};
      }
      \ifdim\shift pt=0pt
        \foreach \i in {0,1,2}{\draw[link] (b\i)--(c\i);}
      \else
        \draw[link] (b0)--(c1) (b1)--(c2);
        \draw[link,preaction={draw=white,line width=3pt}] (b2)--(c0);
      \fi
    \end{scope}
  }
\end{tikzpicture}
\caption{The only two ways to fill the three bins of a triple $e$.
One real copy forces a cyclic shift of all three connectors.}
\label{fig:cycle}
\end{figure}

\Needspace{5\baselineskip}
For a fixed $e$, the three connector indices must form a permutation.
As \cref{fig:cycle} shows, a real copy in one bin takes the connector
that the next bin would need for a dummy copy. Going around the
cycle forces three real copies. Otherwise all three copies are dummy.
The triples using real copies cover each element exactly once, since
it has a unique real copy.

Conversely, for each triple of a perfect matching use the real copies
and the cyclic shift. Give every other triple dummy copies and the
identity permutation. Each element occurs outside the matching
exactly as many times as it has dummy copies. Equation~\eqref{eq:tight}
then gives the required packing.
\end{proof}

\subsection{One common capacity}

\begin{lemma}\label{lem:triples}
Adding one item of size $M-q_{er}$ per bin and replacing all
capacities by $3M$ preserves the existence of a packing of all
items. Each new bin holds at most three items.
\end{lemma}
\begin{proof}
For each bin the capacity increase equals the size of its added item.
Thus the totals remain equal, and any packing of all the original
items extends by placing the added items in their respective bins.
Since $M>4Q$, every size exceeds $M-Q>3M/4$.

Conversely, packing $9t$ items into $3t$ bins requires exactly three
items per bin. Three original items exceed $3M$, so each bin needs
an added item. There are exactly $3t$ of them. Label each bin by the
added item it contains and remove this item. The remaining pair
fits the original capacity $3M-(M-q_{er})=2M+q_{er}$.
\end{proof}

Both constructions have $n\le9t$. All item sizes lie in
$(M-Q,M+Q)$, whence
\[
  \frac{\max_i s_i}{\min_i s_i}
  <\frac{M+Q}{M-Q}
  =1+\frac{2}{2(9t)^2+1}<1+\frac{1}{n^2}.
\]
Since $u\le t$, we have $Q=O(t^2)$ and $M=O(t^4)$.
If only the occupancy restrictions are wanted, choosing $M=10Q$
already suffices and gives integers of order $O(n^2)$. In that case
the size ratio is below $11/9$ and $d=2n$ suffices by \cref{lem:gap}.

\section{Two identical bins}\label{sec:two}

For two bins we use rational sizes. The denominators encode separate
conditions on the elements of a matching. Each item involves at most
three primes, and the two capacities are integers.

\begin{lemma}\label{lem:two}
For the matching instance of \cref{lem:3dm}, put
$k=\max\{4u,t+2u\}$. One can construct $n=2k\le8t$ items and two
identical bins satisfying the size ratio and equality of totals
in \eqref{eq:common}. All items fit if and only if a perfect matching
exists. No bin holds more than $k$ items. Each size has numerator
$O(n^8)$ and denominator $O(n^6)$, and each capacity is $O(n^3)$.
\end{lemma}
\begin{proof}
Number the elements from $1$ to $h=3u$, and denote their degrees
by $\delta_i\in\{1,\ldots,6\}$. Take distinct primes greater than
eleven for the elements $r_1,\ldots,r_h$ and for two chains of links
$a_1,\ldots,a_{h-1}$ and $b_1,\ldots,b_{h-1}$. Write
$\alpha_i=1/a_i$, $\beta_i=1/b_i$ for the links and set
$\alpha_0=\alpha_h=\beta_0=\beta_h=0$.

For each triple $e$ create an item $T_e$, and for each element $i$
create two items $A_i,B_i$. Give them the following offsets.
\[
 \begin{aligned}
 w(T_e)&=\sum_{i\in e}1/r_i,\\
 w(A_i)&=-1/r_i+\alpha_i-\alpha_{i-1},\\
 w(B_i)&=-(\delta_i-1)/r_i+\beta_i-\beta_{i-1}.
 \end{aligned}
\]
The offsets sum to zero. At each element the coefficient is
$\delta_i-1-(\delta_i-1)=0$, and both chains telescope.
Add $|t-2u|$ items of offset zero. The number of items is
$t+6u+|t-2u|=2k\le8t$ since $u\le t$.
Set $D=3n^2$, make the size of item $X$ equal to $D+w(X)$,
and give each bin capacity $kD$.

Every offset has absolute value less than one. Thus
$(k+1)(D-1)>kD$ and the ratio of sizes is below
$(D+1)/(D-1)=1+2/(D-1)<1+1/n^2$.
The total size is $2kD$. Consequently a packing of all items has
exactly $k$ items and offset sum zero in each bin.

In a subset of items the coefficient of $1/r_i$ has absolute value
at most $\delta_i$, and each link coefficient has absolute value
at most one. A zero offset sum forces all these coefficients to
vanish. Indeed, fix a prime $p$ and write $c$ for its coefficient.
Each other term has denominator coprime to $p$, a property preserved
by addition. Hence $c/p$ must have reduced denominator coprime to
$p$, so $p$ divides $c$. Since $|c|<p$, we have $c=0$.
This also gives a test for zero offset sum using only a counter
per prime, without forming a common denominator.

In a full packing the coefficient at link $a_i$ equates the bin
membership indicators of $A_i$ and $A_{i+1}$. Thus all the $A_i$
belong to one bin, and likewise all the $B_i$ belong to one bin.
If both families were in the same bin, its coefficients at the
$r_i$ would require every incident triple for every element.
The other bin would have only the $|t-2u|<k$ padding items
available. Hence the families are in opposite bins. The bin
containing the $A_i$ requires exactly one incident triple per
element, which gives a perfect matching.

Conversely, put the $u$ matching triples with the $A_i$ and the
remaining triples with the $B_i$. Both offset sums vanish.
The two item counts are $4u$ and $t+2u$. Adding the padding items
to the smaller side gives $k$ items in each bin, as required.

It remains to bound the primes. Put $x=9u+16$ and $N=x^2$.
For a prime $p\le 2N$, its exponent in $\binom{2N}{N}$ is the sum
over $p^j\le2N$, $j\ge1$, of
$\lfloor 2N/p^j\rfloor-2\lfloor N/p^j\rfloor$,
by counting multiples in the factorials. Each summand is zero or one,
so the entire power of $p$ dividing this coefficient is at most $2N$.
Writing $\pi(y)$ for the number of primes at most $y$, we obtain
\[
 2^N\le \prod_{j=1}^N\frac{N+j}{j}
      =\binom{2N}{N}\le(2N)^{\pi(2N)}.
\]
Thus $\pi(2N)\ge N/\log(2N)\ge x$ since $1+2\log x\le x$.
After excluding primes at most eleven we have at least $3h-2$
primes. Trial division up to $2N$ suffices to find them.
The binomial coefficient is used only in the proof. Constructing
each size uses a product of at most three primes of order $O(n^2)$
and the shift $D$, giving the stated bounds.
\end{proof}
\begin{proof}[Proof of \cref{th:reduction}]
Apply \cref{lem:3dm} and then \cref{lem:pairs,lem:triples,lem:two}
as appropriate. The number of items is $6t$, $9t$ or $2\max\{4u,t+2u\}$, so
in all cases $n\le9t$. Equation~\eqref{eq:t} gives
$d=n+1\le189S+1\le190S$. All integers and all lists have polynomial
encoding length and can be constructed in polynomial time.
By \cref{lem:gap}, setting $\eps=1/d$ forces a packing of all items
whenever one exists, for either profit rule.
\end{proof}

\section{Transferring running times}\label{sec:transfer}

The reductions do not require a fixed relation between $v$ and $c$.
We record the dependence on $S=v+c$ also for running times other than
those in \cref{th:bounds}.

\begin{proposition}\label{prop:transfer}
Let $g$ be a positive function on the positive integers that tends to
infinity, is eventually nondecreasing and satisfies $g(2x)=O(g(x))$.
For any one of the six restrictions of \cref{th:reduction}, a deterministic
scheme running in time
\[
  2^{O(g(d))}\abs{I}^{O(1)}
  \quad\text{or}\quad 2^{o(g(d))}\abs{I}^{O(1)}
\]
gives a deterministic 3-SAT algorithm running in time, respectively,
\[
  2^{O(g(S))}\abs{F}^{O(1)}
  \quad\text{or}\quad 2^{o(g(S))}\abs{F}^{O(1)} .
\]
\end{proposition}
\begin{proof}
Run the scheme on the constructed instance and accept exactly when
its packing contains all items. This test is correct by \cref{th:reduction}.
The construction, verification and polynomial factor in the running
time together cost at most a polynomial factor in $\abs{F}$.

Iterating the doubling condition eight times gives
$g(256S)\le K g(S)$ for some constant $K$ and all sufficiently large $S$.
Since $d\le190S$, eventual monotonicity gives $g(d)\le K g(S)$
above the monotonicity threshold. The finitely many smaller values
of $d$ contribute a constant. This proves the first assertion.

For the second, let $h(d)=o(g(d))$ be the exponent. Given $\eta>0$,
choose $d_0$ beyond the threshold such that
$h(d)\le(\eta/K)g(d)$ for $d\ge d_0$. Then $h(d)\le\eta g(S)$
for those $d$ and all sufficiently large $S$. The same holds for
$d<d_0$ once $\eta g(S)$ exceeds the maximum of the finitely many
remaining values of $h$. This estimate is uniform over all formulas
of size parameter $S$.
\end{proof}

\begin{proof}[Proof of \cref{th:bounds}]
Use the first part of \cref{prop:transfer} with $g(x)=x^{1-\delta}$.
For the second part take $g(x)=x/\log^a x$ for $x\ge2$ and $g(1)=1$.
This function tends to infinity, increases for $x>e^a$ and satisfies
$g(2x)\le2g(x)$ for $x\ge2$. The corresponding 3-SAT algorithms
would contradict $\SH$ and $\Hyp_a$, respectively. Taking $a=1$
gives the stated special case.

Finally, fix any $a$ witnessing the existential hypothesis. An exponent
bounded by $d/(\log d)^{b(d)}$ with $b(d)\to\infty$ is eventually at
most $d/\log^{a+1}d$, hence is $o(d/\log^a d)$. The scheme need not
know the witnessing constant.
\end{proof}

\paragraph{Choice of measure.}
For clarity, the power-index formulation of $\SH$ for CNF satisfiability
in the input length~\cite{sh} gives the stated power-saving formulation
and conversely. A 3-CNF can be encoded in $O(S\log(S+2))$ bits after
renaming variables. In the reverse direction, split a clause of length
$w>3$ into
\[
   (\ell_1\lor\ell_2\lor y)
   \quad\text{and}\quad
   (\neg y\lor\ell_3\lor\cdots\lor\ell_w)
\]
with a fresh variable $y$. If both original portions are false the
two clauses force opposite values of $y$. Otherwise one can satisfy
both. Iteration gives a 3-CNF with $S$ linear in the original literal
count after removing unused variables. A polylogarithmic factor in
a power-saving exponent is absorbed by replacing $\delta$ with
$\delta/2$. For the logarithmic hypotheses such a change of measure
would matter, since $(S\log S)/\log(S\log S)=\Theta(S)$.

For $0<a<b$, the relation $S/\log^b S=o(S/\log^a S)$ implies that
$\Hyp_a$ entails $\Hyp_b$. Also $S^{1-\delta}=o(S/\log^a S)$ for every
fixed $\delta>0$ and $a>0$. Thus
\[
   \Hyp_1 \ \Longrightarrow\
   (\exists\,a>0\ \Hyp_a) \ \Longrightarrow\ \SH .
\]
The transfer uses no assertion that these implications are strict.

\paragraph{Polynomial time.}
Even without a quantitative satisfiability hypothesis, an algorithm
polynomial in $\abs{I}$ and $d$ on any of the six families would decide
3-SAT in polynomial time. By NP-completeness of 3-SAT~\cite{gj},
none of these families admits a fully polynomial approximation scheme
unless $\mathrm P=\mathrm{NP}$.

\section{Exact algorithms below the occupancy limits}\label{sec:easy}

The following arguments apply to arbitrary positive profits. We may
discard items that fit nowhere and cap the number of identical bins
at $n$, since each nonempty bin contains an item.

\begin{proposition}\label{prop:easy}
Multiple knapsack is solvable in polynomial time for arbitrary
capacities when each bin holds at most one item, and for identical
capacities when each bin holds at most two items.
\end{proposition}
\begin{proof}
In the first case process the bins by increasing capacity. In each
bin place a most profitable remaining item that fits, if one exists.
Consider an optimum agreeing with the earlier choices. If the chosen
item is used later, move it to the current bin and move its former
occupant, if any, to that later bin. This is feasible because the later
capacity is at least as large. If the chosen item is unused, replacing
the current occupant cannot decrease profit. Induction proves optimality.

In the second case sort the sizes so that $s_1\le\cdots\le s_n$ and
write $C$ for the common capacity. Let $V(i,j,b)$ be the optimum on
the interval $[i,j]$ with $b$ bins. Empty intervals and zero bins give
value zero. A singleton with a bin available gives its profit. For
$i<j$ and $b>0$, take the maximum of
\begin{align*}
 &V(i+1,j,b), \qquad V(i,j-1,b),\\
 &p_j+V(i,j-1,b-1),\\
 &p_i+p_j+V(i+1,j-1,b-1) \qquad\text{if }s_i+s_j\le C .
\end{align*}
Only the case where both endpoints are selected and $j$ has a partner
$k\ne i$ needs justification. Swap $k$ and $i$. The pair $i,j$ fits
since $s_i\le s_k$. If $i$ previously had a partner $h$, then
$s_k+s_h\le s_k+s_j\le C$, so the other bin remains feasible as well.
The swap preserves the selected items. This proves the recurrence,
which uses $O(n^2\min\{m,n\})$ states with constant work per state
after sorting. Recording the choices gives an optimal packing.
\end{proof}

For two bins with integer sizes and capacities, keep the maximum profit attainable
at each pair of loads after considering the first $i$ items. Initially
only $(0,0)$ is reachable. Each new item can be omitted or assigned
to either bin if it fits. This takes $O(n(C_1+1)(C_2+1))$ arithmetic
operations. \Cref{cor:fronttwo} removes the larger capacity from
this bound for unit profits. This explains the role of the
denominators in \cref{lem:two}.
If a polynomially bounded common denominator were available, scaling
by it would make this algorithm polynomial on those instances too.

\section{Tight comparison bounds for one item per bin}\label{sec:compare}

In this section every profit is one. An input key is an item size
or a bin capacity. A comparison reports less than, equal to or greater
than. For a fixed choice of random bits, the indices compared next
and the final list of item--bin pairs depend only on previous outcomes
and the parameters $n,m,\eps$. We assume $n,m\ge1$ throughout.

\subsection{How many permutations can share a packing?}

Let $r=\min\{n,m\}$. Give $r$ active bins capacities
$r^3+1,\ldots,r^3+r$ in increasing order and give $r$ labelled items
a permutation of these sizes. Add surplus bins of capacity one or
surplus items of size $3r^3+3r$, as needed. Place surplus bins first
to keep the capacities sorted. Each active bin holds at most one
item, and the optimum is $r$ on every permutation.

\begin{lemma}\label{lem:leaves}
Put $z=\lfloor\eps r\rfloor$. A fixed output is a feasible
$(1-\eps)$-approximation for at most $(z+1)^{r-z}z!$ permutations.
\end{lemma}
\begin{proof}
If the output ever succeeds, it contains at least $r-z$ active
pairs. Retain exactly $r-z$ of them by a fixed rule and list their
bin ranks in increasing order, $b_1<\cdots<b_{r-z}$. Since only $z$
ranks are missing, $b_j\le z+j$. The item assigned to bin rank $b_j$
must have size rank at most $b_j$. The preceding $j-1$ items already
used distinct ranks in this range. Thus at most $b_j-j+1\le z+1$
ranks remain possible. The $z$ other items can receive the remaining
ranks in at most $z!$ ways.
\end{proof}

Let $T$ be the worst-case expected number of comparisons of an
algorithm succeeding with probability at least $2/3$ on each input.
Choose the permutation uniformly. Truncate the algorithm after
$\lfloor6T\rfloor$ comparisons, declaring failure if it needs more.
By Markov's inequality this costs at most $1/6$ in success probability
(the case $T=0$ is immediate). Some fixed choice of random bits
therefore succeeds on at least $r!/2$ permutations. The resulting
ternary tree has at most $3^{\lfloor6T\rfloor}$ leaves. By
\cref{lem:leaves},
\begin{equation}\label{eq:leaves}
  3^{6T}\ge\frac{r!}{2(z+1)^{r-z}z!}
       =\frac12\prod_{j=z+1}^{r}\frac{j}{z+1}.
\end{equation}
Set $q=\min\{r,1/\eps\}$. If $q\ge8$, then $z+1\le2r/q$, and
each of the largest $\lfloor r/2\rfloor$ factors is at least
$q/4\ge q^{1/3}$. The other factors are at least one. Taking logarithms
gives $\Omega(r\log(1+q))$ comparisons. This includes the case
$\eps r<1$, when the assignment must be exact. For $q<8$ we have
$r<8$ and the claimed term is bounded. Even with sorted capacities,
compare the input with all sizes three and all capacities two to the
one with a single size lowered to two. Their successful outputs are
disjoint. With probability at least $1/3$ the same random bits lead
to success on both inputs, which requires at least one comparison.

\paragraph{The linear term for unsorted lists.}
Start with all sizes equal to three and all capacities equal to two.
If $n\ge m$, change one uniformly chosen size to two. Otherwise
change one uniformly chosen capacity to three. Every modified instance
has optimum one, and any successful output identifies the changed
index. Fix the random bits and follow the path of the original input.
If it uses $t_0$ comparisons, at most $2t_0$ indices on the larger side
occur on this path. All changes to untouched indices give the same
output, which succeeds for at most one such index. Averaging over
the random bits gives
\[
  \tfrac23\max\{n,m\}\le 2\mathbb E[t_0]+1\le2T+1 .
\]
This proves the linear term asymptotically.
Together the two families prove the lower bound in
\cref{th:comparisons}.

\subsection{Grouping only the relevant ranks}

Write $p=\OPT$. In the analysis, list all item sizes as
$x_1\le\cdots\le x_n$ and capacities as $y_1\ge\cdots\ge y_m$.
The $p$ smallest items fit in the $p$ largest bins, by replacing
items and bins in an optimal packing. Matching them in increasing
order on both sides is feasible. Indeed, if a smaller item uses a
larger bin than a larger item, we may exchange their bins. Thus
\begin{equation}\label{eq:rank}
    x_i\le y_{p-i+1}\qquad(1\le i\le p).
\end{equation}
We will use these ranks without sorting either full list.

\paragraph{Estimating the optimum.}
In the increasing order of the combined list of $n+m$ keys, break
ties by placing items before bins and then by index within each kind.
Let $k$ be the number of items among the first $m$ keys. This prefix
contains $m-k$ bins, leaving $k$ bins in the suffix. Each prefix item
fits every suffix bin, so $p\ge k$. No suffix item fits any prefix bin,
by the tie rule. Each matched pair therefore uses a prefix item or
a suffix bin, giving $p\le2k$. If $k=0$ return the empty packing.
Otherwise retain the smallest $\min\{2k,n\}$ items and the largest
$\min\{2k,m\}$ bins. By \eqref{eq:rank} this preserves $p$.

\paragraph{Rounding the groups.}
Set $h=\lfloor\eps k/2\rfloor$ and $b=h+1$. Partition the retained
items in increasing order and the retained capacities in decreasing
order into groups of $b$ consecutive ranks, allowing a shorter final
group. Replace each size by its group maximum and each capacity by
its group minimum. Every packing of the rounded instance is feasible
for the original instance.

Let $\widehat x_i,\widehat y_j$ denote the rounded keys at the
indicated ranks. For $1\le i\le p-2h$ put $j=p-2h-i+1$. Rounding
moves each rank by at most $h$ in the unfavourable direction.
Using \eqref{eq:rank} at index $i+h$ gives
\begin{equation}\label{eq:shift}
   \widehat x_i\le x_{i+h}
   \le y_{p-i-h+1}=y_{j+h}\le\widehat y_j .
\end{equation}
All these ranks are retained. The displayed pairs witness a rounded
optimum of at least $p-2h\ge(1-\eps)p$. Compute an optimum for the
rounded lists by scanning bins in increasing capacity order and
placing the smallest remaining item whenever it fits. This is the
unit-profit case of \cref{prop:easy}. Within each rounded group we
may use any order of the original indices.

\paragraph{Example.}
Take 32 items and 32 bins, both lists containing the integers
$33,\ldots,64$, and let $\eps=1/8$. The first 32 keys of the
combined list include 16 items, so $k=16$, $h=1$ and $b=2$.
The rounded sizes are two copies each of $34,36,\ldots,64$.
The rounded capacities are two copies each of $33,35,\ldots,63$.
The two items rounded to 64 fit nowhere, and the two bins rounded
to 33 take nothing. Matching both copies of each remaining size
to the next larger odd capacity packs 30 items. Here the loss of
$2h$ in \eqref{eq:shift} is attained.

\paragraph{Number of comparisons.}
We use linear-time selection~\cite{bfprt}. For completeness, divide
the keys into groups of five, find their medians and recursively
select the median of these medians as pivot. Breaking ties by index
within each kind gives a total order. At least $3N/10-O(1)$ of $N$
keys lie on each side of the pivot, since half of the full groups
contribute at least three keys each on the appropriate side, up to a
constant for the pivot and an incomplete group. The recursive sizes
are at most $\lceil N/5\rceil$ and $7N/10+O(1)$, with linear work
outside recursion. Their sum is at most $0.95N$ for sufficiently
large $N$, giving a linear bound by induction.

A constant number of selections determines $k$ and the retained
lists. For each retained list, split at the middle group boundary
by selection and recurse on both sides. A final scan finds the
extreme of each group. Each level costs $O(k)$ comparisons and there
are $O(\log(1+k/b))$ levels, because we halve the number of groups
at every split. The final greedy scan is linear. Since
$k/b\le k$ and $k/b\le2/\eps$, the total cost is
\[
  O\!\left(n+m+k\log\bigl(1+\min\{k,1/\eps\}\bigr)\right).
\]
Using $k\le r$ proves the upper bound in \cref{th:comparisons}.

\paragraph{Implication for input processing.}
Even for $m=n$ with capacities already sorted, no comparison bound
of the form $f(d)+Kn$ can hold for all accuracies with an absolute
constant $K$. Choose $d$ large enough that the lower bound per item
exceeds $2K$, then take $n$ sufficiently large compared with $d$ and
$f(d)$. This argument concerns explicit assignments. On the permutation
family the optimal value alone is always $n$, and a word RAM may
use integer keys directly as indices.

\Needspace{17\baselineskip}
\section{Estimating the optimum and finding a packing}\label{sec:values}

The permutation argument depends on what the algorithm returns.
The satisfiability reductions distinguish two intervals of possible
objective values. They give a lower bound even for a two-sided
numerical estimate.

\begin{corollary}\label{cor:value}
All exclusions in \cref{th:bounds} hold for a deterministic algorithm
that returns only a number $V$ satisfying
$(1-\eps)\OPT\le V\le(1+\eps)\OPT$.
\end{corollary}
\begin{proof}
Use the same instances with $\eps=1/(2(n+1))$. By \cref{lem:gap}
and its proof, $2\eps P<p_{\min}$. On a satisfiable formula the
estimate is at least $(1-\eps)P$. Otherwise it is at most
\[
  (1+\eps)(P-p_{\min}) < (1-\eps)P .
\]
Thus comparing the estimate with $(1-\eps)P$ decides satisfiability.
The inverse accuracy has doubled, which changes each exponent in
\cref{prop:transfer} by at most a constant factor.
\end{proof}

\section{The remaining gaps}\label{sec:outlook}

On each of the three classes in \cref{th:bounds} the approximation
scheme takes $2^{O(d)}\abs{I}^{O(1)}$ time, even when the number of
items is arbitrarily large compared with $d$. Under $\Hyp_1$, an
exponent $o(d/\log d)$ is impossible. For two bins the explicit
exponent $d/2+O(\log^2(d+2))$ of \cref{th:colourhalves} leaves open
even a smaller positive leading constant. Closing the logarithmic gap
would require either a faster scheme or a stronger lower bound.
For example, if 3-SAT has no deterministic algorithm running in
$2^{o(S)}\abs{F}^{O(1)}$ time, \cref{prop:transfer} with $g(x)=x$
excludes every $o(d)$ exponent.

For arbitrary capacities and profits, can one attain the same
linear exponent without a restriction on the packing? The proof
of \cref{th:main} uses $O(q\kappa)$ transfer records with $O(\chi)$
bits per record on average. Even constant space per record would
leave a factor of $\kappa$ in the exponent. The comparison bound
gives a separate limitation on the input term. With unsorted keys,
an additive linear term independent of the accuracy requires
operations beyond pairwise comparisons if the output must specify
the assignment.

\appendix

\section{Assigning items of different bands to a common packet}\label{app:dyadic}
Section~\ref{sec:return} leaves us with fractional assignments. First we show how to place a chosen set of whole items. Then we show how to choose that set when an item has several possible destinations. A slot has a key \(v>0\) and mass \(w\), a power of two. Its volume is \(wv\). An item with mass \(u\) and key \(z\) has size \(uz\). It can use the slot only if \(u\le w\) and \(z\le v\). Multiple items may use one slot as long as their total mass does not exceed its mass. These restrictions are sufficient for physical feasibility.

\Needspace{5\baselineskip}
\begin{lemma}[Integral assignment from fractional mass]\label{lem:dyadic}
  Suppose every item mass is a power of two. A fractional distribution of the complete item masses to eligible slots implies a whole-item assignment. Process items in nonincreasing mass order, choosing among eligible slots with free mass one of least key.
\end{lemma}
\begin{proof}
  Maintain a fractional completion for all unplaced items. For the next item of mass \(u\), every eligible slot has residual mass a multiple of \(u\) because its original mass and every earlier integral placement there are multiples of \(u\). Its fractional assignment proves an eligible slot with positive space exists. The least-key such slot \(S\) therefore has at least \(u\) free before the fractional completion is counted.

  Move all fractions of the item into \(S\). To make room, move as much other fractional mass as necessary from \(S\) into the positions just vacated. Each receiving slot had key at least the key of \(S\) and original mass at least \(u\). Every remaining item in \(S\) has key at most the key of \(S\) and mass at most \(u\). Thus all exchanges are legal and the freed mass suffices. This proves the invariant by induction.
\end{proof}
\Needspace{5\baselineskip}
\begin{example}[The divisibility condition]
  Two slots of mass three and three items of mass two, all with the same key, admit fractional coverage. Each slot fits only one whole item. Here mass three is not a multiple of two.
\end{example}

\Needspace{5\baselineskip}
\begin{lemma}[Integral selection across pools]\label{lem:pool}
  Consider a pool of unit slots with possibly different keys. In band \(i\) an item uses mass \(u_i=2^{a-i}\), \(i\ge a\), and earns at most \(2P_a u_i\). All items in the same band use that band's common mass in the pool. Requests made by fractions of candidates respect individual supplies and admit a fractional assignment to the slots. Simultaneously for all pools one may choose candidates integrally, with total profit at least the fractional profit minus the sum of \(4P_a\) over the pools, using the corresponding \(a\) for each pool. Assume every candidate has the same profit in all its permitted uses. Additional destinations with ordinary integral capacities may be included.
\end{lemma}
\begin{proof}
  Use one nonnegative variable per supported choice of candidate, destination and requested key, measured in units of items. Bound the total for each candidate by one and the total for each ordinary destination by its integral capacity. For each pool and each band, order the distinct requested keys from largest to smallest. For every prefix bound the number of items by \(\lceil x\rceil\), where \(x\) is the original fractional \emph{item count} in that prefix.

  The sets of choices for individual candidates form a partition. The ordinary destination sets and the key prefixes form a second laminar family, since different destinations or bands are disjoint and the prefixes within one pool and band are nested. The incidence matrix of the union of two laminar families is totally unimodular by Edmonds' theorem~\cite[Theorem~41.11]{schrijver}. Here is a direct proof of the required integrality. Make a network with one unit-capacity arc from a source to each candidate and one arc for each supported choice from its candidate to its destination. For a pool and band, introduce nodes in decreasing order of key. Send a choice to its key node. The outgoing arc of each node leads to the next node, or to the sink at the end of the chain, with capacity the ceiling for that prefix. An ordinary destination has one arc to the sink of its prescribed capacity. Close the network by a return arc to the source of capacity the number of candidates. Give each choice arc capacity one. Conservation determines all other flows from the choices, so this is an equivalent circulation formulation. If a circulation has a nonintegral arc, the undirected graph of nonintegral arcs has minimum degree at least two on its incident vertices, by conservation. Perturbing around a cycle in both directions contradicts extremality, since all capacities are integral.

  The fractional point is feasible, so a maximum-profit vertex selects whole items without decreasing profit or duplicating a candidate.

  For each pool and each band represented in it, discard one selected item of that band with largest requested key. Every prefix containing a selected item before this deletion contains the discarded item. Its surviving count is at most \(\max(0,\lceil x\rceil-1)\le x\), a bound also valid for an empty prefix. Multiply by \(u_i\) and sum over bands at any fixed key threshold. The surviving mass is at most the original fractional demand in the prefix and hence fits the eligible supply. Lemma~\ref{lem:match} assigns the mass fractionally and Lemma~\ref{lem:dyadic} assigns the whole items. The loss in each pool is at most
  \[
    \sum_{i\ge a}2P_a\,2^{a-i}=4P_a .
  \]
\end{proof}
For direct application to a pool of a hierarchy, use key \(z=s_j/u_i\) or any larger requested key. An item in dyadic band \(i\) earns less than \(2P_i=2P_a u_i\). The estimate replaces a sum depending on the number of bands in the pool by one geometric sum. It presupposes a fractionally feasible pool. Any shortage of packet slots must first be paid for separately.
\section{An explicit enumeration of labels}\label{app:length}
We give an explicit cutoff for the enumeration in Section~\ref{sec:labels}. Abbreviate \(k=\kappa\), \(c=\chi\). We count one label or the description of one bin. Global trial guesses are separate.

\paragraph{Integer fields.}
Use the sign bit and Elias gamma code of Section~\ref{sec:labels}. Its length for \(x\) is \(2+2\lfloor\log(1+|x|)\rfloor\) bits. A family of at most \(s\) such fields with absolute sum at most \(V\) costs at most
\[
  \mathcal B(s,V)=s\big(2+2\log(1+V/s)\big)
\]
by concavity. This expression increases with both arguments, so one may use positive real upper bounds even for an empty family. Each record takes at most four fields. They give a location difference or a threshold and rank difference, and a count or grid difference. Decode the subsequences in the orders specified in Section~\ref{sec:labels}. For a source or terminal, store the list of location codes by furnishing bridge and store the amounts in the sorted union order. Combine equal keys before writing the record.

Use fixed-length headers for the numbers of records in the prescribed lists and sublists, including those of length zero. There are fewer than \(2^{45}L\) headers since there are at most \(L+1\) nonlow bands, at most \(A\) sources, fewer than \(2A\) bridges, and only the source and terminal descriptions need all pairs with bridges. Here \(A=64H\) and \(H+2\le64\sqrt L\). This allowance includes the reservation fields. Use \(1000L\) bits per header and reject any integer field taking more than \(1000L\) bits. This is sufficient since the numbers of coordinates are at most \(100(qM)^6\), every physical raw count is at most \(2qM^2\), inverse tolerances on nonexact coordinates are at most \(10^6(H+2)^3 2^{2L+2}\) at nonempty nodes, and transfer amounts are encoded only after removing \(a/M\) and dividing by the specified mesh. No candidate size or LP coefficient is part of these headers.

\paragraph{Bounds for the fields.}
The following estimates are deliberately loose. In the last row \(j=|g-\ell|\) and one row is used for each nonexceptional starting scale with early or finished lists. The exceptional regular scale is counted separately.
\begin{center}\small
  \begin{tabular}{@{}lll@{}}
    \toprule
    Part                                & Number of fields \(s\)   & Absolute sum \(V\)   \\\midrule
    Active physical and terminal        & \(2^{46}qc\)             & \(2^{140}q\,2^{8k}\) \\
    Internal transfers with common keys & \(2^{80}qk\)             & \(2^{100}q k^6\)     \\
    Early and finished at one scale     & \(2^{85}q k^3 2^{-j/8}\) & \(2^{140}q\,2^{8k}\) \\
    \bottomrule
  \end{tabular}
\end{center}
For the first row, fewer than 512 blocks or sources can be active, by the ranges of Step 1 of Lemma~\ref{lem:physcode}, using \(u=64c\) and \(c\le k\). For parents at a level of minimum length \(v\), the interval bound gives at most \(5+144c/v\) starts. There are at most \(c\) levels and \(\sum 1/v\le4\) by \(\lfloor x\rfloor\ge x/2\) for \(x\ge1\). Thus \(4096c\) lists or groups of at most \(2q\) positions per block suffice, including the clipped starts. Including all active token intervals, the high and late lists, and the at most 14 terminal lists preserves the first field bound. For a single bin one token identifier suffices.

For locations within any contributing tree there are at most \(64\cdot 2^k\) blocks or indices and at most twice as many bridges. Each rank sequence has variation at most \(4q\max(k^3,2k+1)\) except the late list with bound \(8q\). Each threshold sequence costs at most \(q\) in differences. Even counting all pairs gives less than \(2^{50}q\,2^{6k}\) in location differences, also for the trees touching an individual starting scale. For active coordinates of positive tolerance the grid magnitudes are at most eight times variation divided by tolerance. By Lemma~\ref{lem:order} the variation is at most \(2D_c/2^\ell\), where \(D_c=10^7qJ\) and \(J\le 2^k\). The reciprocal tolerance is \(100J2^\ell\). Together with the terminal amounts of Lemma~\ref{lem:virtcode} these estimates give the first bound on \(V\).

For the second row, \(D_0\le 2k\), \(p_0\le3k/c\) and the branching bound is at most \(2k\). There are at most \(2qk\) common keys, at most \(2qk\) bridge records and at most \((6k/c)2^{60}qc\) vertical records. The total index variation on each list is at most \(2qk\) and the total amount in grid units at most \(16k^2q(6k+1)\). Include the threshold and rank variations from Lemma~\ref{lem:virtcode}. For the last row use \(Q_1\le10^6qk\) and \(C_0=2^{36}\) in the variation and raw count bounds. These give at most \(2^{85}qk^3 2^{-j/8}\) fields, and the same bound on the sum of magnitudes before including their locations. If regular lists occur, at the exceptional scale multiply this field bound by \(L\) and use \(j\ge59H\). Even \(1000L\) bits per field then cost at most \(2^{110}q\) since \(T\ge 2^{24}L^{16}\).

\paragraph{Stopping rule.}
Add the header bound, the exceptional bound and \(\mathcal B(s,V)\) from the first two rows. Add twice the sum from the third row over \(64c\le j\le L+1\). The last sum is \(O(qk)\), since the logarithmic factor is at most \(200+8k+j\), and \(k^3 2^{-64c/8}\le k^{-5}\). All these upper bounds can be rounded upwards using integer powers of two. For instance round \(2^{-j/8}\) up to \(2^{-\lfloor j/8\rfloor}\) and use the binary length of \(1+\lceil V/s\rceil\) for its logarithm. Enumerate bit strings through this total length and reject strings that fail to decode. This gives the claimed \(O(qkc+L^2)\) length bound with a computable cutoff.

\section{An exact count algorithm and a direct approximation scheme}\label{app:bounded}

We give algorithms for both capacity models that need only counts,
size and profit sums, and comparisons of ratios. After the initial
tests of Section~\ref{sec:selection} we may assume $1\le m\le n$.
The common capacity can be repeated $\min\{m,n\}$ times as in
Section~\ref{sec:model}. Throughout this appendix order the retained
bins by \emph{increasing} capacity, keeping their original indices.

\subsection{A linear-time test for small items}\label{sub:tiny}
For arbitrary capacities and polynomially bounded integer data,
let $X=\sum_j C_j$ after the preliminary reductions.
If $\max_i s_i\le X/(dm)$, a $(1-\eps)$-approximation takes
$O(n_{\mathrm{in}})$ time. Sort by decreasing density as in
\cref{sec:time}. Process the items in that order, moving to the
next bin whenever the current item does not fit. If an item remains
when the bins end, every unused gap is less than $X/(dm)$, so the
packed prefix has volume at least $(1-1/d)X$. Its average density
is at least the average density of the best fractional prefix of
volume $X$, padding with zero profit if the items run out. The latter bounds the optimum from above in profit.
If all items fit, the packing is optimal. In the equal-capacity
case the size condition is simply $\max_i s_i\le C/d$.

\subsection{An exact algorithm for prescribed sizes}\label{sub:exactcounts}
Group the items by size. Let $s_j$ be the size in class $j$,
$n_j$ its multiplicity and $r$ the number of classes. Define
\[
  \Delta=\prod_{j=1}^r(n_j+1)\le 2^n .
\]
\begin{proposition}\label{prop:exactcounts}
A maximum-profit packing can be found in
$\Delta\,|I|^{O(1)}$ bit operations. The same bound holds if specified
classes must be taken in full, with infeasibility allowed as an output.
For polynomially bounded integer inputs this algorithm needs only
polynomially bounded numerical values.
\end{proposition}
\begin{proof}
For each class $j$ find the first bin $t_j$ that can take a single
item of this size. Use $m+1$ if none exists. Read an ordered list of
items from left to right. Keep the current bin $b$ and its load $v$,
starting at $(1,0)$. For class $j$ apply the transition
\[
 D_j(b,v)=
 \begin{cases}
 (b,v+s_j),&v+s_j\le C_b,\\
 (\max\{b+1,t_j\},s_j),&v+s_j>C_b .
 \end{cases}
\]
A bin index above $m$ means failure, denoted by $\infty$.
Set $D_j(\infty)=\infty$.

Each transition is monotone in lexicographic order, with failure last.
For equal bin indices a smaller load can only help. For $b<b'$,
an item fitting in bin $b$ leaves us strictly earlier. If a move is
necessary and $t_j>b'$, both states must move to $t_j$. Otherwise the
earlier state advances at most to $b'$, with load $s_j$ if it reaches
$b'$. This also proves monotonicity when the later transition fails.

For a vector $x$ with $0\le x_j\le n_j$ store the least final pair
$D(x)$ attained over all orders of these multiplicities. With $e_j$
the $j$th unit vector, monotonicity gives the recurrence
\[
 D(0)=(1,0),\qquad
 D(x)=\min_{j:\,x_j>0} D_j\bigl(D(x-e_j)\bigr).
\]
The recurrence is exact for packing. Every finite pair describes a
packing. Conversely, order a feasible packing by its bin indices, with
any order within a bin. Inductively the transition rule ends each
prefix no later in lexicographic order than the given packing.
Indeed, applied to the preceding pair of that packing, it either
uses the current bin or opens the earliest possible later bin. Any
later bin used by the given packing is at least as late, and opening
the same one gives the same load. Monotonicity carries this comparison
to the pair reached by the rule.

Sort each class by decreasing profit and take prefix sums. The best
profit for a feasible vector is the sum of its class prefix profits,
since exchanges within a class preserve loads. Maximise over the
finite states, requiring $x_j=n_j$ for mandatory classes. A minimising
predecessor at each step recovers an order. Replaying it assigns the
chosen items to bins.

For clarity, the potentially exponential state count is never used
as an integer address. Store vectors of a fixed total count in
lexicographic order on a work tape. For coordinate $j$, the map
$x\mapsto x+e_j$ on the eligible records preserves that order.
Generate one sorted stream of proposed pairs per coordinate and merge
these streams by vector, retaining the best proposal. One can perform
the merges successively with a constant number of tapes and at most
a polynomial number of passes. Keep the layers for reconstruction,
using at most $n$ further scans. Thus the number of operations is
$\Delta$ times a polynomial, including the cost of the vector fields.
Each field is a class or bin index, a count, a load, a profit sum or
a predecessor coordinate. For integer inputs the largest sums are
at most $n$ times the largest input value. With rational inputs
sums of at most $n$ terms and comparisons of these sums have polynomial
bit cost by \cref{sub:smallsums}. For the additive claim in
\cref{th:small}, discard excess bins by linear selection first.
Since $\Delta\ge n+1$ for the original multiplicities, all polynomial
work in the remaining record count is absorbed by $\Delta^{O(1)}$.
The input word length adds only polynomial factors in
$\log(n_{\mathrm{in}}+2)$, which are absorbed by the same term and
the input scans using $uv\le u^2+v^2$.
\end{proof}

\subsection{Grouping the selected items}
Write
\[
  Y=\min\{m,\lceil n/d\rceil\},\qquad
  D_*=d(1+\log Y)^2 .
\]
\begin{proposition}\label{prop:directcounts}
In both capacity models the bounds of \cref{th:main} hold with
$D_*$ in place of $G(d,m)$. For polynomially bounded integer inputs
the numerical values used in this scheme are polynomially bounded
in the input record count.
\end{proposition}
\begin{proof}
If $d>n$, apply \cref{prop:exactcounts} directly. In this case
$\Delta\le 2^n$ and the work on the retained instance is absorbed
by the parameter term and the input scans as detailed below.
Otherwise use $q=5d$, the guesses of \eqref{eq:tightguess} in
Section~\ref{sec:selection} and the threshold $\tau'=B/(qY)$.
Call items of profit at least $\tau'$ large and the others small.
We use fresh band indices in this proof. Set $P_i=2^i\tau'$ for
$i\ge0$ with $P_i\le B$.

\emph{Choosing large items.}
In $[P_i,2P_i)$ round profits down to multiples of $P_i/q$.
Guess the number chosen at each of the $q$ levels and take the
smallest items at each level, breaking ties by index. Reject
shortages. For the band totals $z_i$ require
\[
  z_i\le \lfloor qY2^{-i}\rfloor,\qquad
  \sum_i z_i P_i\le B .
\]
These tests hold for the counts of an optimum. At those counts the
new items fit in the original places by sorted replacement, and the
loss from profit rounding is at most $B/q$.

For $u_i=\lfloor qY2^{-i}\rfloor$, the number of level vectors of
sum at most $u_i$ is $\binom{q+u_i}{q}$, by adding a slack part.
For $i\le\log Y$ its logarithm is at most
$q\log(e(1+Y2^{-i}))$. These terms sum to $O(q(1+\log Y)^2)$.
For $i>\log Y$ use instead
\[
 \log\binom{q+u_i}{u_i}
 \le qY2^{-i}\log\bigl(e(1+2^i/Y)\bigr).
\]
This follows from the monotonicity used in Section~\ref{sub:initial}
and also holds for $u_i=0$. The tail sums to $O(q)$ by geometric
decay. Enumerating parts successively uses only the individual counts.

\emph{Grouping sizes.}
In each guessed band order the selected items by decreasing size and
put $b_i=\max\{1,\lfloor z_i/q\rfloor\}$. For $b_i=1$ keep the items
unchanged. Otherwise discard the first $b_i$ items, then round the
sizes in each subsequent batch of $b_i$ up to the batch maximum,
allowing a shorter final batch. Each survivor of rank $j$ fits the
old place of rank $j-b_i$. Thus the optimum's trial has a feasible
rounded packing consuming at most its original large-item volume.
The deletion costs at most $2\sum_i z_iP_i/q\le2B/q$.
Make every retained batch a mandatory class in
\cref{prop:exactcounts}. We may keep classes of equal size separate.

There are at most $2q+1$ batches per band. Indeed, when $z_i\ge q$
we have $b_i\ge z_i/(2q)$, and for $z_i<q$ the assertion is immediate.
For $i\le\log Y$ the batch multiplicity is at most $Y2^{-i}$.
For $i>\log Y$ the total item count is at most $2q$. Consequently
the logarithm of the product of the class multiplicities plus one
per class is bounded by
\[
 (2q+1)\sum_{0\le i\le\log Y}\log(1+Y2^{-i})+2q
   =O(q(1+\log Y)^2).
\]

\emph{Completing with small items when $Y=m$.}
Test the mandatory classes for feasibility. Their total rounded volume
determines the free space summed over the bins, independently of
the particular assignment. Add to the retained rounded profit the
value of the divisible prefix of the small items in decreasing density
order up to that free space or until exhaustion. For the optimum's
trial this prefix earns at least the original small-item profit,
by the volume comparison and fractional optimality. For the best
score, lay out the prefix consecutively in the free intervals and
erase the items cut at bin boundaries or at the final endpoint.
At most $m$ distinct items are erased, costing at most $m\tau'=B/q$.

\emph{Completing with small items when $Y<m$.}
Here $n\le dY$. Order all small items by increasing size and round
each consecutive group of $Y$ up to its largest size, allowing a
shorter last group. Treat these groups as optional classes with their
original profits. They add at most
$\lceil n/Y\rceil\log(1+Y)\le d\log(1+Y)$ to $\log\Delta$.
To see that the optimum's trial still suffices, order its chosen
small items by their positions in this list. Delete the last $Y$
of them, or all if fewer. The rounded size of the $j$th survivor is
at most the old size of the $(j+Y)$th chosen small item, since these
positions are at least $Y$ apart in the full order. Put the survivor
in that item's old place. The loss is at most $Y\tau'=B/q$.
The exact count algorithm can only improve the optional profit.

In either case take the best trial and restore original sizes and
profits. The total loss is at most $4B/q\le\varepsilon\OPT$.

\emph{Time and numerical values.}
The integer scans of Section~\ref{sec:time} supply the sorted lists.
For a large profit level only its first $u_i$ items are needed.
Since $\sum_i u_i\le2qY$, all such lists together retain at most
$2q^2Y$ items. For $Y=m$ use prefix sums and binary search to price
each divisible completion, expanding the winning prefix only once.
For $Y<m$ both the original item count and the retained bin count
are at most $dY$. Thus the product of the numbers of trials and
states, including polynomial factors in $q,Y$, is $2^{O(D_*)}$.
Polynomial factors in $\log(n_{\mathrm{in}}+2)$ are absorbed using
$ab\le a^2+b^2$ with $a=2^{O(D_*)}$ and
$b=\operatorname{poly}(\log(n_{\mathrm{in}}+2))$. For $d>n$
the same reasoning applies to the exact algorithm on at most $n$
retained bins and $n$ items after the input scans.

In the integer case $q\le5n$ whenever we use the approximation
algorithm. The numerator and denominator of $B$ are polynomially
bounded. The band factors satisfy $2^i\le qY$, all rounded profits
have a common denominator dividing $q^2Y$ times the denominator
of $B$, and a divisible prefix adds at most one fractional item.
The density and score comparisons therefore use products of a
constant number of polynomially bounded integers. Enumerate count
vectors directly without computing binomial coefficients, $\Delta$
or the number of trials. The ordered streams of
\cref{prop:exactcounts} suffice for every trial. This proves the
integer guarantee. For rational inputs the corresponding operations
take polynomial bit cost in $|I|$ in addition to the parameter factor.
\end{proof}

\section{Algorithms for few bins}\label{app:few}

We give four alternatives for small $m$. The first two split the
items into two disjoint lists and combine partial packings. A third method
uses the integrality of sizes to eliminate one capacity from a dynamic
program. The fourth enumerates a short list of candidates for all
bins except the largest. All apply to equal and unequal capacities.

\subsection{Combining two lists}\label{sub:halfexact}

\begin{lemma}\label{lem:streamjoin}
Let two lists contain a total of $N$ records, each with $b$ ordered
coordinates, a weight and a witness. For fixed $b$, one can find a
maximum-weight pair $(x,y)$, one record from each list, satisfying
$x_j\le y_j$ for every $j$, or report that none exists. The weight
of a pair is the sum of its weights. If copying a record and comparing
coordinates, weights and pair weights cost at most $P$ steps, the work
on sequential tapes is
\[
  O_b\bigl(N(P+1)(1+\log(N+1))^{b+2}\bigr).
\]
The algorithm need not store the list length or a numerical
address for any record.
\end{lemma}
\begin{proof}
Sort the joint list separately in each coordinate, placing first-list
records before second-list records at ties. In each sorted order
build a binary tree by pairing consecutive runs, starting with
singletons. Give a remaining unpaired run a unary parent. Write the
left or right turn at each merge on every record of the run,
using a left turn for a unary parent. Reading
the turns backwards gives the path from the root, of length at most
$\lceil\log N\rceil$ for $N\ge2$. These paths are lists of symbols.
Carry the paths already computed through each new sort. Empty lists
are handled immediately.

For one coordinate a first-list record precedes a second-list record
precisely when their paths first separate to the left and right,
respectively. Emit for each record the path prefixes immediately
before each such turn, using left turns for the first list and right
turns for the second. Form the Cartesian product of these choices
over the $b$ orders. A pair meets all inequalities exactly when the
records emit a common tuple of prefixes. Sort copies by this tuple.
In each group keep a heaviest representative of each list, with its
witness, and compare the resulting pairs.

There are $O_b(N(1+\log(N+1))^b)$ copies. The sorts use successive
merges of adjacent runs with end markers, distributing alternate
runs to two tapes on each pass. Each pass is linear in the number
of records times $O_b(P+1+\log(N+1))$, including the path fields.
The same accounting covers building the paths and making the copies.
\end{proof}

\begin{proposition}[Exact packing for few bins]\label{prop:halfexact}
For each fixed $m\ge1$, with size multiplicities $n_i$ as in
\cref{th:small}, an exact algorithm takes
\[
  |I|^{O_m(1)}\left(\prod_i\binom{n_i+m}{m}\right)^{1/2}
  \le |I|^{O_m(1)}(m+1)^{n/2}
\]
bit operations. For unit profits the bound improves to
$|I|^{O_m(1)}m^{n/2}$. These bounds allow rational data.
\end{proposition}
\begin{proof}
In a size class $i$, specify the number of items sent to each bin,
leaving the rest unused. There are $T_i=\binom{n_i+m}{m}$ choices,
at most $(m+1)^{n_i}$ by labelling the items individually. For a fixed
total number used, take a prefix in decreasing order of profit and
distribute it in bin order. This maximises profit without changing
any load.

Start with two lists, each containing an empty assignment. Give the
next class to the shorter list, replacing each of its records by its
$T_i$ extensions. Compare list lengths by scanning in parallel until
one ends, and postpone all feasibility tests. Inductively the ratio
of the larger length to the smaller never exceeds $\max_i T_i$,
which is polynomial in $n$ for fixed $m$. Their product is
$\prod_i T_i$, so even the longer list satisfies the stated bound
up to a polynomial factor. Apply \cref{lem:streamjoin} with loads in
the first list and capacities minus loads in the second, using the
actual profits as weights. The witnesses combine without conflicts
because the classes are disjoint.

For unit profits, feasibility of packing $k$ items is equivalent to
feasibility of the $k$ smallest. Replacing a larger item by a missing
smaller one proves this assertion. Split this prefix as evenly as
possible, assign each item of each half to one of the $m$ bins and
use the same test. Binary search for the largest feasible $k$.
All the sums can be compared by \cref{lem:sign}, and the products of
list lengths occur only in the analysis.
\end{proof}

For two bins the unrestricted bound is at most
$3^{n/2}|I|^{O(1)}$. The exponential factor improves by
$\prod_i\sqrt{2(n_i+1)/(n_i+2)}$ relative to $\Delta$ in
\cref{prop:exactcounts}, before polynomial factors.

\subsection{An explicit exponential bound for a few bins}\label{sub:colourhalves}

When $m$ is small, we can avoid enumerating both a profit histogram
and a packing of the selected items. We separate two decisions.
A colouring specifies a bin or a group of bins for each item
\emph{if it is selected}. A one-dimensional dynamic program then
chooses a subset for each colour. We split the candidate list at a
guessed cut and colour the two sides independently. For fixed $m$ the cost of matching the two lists grows nearly
linearly in their lengths.

\begin{theorem}[A fixed number of bins]\label{th:colourhalves}
For every fixed $m\ge2$ put
\[
  A_m=\prod_{j=1}^{m-1}\frac{m}{j^{j/m}},\qquad
  F_m(d)=A_m^{d/2}\,2^{O_m(\log^2(d+2))}.
\]
For arbitrary capacities a deterministic $(1-\eps)$-approximation
takes $O(n_{\mathrm{in}})+F_m(d)$ time on polynomially bounded
integer inputs and $F_m(d)\abs{I}^{O_m(1)}$ bit operations on rational
inputs. In particular the two-bin parameter term is
$2^{d/2+O(\log^2(d+2))}$. For one bin the parameter term can be
replaced by $d^{O(1)}$. The numerical bounds of \cref{th:main} hold.
\end{theorem}

\paragraph{Families of colourings.}
We need colourings of a polynomial-size universe that realise every
assignment on a small unknown subset. The following construction
includes the generation time and avoids numerical counters for
exponentially long lists.

\begin{lemma}[Colouring a prescribed subset]\label{lem:blockcolour}
Fix $2\le g\le m$ and put $r=m-g+1$. Let $U,z,y$ be nonnegative
integers polynomially bounded in $d+2$. There is a family of maps
from $\{1,\ldots,U\}$ to $\{1,\ldots,g\}$ realising every partial
map which prescribes at most $z$ positions with colours below $g$
and at most $y$ with colour $g$. The family can be listed in
\[
  m^z(m/r)^y\,2^{O_m(\log^2(d+2))}
\]
word and sequential tape operations using only integers polynomially
bounded in $d+2$.
\end{lemma}
\begin{proof}
Put $k=z+y$. For $k=0$ or $U=0$ one map suffices. Otherwise put
\[
 L_0=\lceil\log(2+mU+k)\rceil,\qquad
 t=\max\{1,\lfloor k/(16mL_0)\rfloor\}.
\]
First construct a family for each pair of bounds $z',y'$ with
$z'+y'\le t$. There are at most $(1+mU)^t\le 2^{tL_0}$
requirements, by listing prescribed positions with their colours
in increasing position order and padding with blanks. Give each
position an independent colour, with probability $1/m$ for each
colour below $g$ and $r/m$ for $g$. Every requirement is met with
probability at least $p=m^{-z'}(r/m)^{y'}$.

Repeatedly choose a map satisfying at least a $p$ fraction of the
remaining requirements and remove those satisfied. At most
$1+(1+tL_0)/p$ maps suffice, since $(1-p)^j\le\exp(-jp)$.
To make the choice deterministic, fix positions in order, always
maximising the conditional expected number satisfied. The weighted
average over the choices is the previous expectation. A compatible
requirement with $s$ prescribed positions still unassigned, of
which $u$ require colour $g$, contributes $r^u/m^s$. After a
common scaling by $m^t$ its contribution is $r^u m^{t-s}$.
Emit this many marks by generating words with $u$ letters from
$r$ symbols followed by $t-s$ letters from $m$ symbols. Compare
two streams by advancing them together until one ends. The words
are lists of symbols. Neither the scaling factor nor the stream
length is stored.

A pass over the requirements and marks costs at most
$2^{tL_0}m^t\operatorname{poly}_m(d+2)$ operations. Since
$1/p\le m^t$, constructing all these small families costs at most
\[
 2^{3tL_0}\operatorname{poly}_m(d+2)
 \le 2^{3k/(16m)}\operatorname{poly}_m(d+2).
\]
Here $tL_0\le k/(16m)+L_0$ and $L_0=O_m(\log(d+2))$.
This cost is absorbed since
$m^z(m/r)^y\ge(m/(m-1))^k\ge2^{k/m}$.

Finally try every cut into $l=\lceil k/t\rceil$ consecutive
intervals, allowing empty intervals. Guess bounds $z_j,y_j$
per interval with $z_j+y_j\le t$, $\sum_j z_j\le z$ and
$\sum_j y_j\le y$. Use one of the corresponding maps on each
interval, independently. Any partial map can be split after
successive groups of $t$ prescribed positions, with its actual
counts as bounds. Thus it occurs in the family. For fixed cuts
and counts the factors $1/p$ multiply to at most $m^z(m/r)^y$.
All other factors, including cuts and guesses, are bounded by
$(d+2)^{O_m(l)}=2^{O_m(\log^2(d+2))}$. To generate the product
sequentially, extend partial tuples in successive passes, scanning
the next family once per tuple and rewinding it. Every partial
tuple has an extension and its fields have polynomial length.
\end{proof}

\begin{proof}[Proof of \cref{th:colourhalves}]
Handle empty instances and discard infeasible items as before.
Suppose first $m\ge2$. If $d>2n$, use \cref{prop:halfexact}.
Indeed $(m+1)^{\lceil n/2\rceil}\le m^{n+1}
\le m A_m^{d/2}$ since $A_m\ge m$, and polynomial factors in $n$ are absorbed by the
stated parameter term. In the rest of the proof $d\le2n$.

\paragraph{One reduction for all guesses.}
Take the initial bound $\OPT\le B_0\le4\OPT$ of
\cref{sec:selection}. Use
\[
   R=64m^2d^2,\qquad \lambda=B_0/R,\qquad \eta=B_0/R^2 .
\]
Call an item tiny if its profit is less than $\lambda$.
For every other item put $w_i=\lfloor p_i/\eta\rfloor$ and
credit profit $\eta w_i$. Each $w_i$ lies between $R$ and $R^2$.
An optimum uses at most $R$ nontiny items. Retain the $R$ smallest
items at each score $w_i$, or all if fewer. Replacing the optimum's
items by the smallest at each score preserves feasibility and loses
at most $R\eta=\lambda$ in credited profit. This leaves at most
$R^3$ candidates.

For the tiny items store the least fractional volume $v_j$ attaining
each profit $j\lambda$, $0\le j\le R$, omitting unattainable targets.
These volumes are obtained in one scan of the decreasing density
order, splitting only the last item of each prefix. Rounding the
optimum's tiny profit down to this grid loses at most $\lambda$.
In particular its tiny volume suffices for the corresponding prefix.

\paragraph{Bin groups and their costs.}
Try every ordering of the bins. At level $g=1,\ldots,m$ use
\[
  \mathcal P_g=\big\{\{1\},\ldots,\{g-1\},\{g,\ldots,m\}\big\},
  \qquad r_g=m-g+1 .
\]
Thus level one has just one group and level $m$ specifies individual
bins. An item at level $g$ needs only the colour of its group.
Choosing a uniform bin gives probability $1/m$ for each of the
first $g-1$ colours and $r_g/m$ for the last. We exploit the
greater probability of the last colour.

Use the integer costs
\[
 a_r=\sum_{i=rd}^{md-1}\left\lceil\frac{d^2}{i}\right\rceil,\qquad
 b_g=(g-1)a_1+r_g a_{r_g},\qquad B_*=\sum_{g=2}^m b_g .
\]
The left sum for the integral of $d^2/x$ on $[rd,md]$ exceeds the
integral by at most $d$. Rounding adds at most $md$. Thus
$d^2\ln(m/r)\le a_r\le d^2\ln(m/r)+O_m(d)$. Consequently
\[
 \frac{B_*}{md^2}
   =\sum_{g=2}^m\left(\ln m-\frac{r_g}m\ln r_g\right)
       +O_m(1/d)=\ln A_m+O_m(1/d).
\]
Each term of $A_m$ is at least one, and its first term is $m$.
The algorithm uses only the integer costs, so neither $A_m$ nor
the powers in the running time need to be evaluated.
The $b_g$ increase strictly from $b_1=0$, since passing from
$r=r_g$ to $r-1$ increases $b_g$ by
$a_1-a_r+(r-1)(a_{r-1}-a_r)>0$.

\paragraph{Thresholds and the cut.}
Try $V=hB_0/(4d)$ for $h=d,\ldots,4d$. One guess satisfies
$V\le\OPT<V+B_0/(4d)\le(1+1/d)V$. Use
\[
   \tau_g=\frac{V b_g}{(d+1)B_*}\quad(1\le g\le m),\qquad
   \tau_{m+1}=+\infty .
\]
Place a candidate in level $g$ when $\tau_g\le\eta w_i<\tau_{g+1}$.
The tiny items belong to level one, since $b_2\ge a_1$ and
$B_*\le m^2a_1$ imply $\lambda<\tau_2$.

Charge a selected level-$g$ candidate $a_1$ for any of the first
$g-1$ colours and $a_{r_g}$ for the last. In a uniformly random
bin ordering the expected charge for its comparison bin is $b_g/m$.
For the indicated $V$, some ordering makes the total charge of the
comparison packing at most
\[
  \frac1m\sum_{i\text{ selected}} b_{g(i)}
  \le \frac{(d+1)B_*\OPT}{mV}\le\frac{(d+3)B_*}{m},
\]
where $g(i)$ is the level of candidate $i$. Here the credited
profits of the comparison packing sum to at most $\OPT$.

Try every cut of the candidates at levels $2,\ldots,m$ in index
order into two segments. Some cut has prefix charge nearest half
the total comparison charge, with error at most $a_1/2$, since
every increment is at most $a_1$. On each side guess counts $z_g$
and $y_g$ from $0$ to $R$ for the first $g-1$ colours together and
the last colour, respectively, subject to
\[
   2m\sum_{g=2}^m(z_g a_1+y_g a_{r_g})\le (d+3)B_*+ma_1 .
\]
These guesses include the two sides of the comparison packing.

\paragraph{Constructing the lists.}
On each side enumerate the product of the families in
\cref{lem:blockcolour} over all levels $g\ge2$, using the candidates
of that level on that side as the universe, and $z_g,y_g$ as the
bounds. A colour prescribes a group in $\mathcal P_g$ for an item
if selected. The guesses need only bound the prescriptions for
the comparison packing. The algorithm may select any number of
items from the resulting colour classes.

For a fixed choice of maps, process each level and colour separately.
For scores $0,\ldots,R^2$ compute the minimum size of a subset of
that class with the given score, keeping a witnessing subset.
Start with size zero at score zero and infinity elsewhere. For each
item $i$ take the lesser of the previous entry and the previous
entry at the score reduced by $w_i$ with $s_i$ added to that entry.
Ignore invalid indices. This considers precisely omission and inclusion. The score
cap suffices since the comparison packing earns at most $B_0$.
Do the same once for all level-one candidates, writing $u_w$ for
the minimum size at score $w$.

For each side and vector of attainable class scores, list the
resulting subsets over all maps, with their loads. The subsets in
a record are disjoint. For the comparison scores some map on each
side gives every selected item the group containing its actual bin.
The lists therefore include records with no larger load in any
class than in the comparison packing.

\paragraph{Joining and filling.}
Write $A_0=\{1,\ldots,m\}$ and
$\mathcal A=\bigcup_g\mathcal P_g$. For a side record let $L_A$
be the sum of its loads assigned to groups contained in $A$,
including $A$ itself. For every pair of side score vectors $x,x'$,
attainable $w$ and available tiny target $j$, test whether two
records satisfy
\[
   L_A+L'_A\le D_A:=\sum_{i\in A} C_i
         -\mathbf 1_{\{A=A_0\}}(u_w+v_j)
    \qquad(A\in\mathcal A).
\]
Apply \cref{lem:streamjoin} to $(L_A)_A$ and $(D_A-L'_A)_A$ in
$2m-1$ dimensions. The comparison records pass these tests with
the rounded tiny target, since every item charged to $A$ was
packed there before the replacements.

First pack all loads assigned to singletons, keeping their
items whole. Next, for
$g=m-1,\ldots,1$, lay the load assigned to the suffix $\{g,\ldots,m\}$
consecutively in its remaining space in increasing bin order,
using the level-one subset and then the tiny prefix at the last
step. At each step the space already used in that suffix is exactly
the load assigned to strictly contained groups. The corresponding
inequality therefore provides enough room. Reserve every piece
until the layout is complete.

Erase each item split across bins. Charge it to the first bin $i$
in which it occupies positive space. The split exhausts this bin,
so all such charges are distinct and $i<m$. A split item belongs
to a suffix starting at some $g\le i$, hence costs at most
$\tau_{g+1}\le\tau_{i+1}$ in credited profit. This argument also
covers empty intervening bins. The total cost is at most
$\sum_{i=1}^{m-1}\tau_{i+1}=V/(d+1)$. Removing a final partial
tiny item costs at most another $\lambda$.

Over all successful tests and guesses maximise the certified profit
\[
   \eta\left(\sum_a x_a+\sum_a x'_a+w\right)+j\lambda
                 -\frac{V}{d+1}-\lambda ,
\]
where the sums range over the side classes. Expand just the winning
witness. Its actual profit is at least this certificate. For the
comparison guess the shortfall from $\OPT$ is at most
\[
    3\lambda+\frac{V}{d+1}
    \le \frac{12\OPT}{64m^2d^2}+\frac{\OPT}{d+1}
    \le\frac{\OPT}{d}.
\]
Here the three $\lambda$ terms pay for candidate rounding, the
tiny target and removal of the final partial item.

\paragraph{Cost and arithmetic.}
The number of cuts, guesses, score vectors and table entries per
map is polynomial in $d$ for fixed $m$. For a fixed guess,
\[
 \sum_{g=2}^m \big(z_g\ln m+y_g\ln(m/r_g)\big)
 \le \frac{(d+3)B_*+ma_1}{2md^2}
 =\frac d2\ln A_m+O_m(1).
\]
Thus the products of map families on either side take at most
$A_m^{d/2}2^{O_m(\log^2(d+2))}$ operations, using the sequential
product construction of \cref{lem:blockcolour}. The join adds
only polynomial factors in the record length and the logarithm
of the list length. The lists can be batched by score vector
using a sort or regenerated for each of the polynomially many
vectors. In particular no full list is scanned once per record
of the other list. For integer inputs the radix scans of
\cref{sec:time} order the tiny items and the nontiny score classes.
Each tiny prefix uses at most one partial item, introducing a
single individual denominator. Only the winning prefix need be
expanded. Thus the original lists take linear time, with all
other work bounded by $F_m(d)$ and all scalars polynomially bounded.
For rational data use \cref{sub:smallsums} for exact comparisons.
The volume of a partial tiny item is a target minus a sum of profits,
multiplied by one size-to-profit ratio. Each record uses only
polynomially many input terms, for polynomial extra bit cost.

\paragraph{One bin.}
When $m=1$ and $d\le2n$, use the same reduction, treating every
nontiny candidate as level one. Choose $w,j$ maximising
$\eta w+j\lambda$ subject to $u_w+v_j\le C_1$. There are no
internal cuts, so the loss is at most $3\lambda\le\OPT/d$.
This takes only polynomial work in $d$ after the integer scans.
For $d>2n$ and integer data let $P$ be the total input profit.
Read $d$ up to $P+1$. For $d>P$ use the exact minimum-size table
with scores $p_i$ through $P$. Otherwise, with $p_{\max}$ the largest
feasible profit, use scores $\lfloor dn p_i/p_{\max}\rfloor$ through
$n^2d$ after discarding infeasible items. One may lose at most $p_{\max}/d$ on rounding a solution.
Both tables require only polynomial time in $d$ and polynomially
bounded numbers.

For rational data with $d>2n$, read the bit length $h$ of $d$ up
to $n+1$. If $h>n$ enumerate all subsets, since $2^n\le d$.
Otherwise put $\Delta=B_0/(4n\,2^h)$ symbolically. Starting with
the empty subset, merge the list of retained subsets with a copy
to which the next item has been added, in increasing order of size.
Discard infeasible entries, keep the first remaining entry and
thereafter keep an entry if its profit exceeds the last retained
profit by more than $\Delta$. After $i$ items every feasible subset
of these items has a representative of no larger size and profit
loss at most $i\Delta$. Indeed the corresponding omission or
inclusion preserves the previous error and trimming adds at most
$\Delta$. This gives loss at most $n\Delta\le\OPT/d$.
All retained profits lie in $[0,B_0]$, so each list has at most
$1+4n\,2^h=O(nd)$ entries. Merge by sequential scans, carrying the
chosen items in each record.

To compare a profit difference with $\Delta$, apply the digit
procedure of \cref{lem:sign} to the difference multiplied by
$4n/B_0$, subtracting one extra binary digit at step $h$. This
represents subtraction of $2^{-h}$. With $r$ ordinary terms,
use the stopping threshold $r+1$ until this digit has been
subtracted, since its remaining scaled value is at most one.
At step $h$ apply \cref{lem:sign} to the current integer and the
signed remainders divided by their individual denominators.
Thus neither $2^h$ nor a list length is needed as a scalar.
This proves the bit and numerical bounds also for one bin.
\end{proof}

\subsection{Omitting the largest load for a small number of bins}\label{sub:omit}

Integer sizes allow a different approach. We keep the loads of the
$m-1$ smaller bins and a profit index. For these fixed data it
suffices to minimise the load of the largest bin. The resulting
dependence on capacities does not involve the largest capacity.

Use the order $C_1\le\cdots\le C_m$ and the preliminary reductions
of \cref{sec:selection}. Let
\[
 \mathcal L=\{(x_1,\ldots,x_{m-1})\in\mathbb Z_{\ge0}^{m-1}:
       x_1\le\cdots\le x_{m-1},\ x_j\le C_j\},
 \qquad R=|\mathcal L|.
\]
For $m=1$ the only vector is empty. For $m\ge2$,
\begin{equation}\label{eq:omitstates}
 R\le \min\left\{\prod_{j<m}(C_j+1),
                \binom{C_{m-1}+m-1}{m-1}\right\}.
\end{equation}
The second bound counts multisets of $m-1$ entries from zero through
$C_{m-1}$. It is exact for equal capacities. In particular $R=C_1+1$
for two bins, even when $C_2$ is much larger.

\begin{theorem}[A load algorithm for few bins]\label{th:omit}
For polynomially bounded positive integer inputs put
\[
 P=\sum_{i=1}^n p_i,\qquad K=\min\{P,3dn,9d^2m\},\qquad
 N=\min\{n,2K\}.
\]
For fixed $m$ a deterministic $(1-\eps)$-approximation takes
\[
            O_m(n_{\mathrm{in}}+NKR)
\]
word operations. For arbitrary $m$ a bound with sequential work
tapes is $O(n_{\mathrm{in}}+m^3NKR\log(n_{\mathrm{in}}+2))$.
The algorithm needs only polynomially bounded numbers. Using $K=P$
and $N=n$ gives an exact algorithm. For equal profits and fixed
$m\ge2$ an exact algorithm takes $O_m(n_{\mathrm{in}}+tR)$, where
$t$ counts distinct sizes at most $C_{m-1}$.
\end{theorem}
\begin{proof}
\emph{The recurrence.}
Suppose items have nonnegative integer scores and the total score
is capped at $K$. For every prefix of the processed items, each
$x\in\mathcal L$ and $0\le u\le K$, keep the least possible load
$v\le C_m$ of the last bin for a packing of score $u$ whose
other loads, sorted increasingly, are $x$. Mark unattainable
entries by a separate flag. Initially only the zero state occurs.
An item of size $s$ and score $w$ may be skipped. To take it,
increase the score by $w$ and either increase $v$ by $s$ or add
$s$ to one entry of $x$ and sort this vector again. Discard
transitions violating the bounds on $u,v,x$.

Even with unequal capacities, a collection of $m-1$ bundles fits
the smaller bins exactly when its sorted loads satisfy $x_j\le C_j$.
Matching the ranks proves sufficiency. If $x_j>C_j$, at least
$m-j$ loads need bins larger than $C_j$, but only $m-1-j$ such
bins are available. Thus sorting merely relabels whole bundles.
Among states with the same $x,u$, every continuation feasible
from a larger $v$ is feasible from a smaller one. Induction proves
the recurrence. A predecessor records the chosen bundle and the
permutation used to sort it, so that traceback restores an assignment.

\emph{Choosing the scores.}
For $K=P$ use all original profits as scores and maximise the final
score. Otherwise let $q=3d$ and use the guesses $B$ of
\eqref{eq:tightguess}. If $K=qn$, give every item score
$\lfloor Kp_i/B\rfloor$. On the comparison guess the optimum has
total score at most $K$ and loses at most $nB/K=B/q$ on converting
the scores back to profit units $B/K$. Again take the largest final
score.

It remains to consider $K=mq^2$. Put $\tau=B/(qm)$ and set aside
items of profit less than $\tau$ for the completion. For each
$i\ge0$ with $P_i=2^i\tau\le B$, round profits in $[P_i,2P_i)$
down to multiples of $P_i/q$. These are multiples of $B/K$.
Use their integer coefficients in units of $B/K$ as scores.
Among items at each rounded level keep the smallest
$\lfloor qm/2^i\rfloor$, or all if fewer. The comparison optimum
uses at most this many from the entire band. Sorted replacement
therefore fits, and profit rounding costs at most $B/q$ in total.
There are at most $q\sum_{i\ge0}qm\,2^{-i}=2K$ retained items.
In all three cases at most $N$ items enter the recurrence.

\emph{Completing the packing.}
In the last case the unused total volume of a final state is
\[
          \sum_{j=1}^m C_j-\sum_{j<m}x_j-v .
\]
Add to $uB/K$ the value of the fractional prefix of the set-aside
items in decreasing density order up to that volume. Keeping the
least $v$ maximises the available volume for a given $x,u$.
On the comparison guess the optimum's retained items have score
at most $K$. Its small items fit fractionally in the corresponding
free volume, so the best augmented score is at least $\OPT-B/q$.
For the winning state lay out the prefix in consecutive free
intervals. Erase items cut at bin boundaries or at the last
endpoint. At most $m$ distinct items are erased, costing at most
$m\tau=B/q$. In all cases retain the best feasible output over
the guesses, with loss at most $2B/q\le\eps\OPT$ on the comparison
guess.

\emph{Time and arithmetic.}
In this algorithm one may cap $d$ at $P+1$ before computing $K$,
since the exact branch then applies. All scores, loads and profit
sums are polynomially bounded. The grids, density order and
candidate lists use the radix scans of \cref{sec:time}. The value
of a fractional prefix uses at most one partial item. For fixed
$m$ one can price all final states in $O_m(n_{\mathrm{in}}+KR)$
time by radix sorting their integer free volumes and merging with
the list of prefix volumes. Reconstruct only a winning state per
guess.

For fixed $m$, the table is polynomial in the record count and
each key uses $O_m(1)$ words. To index the sorted vectors, store
a tree of their prefixes. After $x_1,\ldots,x_{j-1}$ the next
coordinate ranges consecutively from $x_{j-1}$ to $C_j$, taking
$x_0=0$. Each prefix extends to a full vector, so at most $R$
nodes occur at each depth. Arrays of children give $O_m(1)$
lookup time. There are $K+1$ score entries per vector and at most
$m+1$ transitions per entry. This proves the fixed-$m$ bound.

For variable $m$ keep each layer on a sequential tape. Generate
the at most $(m+1)(K+1)R$ proposed records and sort them by the
new vector and score by stable binary partitions, one per key bit.
There are $O(m\log(n_{\mathrm{in}}+2))$ passes, and a record
contains $O(m)$ words. Retain the minimum within each group and
store the predecessor by its fields. Backward scans recover the
chosen path. A binary search in the input prefix array suffices
for each price query. These operations give the stated bound
without computing $R$ or using it as an address.

\paragraph{Equal profits.}
Order items by increasing size. By sorted replacement, a packing
of $k$ items exists precisely when the first $k$ fit. Process
equal sizes together, keeping all reachable $x$ for the prefix
already accepted. With $T$ its total size, the last load is
necessarily $T-\sum_{j<m}x_j$. Initially $T=0$ and only the
zero vector is reachable.

Suppose the next $h$ items have size $s\le C_{m-1}$. For every
$x\in\mathcal L$ compute the minimum number $a(x)$ of new items
needed to reach $x$ from any previously reachable vector by
inserting items only in the smaller bins. Initialise the previous
vectors at distance zero and all others at infinity. In increasing
lexicographic order, add $s$ to one component at a time, sort the
result, and relax each valid successor with distance $a(x)+1$.
Truncate distances above $h$. Each transition strictly increases
the sorted vector lexicographically, so one pass computes the
minimum distances.

For $0\le j\le h$, exactly $j$ new items can be packed with smaller
loads $x$ if and only if
\[
  a(x)\le j\le
  \left\lfloor\frac{C_m+\sum_{i<m}x_i-T}{s}\right\rfloor .
\]
Necessity follows by removing the new items and then restoring
those in the smaller bins. Conversely use a shortest path to $x$
and put the remaining $j-a(x)$ items in the largest bin. Its load
is $T+js-\sum_{i<m}x_i$, independent of the starting vector.

Keep all vectors passing the test for $j=h$ and increase $T$ by
$hs$. If none passes, take the largest possible $j$ over the
intervals and stop. No longer prefix can fit. Once $s>C_{m-1}$
all remaining items must use the largest bin. Choose a reachable
vector minimising its load and scan the rest once. If $t=0$ this
last scan alone suffices. Store predecessor choices as in the
original recurrence. The $t$ passes each cost $O_m(R)$ and the
initial sort, final scan and reconstruction take $O_m(n_{\mathrm{in}})$
additional time.
\end{proof}

\subsection{When the smaller bins hold few items}\label{sub:fewoutside}

It can be profitable to treat one bin separately even for rational
sizes. Number the bins in increasing order of capacity. Let $b$ be
the integer part of the maximum fractional number of items packable
in the first $m-1$ bins, allowing an item to be split only among bins
that can hold it whole. This is the relaxation of \cref{sec:selection}
with unit profits and exact densities. The smallest eligible item
comes first and remains first until exhausted. Thus the scan counts
whole items and at most one final fraction. It takes linear time
after radix sorting integer inputs. If $b_*$ is the maximum integral
cardinality in those bins, the two packings of \cref{sec:selection}
give $b_*\le b\le2b_*$. For $m=2$, $b=b_*$ is just the length of
the longest prefix of the smallest items fitting in the smaller bin.

\begin{theorem}\label{th:fewoutside}
For an absolute constant $c$ put
\[
  J_b(d)=\bigl(c d\log(2+d(b+1))\bigr)^b(d+b+1)^{O(1)} .
\]
A deterministic $(1-\eps)$-approximation takes
$O(n_{\mathrm{in}})+J_b(d)$ time on polynomially bounded integer
inputs and $J_b(d)\abs I^{O(1)}$ bit operations on rational inputs.
In particular, for fixed $b$ the scheme is fully polynomial.
\end{theorem}
\begin{proof}
Keep only the $b$ largest of the first $m-1$ bins if there are more.
Every packing uses at most $b$ of them. For the initial comparison it suffices to read
$d$ up to $2n+1$. The one-bin subroutine may read further. For $b=0$ apply the one-bin algorithm of
\cref{th:colourhalves}. We first suppose $d\le2n$.

\paragraph{Candidates for the smaller bins.}
Use the guesses in \eqref{eq:tightguess}. Write $q=4d$,
$H=q(b+1)$ and $\tau=B/H$. Call items of profit at least $\tau$
large. Group them by $\ell=\lfloor p_i/\tau\rfloor$ and mark
the $\lfloor H/\ell\rfloor$ smallest in each class, or all if
fewer. Discard guesses with an individually feasible profit
above $B$. The number of marked items is at most
\[
    \sum_{\ell=1}^{H}\lfloor H/\ell\rfloor\le H(1+\ln H).
\]
Enumerate all subsets of at most $b$ marked items. For each one,
use \cref{prop:exactcounts} with all its items mandatory to test
whether it fits in the smaller bins. This takes at most $2^b$
times polynomial work in the reduced instance.

For the comparison guess, remove items of profit below $\tau$ from
the smaller bins of an optimum. In class $\ell$, leave the items
of the largest bin unchanged, and replace the remaining selected
items by the smallest marked ones outside that bin. Indeed, at
most $\lfloor H/\ell\rfloor$ members of the class were selected
in total. After excluding the largest bin's items the marked list
therefore still contains a prefix long enough for the replacements.
Their sorted sizes cannot increase. The loss from removals and
replacements together is at most $b\tau$, since the loss per item is less than $\tau$.

\paragraph{Completing the largest bin.}
For each feasible subset we now have an ordinary knapsack problem
with those items excluded. To avoid a new input scan use a finer
score $w_i=\lfloor qp_i/\tau\rfloor$ for every large item. Before
the enumeration save the $H$ smallest items of each fine score,
or all if fewer. These lists are formed from \emph{all} large
items, independently of the marks. Remove the enumerated subset
from these lists for the current trial. In the comparison packing
there are at most $H$ large items altogether, since the replacement
preserves the coarse classes and their total coarse score is at
most $H$. Thus the remaining lists suffice by the same prefix
argument. In the largest bin, replacing by score and crediting
$w_i\tau/q$ loses at most $H\tau/q=B/q$.

For each integral score through $qH$ keep the minimum size of a
subset, using the recurrence of \cref{sub:colourhalves}. Complete
the free space by the fractional density prefix of items below
$\tau$. None of these can be in an enumerated subset. Choose the
best sum of the actual profit in the smaller bins, credited profit
in the largest bin and fractional prefix profit. Delete the final
partial item, if any. The comparison packing shows that the total
loss is at most
\[
   b\tau+B/q+\tau=2B/q\le\eps\OPT.
\]

\paragraph{Running time.}
The number of subsets tested is at most
$(eH(1+\ln H)/b)^b$ by the binomial bound, padding the marked
list if necessary. The extra $2^b$ factor is absorbed by $c$.
There are at most $qH^2$ fine candidates. All work per subset
apart from the feasibility test is polynomial in $b,d$, with
binary search on prefix volumes for integer inputs. For any
$A\ge1$, $A\log(n_{\mathrm{in}}+2)$ is
$O(n_{\mathrm{in}}+A\log(A+2))$, since
$\log(1+n_{\mathrm{in}}/A)=O(n_{\mathrm{in}}/A)$.
Hence the searches preserve the stated time. Radix sorting,
prefix sums and the final expansion need only linear input work.
All integer grids have polynomial magnitude. For rational inputs
use \cref{lem:sign}, allowing polynomial input work per trial.

If $d>2n$, enumerate subsets of at most $b$ of the original items
for the smaller bins. There are at most $(n+1)^b$ such subsets.
Use the same mandatory feasibility test, then apply the one-bin
scheme to the remaining items. The optimum's subset is among those
tested, so the approximation loss is at most $\OPT/d$. The one-bin algorithms at the end of
\cref{sub:colourhalves} use only polynomial work in $d$ for integer
inputs and polynomial work in $d,\abs I$ for rational inputs.
This proves the claimed bounds.
\end{proof}

\section{A polynomial parameter term for sufficiently many bins}\label{app:many}

Many bins of comparable capacity permit a different rounding argument.
We use bins that have at least half the largest capacity and
can take the largest individual item.
Their capacities may all be distinct. In this section the data are
polynomially bounded positive integers. Discard infeasible items and
retain the $m$ largest bins, where $m$ is the smaller of the original
number of bins and $n$. As usual we handle empty instances directly.
Put
\[
 C=\max_j C_j,\qquad D=\max\{C/2,\max_i s_i\},\qquad
 b=\#\{j:C_j\ge D\},\qquad q=40d\lceil m/b\rceil .
\]
This choice of $q$ is local to this section. For one common capacity
we have $b=m$.

\begin{theorem}[Many large bins]\label{th:many}
There is a computable $E(q)=O(\log^2(q+2))$ such that, if $m\ge qE(q)$,
a deterministic algorithm returns a feasible packing of profit at least
$(1-\eps)\OPT$ in $O(n_{\mathrm{in}})+q^{O(1)}$ word operations.
All integers used, including the numerators and denominators of
intermediate rational quantities, are polynomially bounded in
$n_{\mathrm{in}}+2$. In particular, when $b/m$ is bounded below by
a positive constant, $m=\Omega(d\log^2(d+2))$ with a sufficiently
large implied constant suffices and the parameter term is polynomial in $d$.
\end{theorem}

We give all rounding steps. The repeated grouping is based on the
bin-packing method of Karmarkar and Karp~\cite{kk}. To control numerical
magnitudes we use averaging to obtain a fractional packing and remove
columns by approximate linear dependence.

\subsection{Data reduction and the fractional target}
Round the initial upper bound $B_0$ up to an integer before
generating the guesses in \eqref{eq:tightguess}. This preserves
$B_0\le4\OPT$, since $4\OPT$ is integral. Assume $m\ge q$, as ensured by the threshold below.
Set aside all items with profit greater than $qB/m$. There are at most
$m/q$ of them. Otherwise $\lfloor m/q\rfloor+1\le b$ would fit in
distinct bins of capacity at least $D$ and earn more than $B$.
We shall give each set-aside item an additional bin.

Among the remaining items call those of size at most $C/q$ small.
The others are large, and at most $qm$ large items fit. Discard large
items of profit less than $B/(q^2m)$, losing at most $B/q$.
Use $h=1+\lceil\log(q^3)\rceil$ dyadic profit bands starting at
$B/(q^2m)$. In each band $[P,2P)$ round large profits down to multiples
of $P/q$, losing at most another $B/q$. Within each resulting class
retain at most $\lfloor B/P\rfloor$ smallest items. As in
Section~\ref{sub:reduce}, the comparison packing can use the smallest
items at each level.

In increasing order of size, after processing $r$ items of a class
form the next group of length
\[
 \max\{1,\lfloor r/q\rfloor,\lfloor B/(q^2hP)\rfloor\},
\]
truncating the last. Increase sizes to the group maximum. Suppose
the comparison packing uses the first $z$ items. Put
$e=\max\{\lfloor z/q\rfloor,\lfloor B/(q^2hP)\rfloor\}$.
If $e=0$, all used groups are singletons. Otherwise each of the
first $\max(0,z-e)$ increased sizes fits the old place $e$ ranks
later, even for a group extending past rank $z$. The total loss is
at most
\[
 \sum_{\text{classes}}2P\left(z/q+B/(q^2hP)\right)\le4B/q .
\]
There are at most $K=8q^2h^2$ groups. Indeed after $2q$ groups in
one class, either it is exhausted or $r\ge2q$ and
$r\ge B/(qhP)$. The number of retained items divided by this $r$
is at most $qh$. Each further full group multiplies $r$ by at
least $1+1/(2q)$, so $2q$ such groups at least double it. This
gives at most $8qh$ groups per class. A group is a type $t$ with
size $s_t$, profit $p_t$ and integral supply $u_t$.

Set $X=\sum_j C_j$. Guess two nonnegative multiples $V,W$ of $B/q$
up to $B$ for the small and the rounded large profit, respectively.
The least fractional volume $v$ attaining $V$ is obtained by taking
a prefix in decreasing density order with at most one split item.
Reject an unattainable target or $v>X$. For the comparison packing
round both profits down to this grid, losing at most $2B/q$.

For the fractional computation, order the capacities decreasingly
and round each consecutive block of $\ell=\lceil m/q\rceil$ capacities
up to its first value. There are at most $q$ rounded capacities. At any
threshold the number of capacities above or equal to it increases
by at most $\ell$. A collection puts a feasible integral multiset
of large types in each rounded bin, ignoring type supplies. Write
$c_t$ for the total multiplicity of type $t$. We seek a convex
combination of collections for which the mean of the following vector
is coordinatewise nonpositive.
\[
 a=\left(
   \left(\frac{c_t-u_t}{m}\right)_t,\quad
   \frac{\sum_t s_tc_t-X+v}{mC},\quad
   \frac{W-\sum_t p_tc_t}{B}
 \right).
\]
The comparison packing itself gives such a collection for its
guesses. It uses no more than $X-v$ volume of large items because
the retained places fit their old bins and the original small items
earned at least $V$.

\subsection{Obtaining the average with bounded arithmetic}
Pad $a$ with zeros to dimension $p=K+2$ if necessary. We have
$\|a\|_\infty\le 2q^2$, since $u_t\le q^2m$ and
$p_t\le qB/m$. Put
\[
 \eta=\frac1{q(1+qK)},\qquad
 \delta=\frac{\eta}{2p},\qquad
 T=(4pq^2/\eta)^2 .
\]
Starting with $Y_0=0$, let $w$ be the coordinatewise positive part
of $Y_i$. Choose a collection with
$w\cdot a\le\min_{a'}w\cdot a'+\delta\|w\|_1$ and set $Y_{i+1}=Y_i+a$.
After $T$ steps accept the trial if $Y_T/T\le\eta\mathbf1$.

For $w\ne0$, normalise $w$ to have sum one. Apart from a constant,
the objective is $m^{-1}\sum_t c_t(w_t+w_{\mathrm{vol}}s_t/C-
w_{\mathrm{profit}}mp_t/B)$. Round each parenthesised price up in
units of $\delta/q$. A bin takes at most $q$ items, so minimising
the rounded objective suffices. For each of the at most $q$
capacities, store the minimum total size at each rounded signed
price and each count from zero to $q$. Start from the empty
multiset, try every type for the next item and trace back a cheapest
feasible choice. The unrounded prices lie in $[-q,2]$, so the table
has polynomial size in $q$. All copies of a capacity may use the
same choice. For $w=0$ take the empty collection.

If the desired convex combination exists, the minimum scalar
product is at most zero for every nonnegative $w$. Thus for
$z_i=\|(Y_i)_+\|_2$,
\[
 z_{i+1}^2\le z_i^2+2\delta\sqrt p\,z_i+4pq^4,
 \qquad z_i\le i\delta\sqrt p+2q^2\sqrt{pi}.
\]
The first bound uses $((x+y)_+)^2\le (x_+)^2+2x_+y+y^2$
coordinatewise. The second follows by induction after squaring.
Hence $z_T/T\le\eta$, so a comparison trial is accepted.
For any accepted trial let $\bar c_t$ be the mean counts and set
$y_t=\min\{u_t,\bar c_t\}$. Then
\begin{equation}\label{eq:manymean}
 \sum_t p_ty_t\ge W-\eta B-K\eta m(qB/m)=W-B/q,\qquad
 \sum_t s_t\bar c_t\le X-v+\eta mC .
\end{equation}
Keep an accepted trial of largest $V+W$. Its fractional bin
patterns, each specifying a capacity and a multiset of slots at
the type sizes, have multiplicities with common denominator $T$.
Their number is at most $U=qT$, since all copies of a rounded
capacity use one pattern per iteration.

\subsection{Eliminating surplus patterns}
The following elementary approximate elimination avoids a determinant
bound on the arithmetic. Use $Z=100U^2$ and the common grid $Z^{-24}$,
which contains multiples of $1/T$.

\begin{lemma}\label{lem:manythin}
Suppose $A$ has at most $2U$ rows and columns, entries in
$\{0,\ldots,q\}$, and a subset of its rows sums to the all-ones row.
Let $x\ge0$ be on the common grid with $\|x\|_1\le U$. In polynomial
time in $U$ one can obtain a nonnegative vector $x'$ on the same
grid with support at most the number of rows and
$\|A(x'-x)\|_1\le1$. All numerators and denominators are bounded
by a polynomial in $U$.
\end{lemma}
\begin{proof}
Restrict to the positive columns while their number $s$ exceeds
the number of rows. The matrix $P=I-A^\top A/Z^2$ has eigenvalues in
$[0,1]$ since $\|A\|_2\le2Uq\le Z$. Its eigenvalue one occurs on the
nontrivial kernel of $A$. For $N=2^{\lceil16\log Z\rceil}$ some diagonal entry of
$P^N$ is at least $1/s$ by the trace. Moreover,
\[
 \|AP^N\|_2\le Z\max_{0\le t\le1}\sqrt t(1-t)^N
 \le Z/\sqrt{2N+1}\le Z^{-7}.
\]
The middle inequality follows by maximising $t(1-t)^{2N}$.
Compute $P^N$ by repeated squaring, rounding each entry to the
nearest grid point after each multiplication. The starting matrix
lies on the grid. If $e_j$ is the operator norm of the error after
$j$ squarings, then $e_0=0$ and
\[
 1+e_{j+1}\le(1+e_j)^2(1+2U Z^{-24}).
\]
Indeed the exact power has norm at most one, so squaring contributes
at most $2e_j+e_j^2$ to the next error. Rounding contributes at most
$sZ^{-24}$ by the Frobenius norm. Consequently the final error is at
most $\exp(2NUZ^{-24})-1\le4NUZ^{-24}\le Z^{-7}$, using
$N\le2Z^{16}$.
Taking a column $h$ with largest computed diagonal entry gives
$\max_j h_j\ge1/(2s)$ and $\|Ah\|_2\le2Z^{-6}$.

Replace the current vector by $x-\lambda h$ with
$\lambda=\min_{h_j>0}x_j/h_j$, and round down to the grid. At least
one positive entry vanishes. While the current total is at most $U+1$
we have $\lambda\le2s(U+1)\le Z$. The change in the image under $A$
has $\ell_1$ norm at most
\[
  \sqrt{2U}\left(2Z^{-5}+Z\sqrt{2U}\,Z^{-24}\right)\le Z^{-3}.
\]
The designated rows track the total, so across at most $2U$ steps
this also proves the assumed bound $U+1$ by induction. The cumulative
error is less than one. The rounded matrices have norm at most two. Products can
be accumulated on the finer grid $Z^{-48}$ before rounding. The step length is a ratio of grid integers of polynomial
magnitude and is used only once before rounding. This proves the
arithmetic assertion.
\end{proof}

\subsection{From fractional patterns to whole bins}
A slot of size $s$ may accept an item of size at most $s$. We keep
three bounds during the conversion. Every old slot must be covered
fractionally by new slots at least as large. We bound the increase
in the total volume of slots and the increase in the number of
bins at or above each capacity threshold. All quantities count
fractional multiplicities. Fractional coverage is transitive by
composing the allocations, or by ordered matching.

Let
\[
 J=\lceil\log q\rceil,\qquad
 E(q)=(16J+20)(2+\lceil\log U\rceil).
\]
Put aside the integer part of each pattern multiplicity as final
bins. In the fractional remainder let $R$ be the sum of multiplicities.
Initially $R\le U$. In size class $j=0,\ldots,J-1$ consider slots
with $C/2^{j+1}<s\le C/2^j$. They include every large slot. Write
$N_j$ for their fractional count, so
$\sum_j N_j2^{-j}\le 2R$. Put $B_j=16\cdot2^j$.

Order these slots by decreasing size in each class and divide the
fractional counts into consecutive groups of $B_j$, allowing a
shorter last group. Cover the first group of each nonempty class
by at most 16 additional final bins of capacity $C$, each having
$2^j$ slots of the largest size in that class. For each later group
increase its sizes to the group maximum and put it in the old
places of the preceding group in rank order, omitting unused places.
This fits by construction. The number of distinct new slot sizes in
the residual patterns is at most
$\sum_j\lfloor N_j/B_j\rfloor\le R/8$. The residual slot volume
does not increase, apart from the final bins just added. If $R<8$
all groups are first groups and the process ends.

For $R\ge8$, order the residual bins by decreasing capacity and form
blocks of 16 units of fractional bin count. Round their capacities
up to each block's largest, increasing each capacity prefix by at
most 16. The number of new capacity values is at most $R/16+1$.
These operations on fractional patterns need only cuts of intervals.
Represent a pattern of multiplicity $x$ by $[0,x)$ with its slots
in separate copies of that interval. Break size ties by pattern
and slot index. In the old ordered slots of class $j$, the slot at
rank $r\in[0,N_j)$ receives the rounded size from rank $r+B_j$
if present and is erased otherwise. Thus at most
$\lfloor N_j/B_j\rfloor$ internal changes need cuts in that class.
Split each pattern at the union of the cut points from its slots
and its capacity block. All cuts lie on the common grid. At most
$R/8+R/16+1$ patterns are added.

Use one row per new size to count slots and one per new capacity
to count bins. The capacity rows sum to the all-ones row. There are
at most $3R/16+1\le R/2$ rows, and at most $2U$ columns since the
starting support is at most $U$, an invariant maintained below.
Apply Lemma~\ref{lem:manythin} to the pattern multiplicities.
The sum of all slot-count deficits is at most one. A single
additional final bin with one slot of size $C$ covers these
deficits fractionally. The increases due to elimination are at
most one in every capacity prefix and at most $C$ in total slot
volume before this additional bin. Put aside the integer parts of
the new pattern multiplicities. The remaining support is at most
$R/2$, and the remaining fractional bin count is at most $R/2$.

Thus there are at most $2+\lceil\log U\rceil$ rounds. In each the
capacity-prefix increases are at most $16J+16+1+1$ and the slot
volume increases by at most $(16J+2)C$. Consequently the final
integral bins have at most $\ell+E(q)$ excess bins in every
capacity prefix relative to the original input. By ordered matching
they fit in the given bins and $\ell+E(q)$ additional bins of
capacity $C$. Use empty bins to pad to exactly this list. The total
volume of final slots is at most
\[
 X-v+(\eta m+E(q))C
\]
by \eqref{eq:manymean}. The fractional amounts $y_t$ can be assigned
to these slots, since each step preserved fractional coverage.

\subsection{Selecting items and removing the additional bins}
Select whole large items of maximum rounded profit for the final
slots, processing slots by increasing size and taking a most
profitable remaining fitting item. The exchange in
\cref{prop:easy} works against fractional assignments as well.
Fill the current slot with its chosen item, moving displaced
fractions to the space that item vacates in later slots and
discarding any remainder of no greater profit per unit count.
The chosen item has a full unit available after earlier greedy
choices. This proves by induction that we obtain at least the
fractional profit in \eqref{eq:manymean}. Tied slots and items
can be processed in runs. Matching a run of slots to a run of items
exhausts at least one of the two runs, so only polynomially many
updates in $q$ are needed. Unused slots need never be expanded.

There is space of total volume at least $v+(\ell-\eta m)C$
in the padded list. This covers the small-item prefix even after
rounding its last item up, since $\eta\le1/(2q)$ and $m\ge qE(q)$.
Pack whole small items in order, advancing to the next bin only
when the current item does not fit. If items remain, each residual
gap is less than $C/q$. There are at most $m+3m/q$ bins so far,
and the remaining volume is at most $(m+3m/q)C/q$. At most
$\lceil(m+3m/q)/(q-1)\rceil+1\le3m/q$ additional bins of capacity
$C$ suffice by the same rule. Including the set-aside items, there
are at most $7m/q$ additional bins of capacity $C$.

Repack each additional bin by next fit in bins of capacity $D$.
Each item fits individually. Two consecutive bins used by next
fit have combined load greater than $D$, so at most four bins
suffice since $C\le2D$. Among the resulting additional bins and
the $b$ original bins of capacity at least $D$, delete as many
least-profitable bins as there are additional bins. Keep surviving
original bins in place and use the freed original bins for the
surviving additional bins. The fraction of profit lost is at most
$28m/(qb)$. By the comparison trial, the three preprocessing
losses, both profit guesses and \eqref{eq:manymean}, the resulting
profit is at least
\[
 (1-28m/(qb))(\OPT-9B/q)
 \ge (1-28m/(qb)-10/q)\OPT
 \ge (1-\eps)\OPT .
\]

\paragraph{Time and numerical magnitudes.}
Use the integer radix scans of Section~\ref{sec:time} for all original
lists. The density prefix sums give each fractional volume by binary
search, with only one partial item. An $O(q\log(n+2))$ search cost
is absorbed by $O(n+q^2)$. The final lists of configurations and
slot assignments are stored in runs until the winning solution is
expanded. Expansion, small-item filling and deletion by selection
take linear time. All other work is polynomial in $q$, since
$K,p,T,U,Z$ are polynomial in $q$.

The test $m\ge qE(q)$ implies $q\le n$. Every rounded large profit
is an integer multiple of $B/(q^3m)$. For given $V$ the volume $v$
has denominator dividing $256qp_i$ for the last small item $i$, or
is integral. Thus the coordinates in the averaging step have one
common denominator dividing $256q^4mC p_i$, using $p_i=1$ in the
integral case. Partial sums have at most $T$ summands. Normalise
weights temporarily by dividing their integer numerators by their
sum, leaving the accumulated vector unchanged. The price grid,
the multiplicity grid and the bounds of Lemma~\ref{lem:manythin}
keep every intermediate integer polynomial in $n_{\mathrm{in}}+2$.
All word operations therefore use a constant number of ordinary
input-length words. This proves \cref{th:many} and hence \cref{th:frontmany}.

\paragraph{Fewer size ranges.}
Let $J_0$ count the intervals $(C/2^{j+1},C/2^j]$ containing an
original feasible item of size greater than $C/q$. In $E(q)$ we
can replace $16J+20$ by $16J_0+20$. Indeed, rounding to group
maxima uses only sizes already present, and the extra slot of size
$C$ in an elimination step goes directly into a final bin. Thus
each round adds first groups for at most $J_0$ classes. In
particular, for bounded $J_0$ the sufficient threshold becomes
$m\ge c' a\log(a+2)$ for $a=d\lceil m/b\rceil$ and a sufficiently
large constant $c'$ depending only on the bound for $J_0$.
\section{Adapting the exponent to the profit intervals}\label{app:adaptive}

Let $\rho\ge1$ be an integer. Assume that some optimum puts at most
$\rho$ items from each profit interval $[P,2P)$ in any one bin,
simultaneously for all $P>0$. We can cap $\rho$ at $n$. Define
\[
  \varphi(d,\rho)=\min\{\psi(d),\,1+\log\log(\rho+2)\}.
\]
\begin{theorem}[Dependence on the interval bound]\label{th:adaptive}
Given such a bound $\rho$, the guarantees of \cref{th:main} hold
with $G(d,m)$ replaced by
$d\varphi(d,\rho)(1+\log\varphi(d,\rho))$.
\end{theorem}

We use the bound only in constructing a witness. The algorithm
does not need to identify an optimum with this property. The main
change is to allow transfers only within a bounded range of profit
bands. We build several independent trees and arrange the depths
so that only constantly many trees need to be described at a cut.

Let $K$ be the least power of two at least $\max(128,\lceil\log\rho\rceil)$. Set
\[
 k=\lceil\log(K+2)\rceil,\qquad c=\lceil\log k\rceil,\qquad u'=64c .
\]
In this appendix $k,c$ play the roles of $\kappa,\chi$. We prove an exponent $O(qkc+L^2)$ before the final input-size split. If $K\ge H$ use the main construction, since $\kappa\le k$. Otherwise $k\le\kappa$. Below we assume $K<H$.

Use all of Section~\ref{sec:selection}, including the initial batching. At every step, a place of a given band is either removed or given to another item of that band. Thus at most $\rho\le 2^K$ places of one band occur in one bin, and the same bound holds within a batch. We use this fact only in forming the comparison solution.

\subsection{Blocks and shifts}
Partition the middle indices into consecutive long blocks $D$ of length $K$, truncating the last if necessary. Write $a_D$ for the starting index. For any set of indices $I$ put $y_I=\sum_{i\in I}N_i2^{-i}/q$. In increasing order of $D$ define
\[
 z_D'=\max\{y_D,2^{-a_D/2},2^{-K/2}z_{D^-}'\},\qquad
 e_D=\lceil\log z_D'\rceil,\qquad b_D=a_D+e_D ,
\]
where the predecessor term is zero for the first block. The third term limits the decrease in $e_D$. It is needed even for an empty block.
\begin{lemma}\label{lem:space}
We have $a_D/2\le b_D\le a_D+1$, successive $b_D$ differ by at least $K/2$ in increasing order and $\sum_D2^{e_D}\le 8$.
\end{lemma}
\begin{proof}
The first pair of bounds follows from $2^{-a_D/2}\le z_D'\le2$. Since $K/2$ is integral, $e_D\ge e_{D^-}-K/2$. Add $a_D=a_{D^-}+K$ to get the spacing. Put $\theta=2^{-K/2}\le1/16$. Summing the defining maximum by bounding it by a sum gives
\[
 (1-\theta)\sum_D z_D'\le 2+\sum_{j\ge0}\theta^j
 =2+(1-\theta)^{-1}.
\]
Multiply the resulting bound by two for the upward rounding.
\end{proof}
Within each $D$ form short blocks $B'$ of length $k$, again truncating the last. For a short block in $D$ use
\[
 f_{B'}=\left\lceil\log\max\{2^{-3k},y_{B'}2^{-e_D}\}\right\rceil,
 \qquad F_{B'}=e_D+f_{B'} .
\]
Then $-3k\le f_{B'}\le0$, and
$\sum_{B'}2^{F_{B'}}\le2\sum_{B'} y_{B'}+2K2^{-3k}\sum_D2^{e_D}\le6$.
In particular the shifts can be very negative. Their use in the depths and in the divisors must agree.

\subsection{Packets and transfers inside one long block}
For every $D$ use the short blocks as the leaves of a separate tree. Form source packets only at earlier starts in the \emph{same} long block. Apply the local construction of Section~\ref{sec:packets} inside each short block. The first source of $D$ has at most $2^K$ packets per batch and bin. Each subsequent source has fewer than $2^k$. For the root of the first short block set $p(I)=a_D-K$ for the estimates. For every other short-block root put $p(I)=l-k$ as before. Thus $2^{l-p(I)}$ bounds the packets per batch and bin of every local pool, including the first one. No late packets are needed. All first-part late places remain regular, with their earlier divisor $K_i$.

Retain the global mass test of Section~\ref{sec:packets} with
$U_*=0$. Check \eqref{eq:local-mass} for each short block $B'$ and
also check
\[
 \sum_{a\text{ a source in }D} U_a2^{-a}\le q y_D
 \qquad\text{for every long block }D.
\]
Every source packet uses places from its own long block, so the
witness passes these tests. When recording the physical source
packets in Section~\ref{sub:source}, restrict the possible keys to
representatives of bridges in that long block. These include all
keys needed at its sources. Apply the same restriction to the
terminal lists.

For a source starting at $a$ in $D$ and a local pool $I=[l,r)$ in $B'$ use respectively
\[
 g_a=\max\{1,\lceil U_a/q\rceil,\lceil 2^{a+e_D}/(K+2)^3\rceil\},\qquad
 g_I=\max\{1,\lceil U_I/q\rceil,\lceil 2^{l+F_{B'}}/k^3\rceil\}.
\]
The two counts $U_a,U_I$ divided by $q$ are bounded by $2^{a+e_D}$ and $2^{l+F_{B'}}$, respectively, by the occupied mass of the containing block. The arguments of Lemma~\ref{lem:scales} give
\[
 \sum_a g_a2^{-a}\le2+2+\frac{8K}{(K+2)^3}\le5,\qquad
 \sum_I g_I2^{-l}\le2+2+\frac6{k^2}\le6 .
\]
For the rank variation of a local scan, divide $4qy_{B'}$ by $g_I2^{-l}$ to obtain at most $4qk^3$.

In each tree let $D_0$ be its binary height, mark every $c$ levels,
and use its own marked height $p_0$ and branching bound $2^c$.
We have $D_0\le k+1\le 2k$. A tree consisting of a single leaf
needs no internal lists. The following global estimates justify
using the allowances of Section~\ref{sec:network} only once.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item The initial bridge masses $W_E$ sum to at most $2q$. For any
index, the sum of $1/(D_0+1)$ over the right halves containing it
is at most one, since only its own tree counts. There are fewer than
$2(R_0+1)$ bridges altogether. As in Section~\ref{sub:represent}
these three bounds give $\sum_E u_E\le8$ over all bridges.

\item Apply Lemma~\ref{lem:shifts} in both directions in each tree.
At most $2k$ designated vertices and $qD_0\le2qk$ initial keys
occur on a path. In each direction the sum of the entering masses
$W_0$ over all trees is at most $2q$. The costs $W_0/q$ therefore
sum to at most four for the two directions together.
Use the global mesh $1/(1024J^2)$, with $J=H+2$, for rounding
the allowances. There are still fewer than $8A$ vertical lists in
the entire forest. Hence the rounded sum is at most five.

\item For imports and exports use $b_E=m_E/(q(2p_0+1))$ with
$p_0$ from their own tree. A unit of mass uses at most $2p_0$
such lists in that tree. Summing by routes gives a total of at most
two for these $b_E$. The terminal masses sum to at most $2q$.
Together with the bridges this gives $\sum_E b_E\le8+2+2=12$.
Impose these aggregate bounds on the guesses. The grid for paired
port amounts is $\lambda_E=b_E/(4\cdot 2^{2c})$.
\end{enumerate}
The source and terminal charges are unchanged. The proof of
Lemma~\ref{lem:quantize} now gives $\sum_P\delta_P\le30$ globally,
with at most $2^{60}qc$ keys on each import or export. Candidate
supplies are shared only within their own long block for middle items.

\subsection{Depths, contributions and the split}
Write $[x]_H=\min(H,\max(0,x))$. Give a short block starting at $a$ depth $[a+e_D-12k]_H$ and a middle band $i$ in it depth $[i+F_{B'}]_H$. The latter is no earlier since $f_{B'}\ge-3k$. Use the same rule for internal junctions as before, and keep the last depth of the joint system equal to $H$. Use the following scales for physical positions.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
List & $g$ & $h$\\\midrule
Source $a$ & $\max(0,a+e_D-12k-K\mathbf1_{\{a=a_D\}})$ & $a+e_D$\\
Local pool $I$ & $\max(0,p(I)+F_{B'}-8c)$ & $\max(0,l+F_{B'})$\\
Regular, band $i$ & $A-H-4\lceil\log L\rceil$ & $i$\\
\bottomrule
\end{tabular}
\end{center}
Keep the scales of tokens and high items. All new divisors lie in $[2^g,2^{h+1}]$. In particular $a+e_D\ge0$. Use $u'$ instead of $u$ in defining ordinary lists and in testing early and finished lists. The extra test for a finished local pool now uses $r+F_{B'}+u'$. On an early list the physical profile still has the full proportional subtraction. On a finished item list all its subtractions are gone. For the first source the earlier starting scale only extends its active interval. Whenever regular lists occur their scale is greater than $60H$, so all regular lists are early.

Here are the changes in the estimates of Lemma~\ref{lem:families}. Each source or local starting scale lies in $[b_D-3K,b_D+2K]$, by $k\le K/8$ and $c\le K/16$. By Lemma~\ref{lem:space} at most eleven long blocks meet a fixed starting scale. Within one long block the proof for local pools applies after adding $e_D$ to every index. Apart from the first root, the starts of the short blocks are spaced by $k$ and the shift relative to these starts is between $-3k$ and zero. Thus $O(k)$ lists occur at a given scale, including at zero where the leftmost shifted start $b_D$ is nonnegative. More explicitly, apart from the first root the shifted start of a contributing short block is between $g-k-1$ and $g+4k+8c$. At most 16 such blocks occur. There are also at most $12k+2$ contributing sources in this long block.

For a local pool multiply the bound $2^{l-p(I)}((2q+1)k+q)$ by $2^g/g_I\le k^3 2^{p(I)-l-8c}$ at positive $g$, giving at most $q$. For a source substitute $K$ for $A$ in Lemma~\ref{lem:span}. The packet factor is $2^K$ on the first source and $2^k$ on the others. At positive $g$, multiplication by $2^g/g_a$ bounds the result in both cases by
\[
 ((2q+1)K+q)(K+2)^3 2^{k-12k}\le q .
\]
At zero use the list total. Finally a regular batch has at most $2^K$ places per bin. Its maximum weighted contribution is bounded by $2^K L2^{A-H-4\lceil\log L\rceil-i}\le L^{-3}$. Thus the argument of Lemma~\ref{lem:order} applies with $Q_1=10^6qk$ and the factor $L$ only at the new regular scale. The full profile and dimension bounds are unchanged.

\subsection{Counting the descriptions}
Set the early tolerance as in Section~\ref{sec:labels} with $k$ in place of $\kappa$. Keep the reservation exact and exclude it from the following active-list estimates. On active lists of positive tolerance use $1/(10^5K2^\ell)$, leaving exact coordinates unchanged. A source or local list has $h-g\le K+12k+8c$ and the last possible band depth in a local pool is at most $h+k$. The number of active depths is at most $2(K+12k+8c)+k+2u'+2\le16K$. This holds also for the other nonregular lists. The total comparison cost in Lemma~\ref{lem:round} is therefore bounded by $11(16/10^5+8/(1000k^2))<0.14$.

Only $O(1)$ long blocks can have an active list at depth $\ell$. Indeed every such list satisfies $b_D-5K\le\ell\le b_D+6K$, by the scale table and the active tests. Apply Lemma~\ref{lem:space}. Within a contributing long block omit the first source and first local root for a moment, counting at most $2q$ positions for them. The calculation in Step 1 of Lemma~\ref{lem:physcode} now applies with $a$ replaced by $a+e_D$, $f_D$ there replaced by $f_{B'}$ and $\kappa,\chi$ replaced by $k,c$. Thus only a constant number of short blocks and $O(c)$ local pools with positive shifted endpoint can contribute. Pools with nonpositive shifted endpoint have in total at most $2q$ positions per short block by the same geometric sum. There are $O(qc)$ active records, including the tokens.

We must also avoid a factor depending on $H$ in their magnitudes. At all nonregular scales $g\ge\ell$ the bound on $E_g$ gives $V_g/2^g\le(1+C_0)Q_1/2^\ell$. For $g<\ell$ the other inequality in Lemma~\ref{lem:order} gives $V_g/2^g\le32C_0 Q_1 2^{(\ell-g)/8}/2^\ell$. This last estimate alone would be too large. We use both rates of decrease in a single application of Lemma~\ref{lem:cuts}.
Since the ordinary total $D_c/2^\ell$ is no longer needed, use the four weights
\[
 1,\qquad \text{full profile total},\qquad
 \sum_{g\le\ell}2^{7(\ell-g)/8}V_g,\qquad
 \sum_{g\le\ell}2^{(1-1/K)(\ell-g)}V_g ,
\]
where the $V_g$ in the weights are the contributions of a single bin. The full total still excludes the reservation. The proof of Lemma~\ref{lem:order} for $E_g$ and the third weight is unchanged. For the fourth weight the same induction gives
\[
 \sum_{g\le\ell}2^{(1-1/K)(\ell-g)}V_g\le8K C_0 Q_1 .
\]
Indeed the old terms are multiplied by at most $2^{-1/K}$ and the new term is at most $(1+C_0)Q_1$. Use $1-2^{-1/K}\ge1/(4K)$, which follows by integrating $e^{-x}$ on $[0,(\ln 2)/K]$. On an active list with $g<\ell$ we have $\ell-g\le16K$. Hence the sum of its profile totals over all such lists is at most $2^{16}\cdot 8K C_0 Q_1/2^\ell$. For $g\ge\ell$ there are only $O(K)$ active scales and we already have the required bound per scale. The subtracted shares contribute at most $O(K Q_1/2^\ell)$ as well, by the global bound per scale. Consequently the grid magnitudes are $qK^{O(1)}$ in total.

At one starting scale there are only constantly many contributing long blocks. Each has $O(K)$ sources and bridges and rank and threshold differences totaling $qK^{O(1)}$, also when subdividing a source description by furnishing bridge. Thus the active magnitudes and locations cost $O(qck)$ bits by the composition bound of Section~\ref{sec:labels}. For the early and finished lists apply Step 2 of Lemma~\ref{lem:physcode} separately at each scale. With $j=|g-\ell|>u'$ the early number and total grid magnitude are $O(qk^3 2^{-j/8})$ apart from the exceptional regular scale. For a finished list $j\ge u'$ and its raw count, summed at that scale, is at most $64 C_0 Q_1 2^{-3j/8-u'/2}$. These follow respectively from the future deviation bound and the third weight. At each such scale the same composition bound charges at most $O(k+j+1)$ bits per record when using these upper bounds on their numbers. Summing the resulting geometric series costs $O(qk)$ bits since $u'=64c$. At the regular scale one may pay $O(L)$ bits per change exactly as in the main proof. The lengths of all sublists take $O(L^2)$ further bits, since there are $O(L+A^2)$ sublists and $A^2=O(L)$. This proves the physical description bound.

A long block with a nonzero transfer record must satisfy
$b_D-12k<\ell\le b_D+K$. Indeed, by \eqref{eq:cross}, an endpoint
has depth below $\ell$ and another has depth at least $\ell$.
Clipping to $[0,H]$ preserves these implications for $1\le\ell\le H$,
and all transfer records vanish at the root. In each such tree the
cut argument of Lemma~\ref{lem:virtcode} gives $O(qk)$ internal
records with $O(c)$ bits per record on average. A crossing terminal
at start $a$ satisfies $a+e_D-12k<\ell\le a+e_D+k$, so at most
14 terminals contribute in the tree. Each uses only the bridge keys
of that tree. By Lemma~\ref{lem:space} there are at most 24 relevant
long blocks even for the wider interval $[b_D-5K,b_D+6K]$.

For an explicit enumeration one may multiply both columns of the
three field bounds in Appendix~\ref{app:length} by $2^{20}$ and
use $k,c,u'$ in place of $\kappa,\chi,u$. Indeed there are at most
24 contributing trees, each with at most two additional first lists.
For the active grid magnitudes the fourth weight gives at most
$2^{16-\ell}8KC_0Q_1$ for past scales. For future scales use
$(1+C_0)Q_1/2^\ell$ for each of at most $16K+1$ scales.
Including the proportional shares and multiplying by $8\cdot10^5K2^\ell$
still gives less than $2^{140}q\,2^{8k}$. The second row uses
$D_0\le2k$, $p_0\le3k/c$ and the same compression bound per tree.
The third uses $Q_1=10^6qk$ as before. The exceptional regular
scale, when present, remains at distance at least $59H$. All headers still fit in
$O(L^2)$ bits.

\begin{proof}[Conclusion of the proof of \cref{th:adaptive}]
The boundary cells use only the full profile weight. All remaining
tests and loss bounds are unchanged, omitting the late packet operations.
Thus the exponent before the input-size split is
$O(q\min\{\kappa\chi,kc\}+L^2)$.
For $x=\ln(n_{\mathrm{in}}+2)\le(q+2)^2$ we have
$\kappa=O(\psi(d))$ and $k=O(1+\log\log(\rho+2))$.
For larger $x$ use the upper bound with $\kappa\chi$ in
Section~\ref{sub:add}. This proves the claimed time bounds and the
case $\gamma=0$ of \cref{th:small}.
\end{proof}

\subsection{How many items of comparable profit can fit?}\label{sub:batchbound}

Write $R$ for the maximum cardinality $r>0$ from \cref{th:small}
and set
$Y=\min\{m,\lceil R/d\rceil\}$. We prove the bound $G(d,Y)$
in \cref{th:small} without requiring $R$ as input.

\paragraph{A bound on each old batch suffices.}
The proof of \cref{th:adaptive} needs only that one bin contains
at most $\rho$ places of any \emph{one old batch} after
\cref{sub:initial}. Indeed, the first source of a long block and
the first local root then have at most $2^K$ packets per batch
and bin. A bin can contribute to many batches. In \cref{lem:span}
each receiving group costs one batch incidence plus the changes
of old batch within it. These changes are disjoint between groups.
Thus the sum of the per-group maxima for the first source is at most
$2^K((2q+1)K+q)$, and for the first local root the corresponding
bound is $2^K((2q+1)k+q)$. Later sources and pools use the remainders
from the preceding starts. On a regular list each old batch is a
separate position, so its contribution from one bin is also at
most $2^K$. Combining positions with equal keys cannot increase
the sum of the maxima. These are all uses of the occupancy bound.

\paragraph{Estimating the batch length.}
For each nonempty profit class $[2^j,2^{j+1})$ let $U_j$ be the
integer part of its fractional optimum in \cref{sec:selection}
with unit profits and exact densities, and put $U=\max_j U_j$.
The two packings in the proof of the initial estimate give
$U\le 2R$. Every interval $[P_i,2P_i)$ meets at most two such
classes. The witness counts $N_i$ come from a subset of the
optimum in the same interval, since the reductions preserve
the band or remove an item. Hence $N_i\le 2U$. A batch has
at most $\max\{1,\lfloor N_i/q\rfloor\}$ places in total.
With $q=320d$ we can therefore use
\[
  \rho=\max\{1,\lfloor 2U/q\rfloor\}\le\lceil R/d\rceil .
\]
If $m\le\rho$ use \cref{th:main}. Otherwise apply the preceding
proof of \cref{th:adaptive} with this batch bound. In either
case the exponent is $O(G(d,Y))$.

\paragraph{Computing all class bounds in one scan.}
For a single class the fractional greedy rule takes items in
increasing size. A partly used item stays eligible and first in the
next bin, so at most one item is partly used at termination.
Consequently $U_j$ counts the exhausted items. Concatenate the
bins in increasing capacity order. Put $X=\sum_b C_b$ and
$X(s)=\sum_{b:C_b<s} C_b$. Keep a separate endpoint $v_j$ for
each class, initially zero. Scan all items in increasing size.
For an item of size $s$ in class $j$, update
\[
  v_j\gets\max\{v_j,X(s)\}+s .
\]
This skips precisely the unused volume of bins ineligible for that
item. Count a completion when $v_j\le X$ and stop processing that
class after its first failure. All classes share one pointer for
$X(s)$. Radix sorting and a table indexed by the leading profit bit
give linear work on polynomial integer inputs. Each endpoint is at
most $X+\max_i s_i$. For rational data use sorted classes and the
sum comparisons of \cref{sub:smallsums}. Each endpoint consists of
one capacity prefix and at most $n$ item sizes.

\section{Allowing exceptional bins in each profit band}\label{app:except}
A bin holding many items from the same profit interval can be treated separately if there are few such bins. The algorithm guesses a total volume and a number of bins for that band. The identities of those bins and the portion of volume in each are determined by the packing algorithm.

\begin{proof}[Proof of \cref{th:small} for exceptional bins]
Assume the condition of \cref{th:small} with bounds $\rho,\gamma$.
We prove the exponent bound $O(d'\varphi(d',\rho)(1+\log\varphi(d',\rho)))$
for $d'=(1+\gamma)d$, using the function from Appendix~\ref{app:adaptive}.

\emph{Step 1. Separate the exceptional places.}

Cap the two supplied bounds at $n$ and use $q=344d'$ throughout. If $K\ge H$, the general scheme already gives the stated bound with this choice of $q$. Suppose $K<H$ and use Appendix~\ref{app:adaptive} with the following changes. After the reductions of Section~\ref{sec:selection} but before initial batching, set apart all first-part places of a middle or late band $i$ in bins exceptional for $i$. At most $\rho$ other places of that band remain per bin, since every preceding replacement uses an old place in the same band. A bin exceptional for one band may have ordinary places of every other band.

Let $h_i'$ count the designated bins with exceptional places of band $i$. Keep $N_i$ as the full first-part count. Guess $h_i'$ and the number of ordinary places, checking that the counts fit their original bounds. Use only ordinary places for the initial batching and compute its batch length from their number. The divisor on a regular list may still use the larger count $N_i$. This can only decrease the upper bounds on normalized contributions, and the loss for that divisor was already allowed. Use the full $N_i$ also in the mass bounds, shifts and rank estimates. Freeze all exceptional items in full in every atom scan. Frozen plus scanned mass still satisfies the original bounds. Thus the packets, including those from the first short block of each long block, satisfy the estimates proved in Appendix~\ref{app:adaptive}.

We need only $0\le h_i'\le M$ and
\begin{equation}\label{eq:exbudget}
 \sum_{i\ge0} h_i'2^{-i}\le2\gamma .
\end{equation}
The latter follows from $h_i'\le\gamma$ and the geometric sum. One may also apply the proof under just \eqref{eq:exbudget} if the ordinary places satisfy the concentration bound.

\emph{Step 2. Guess the total space.}
If $h_i'=0$, omit all variables for this reservation. Otherwise let $V_i$ be the total preprocessed size of the exceptional items of band $i$ and $s$ their largest size. Guess $s$ among the candidate sizes and $S_i=zs/q$ for an integer $q\le z\le q^2M$. Since $s\le V_i\le qMs$, the choice $z=\lfloor qV_i/s\rfloor$ yields
\[
 (1-1/q)V_i\le S_i\le V_i.
\]
This choice uses $O(L)$ bits per band even for rational sizes, since we guess the candidate index. In the system that already contains candidate $j$ in this band, allow one more nonnegative fraction $e_j$ only if $s_j\le S_i$. Include it in $a_j\le1$ and in the score at the same profit. Add $\sum_{j\text{ in }i}s_j e_j\le S_i$ to the same system. In each copy scale the right-hand side exactly as in Lemma~\ref{lem:scale}. The candidate has no simultaneous ordinary use in the witness because its atoms are frozen. In the comparison packing take $e_j=1-1/q$ on the exceptional items. This reduction costs at most $B/q$ in total.

\emph{Step 3. Place the space in the bins.}
Put $H_i^+=2^{\lceil\log h_i'\rceil}$. Introduce two physical coordinates for band $i$. The first counts units of volume $S_i/(qH_i^+)$ with divisor $H_i^+$. Its required count is $qH_i^+-h_i'$. The second counts bins marked for this reservation. Its divisor is $\max(1,h_i'/q)$ and its upper bound is $h_i'$. In each bin choose a mark zero or one and an integral number of units from zero to $qH_i^+-h_i'$, requiring a mark of one for any positive count. A mark of one with zero count is allowed. Only units consume capacity. Reservations in a bin use disjoint volume. In the comparison packing mark the designated bins. Their freed volume fits at least $qH_i^+-h_i'$ units by flooring in the $h_i'$ bins separately. Keep exactly the required number.

Use fixed root comparisons with no fractional subtraction. The normalized targets are $q-h_i'/H_i^+$ for units and $h_i'/\max(1,h_i'/q)$ for marks. Set the sign in \eqref{eq:join} to $-1$ on units and $+1$ on marks. Store raw counts exactly above the boundary and use zero tolerance on both coordinates. This takes $O(L^2)$ bits in total. Include these coordinates in the full profile weight only, outside the scale sums and the ordinary total. Each adds at most $q$ to the full total, so $D_{\mathrm{all}}=10^{10}qL$ still suffices by the count in Lemma~\ref{lem:families}. Each gives a one-position list in a boundary cell, counted in the full weight. Only the original low-profit reservation is excluded from that weight. The dimension bounds of Section~\ref{sec:pricing} have room for these $2(L+1)$ coordinates and the extra explicit rows. In the pricing table try the allowed pair of integers together, adding their two rounded price contributions and the size of the units. There are at most $2(2qM+1)$ choices for one band. Processing bands successively preserves the polynomial table bound.

Apply Lemma~\ref{lem:round} with the token direction for marks and the slot direction for units. We obtain volume at least $(1-4/q)S_i$ in at most
\[
 h_i'+3\max(1,h_i'/q)\le 2h_i'+3
\]
marked bins. No presumed identity of a marked bin enters a parent test.

\emph{Step 4. Select items jointly.}

Multiply the actual exceptional fractions by $1-4/q$ to fit
the available volume. In the joint selection LP of Lemma~\ref{lem:pool}
give each supported exceptional use a variable in the same candidate
constraint as its ordinary uses. For each exceptional band separately,
order these choices by decreasing size. Bound every prefix by the
ceiling of its scaled fractional item count. Each additional chain is
disjoint from the other destination sets, so the two laminar families
still give an integral optimum with no loss of aggregate profit.

In a band with any integral exceptional use, delete one selected exceptional item of maximum size. Before the deletion every size prefix contained at most the ceiling of its fractional count. Any prefix that was nonempty has now lost one. Thus every prefix is bounded by the fractional count itself. Equation~\eqref{eq:size} implies that the surviving volume fits the sum of the reservations. Lay out the surviving items consecutively in the reserved intervals. Erase every item cut between intervals. In a band this and the first deletion remove at most $2h_i'+4$ items. Since $P_i=2^{-i}P_0$, the total cost is at most
\[
 2P_0\sum_{i\ge0}(2h_i'+4)2^{-i}
 \le (8\gamma+16)B/q .
\]
This operation concerns only first-part exceptional items. The joint selection still performs all the other assignments of Section~\ref{sec:return}.

\emph{Step 5. Add the losses.}
Relative to Section~\ref{sec:time}, the volume guesses cost one additional $B/q$. Let $a_0 B/q$ bound all charges up to the certified score including fixed contributions, and $a_1 B/q$ the remaining charges already present in the general scheme, so $a_0+a_1=304$. Reducing exceptional fractions keeps at least $1-4/q$ of the score before the other reconstruction losses, because all score components are nonnegative. Subtract the remaining charges in full. Before rank deletion the value is at least
\[
 (1-4/q)(\OPT-a_0 B/q)-(a_1+8\gamma+16)B/q
 \ge (1-4/q)\OPT-(320+8\gamma)B/q .
\]
Applying the rank factor $1-8/q$ and using \eqref{eq:tightguess} gives at least $(1-(337+9\gamma)/q)\OPT\ge(1-\varepsilon)\OPT$. All extra work apart from the $O(L^2)$ bits of guesses and labels is polynomial in the reduced data. Apply Section~\ref{sub:add} with $d'$ in place of $d$. Together with \cref{app:bounded,app:few,sub:batchbound} this proves \cref{th:small}.
\end{proof}
\begin{example}[Different exceptions in different bands]
Choose an integer $r\ge4$ and let $t_1,\ldots,t_m$ be the
powers of two from one through $r$, in increasing order. Give bin
$j$ capacity $rt_j$ and make $r$ items of size and profit $t_j$.
Every input number is at most $r^2\le n^2$. Putting each group in
its own bin packs every item. Any interval $[P,2P)$ meets at most
one profit value. Thus $\gamma=1$ and $\rho=1$ suffice although
both $m$ and $r$ grow without bound. Condition~\eqref{eq:exbudget}
also permits more exceptional bins in less profitable bands.
For example $h_i'\le2^{\lfloor i/2\rfloor}$ implies
$\sum_i h_i'2^{-i}\le3$ by summing the even and odd indices separately.
\end{example}

\Needspace{10\baselineskip}

\Needspace{10\baselineskip}
\section*{Declaration of Generative AI Use}
The author used Astra 6.3 to develop the approximation algorithm,
examine intermediate arguments and prepare the exposition.
OpenAI's Codex assisted in developing and checking the running-time
improvements, numerical bounds, reductions, comparison algorithm and
proofs. It also helped search the literature, test small instances,
combine the arguments and revise the \LaTeX{} source.
The author is responsible for the mathematical claims.

\end{document}